\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,lmodern,microtype,fancyhdr,hyperref}
\hypersetup{hidelinks,pdftitle={Subindices and Subfactor Spectra in Finite Cyclic Groups},pdfauthor={Chea Luke Berg}}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\N}{\mathbb Z_{\ge0}}\newcommand{\ind}{\mathbf 1}\newcommand{\Sp}{\mathcal S_n(A)}
\newcommand{\step}[1]{\par\medskip\textbf{#1}\par}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.5em}}
\makeatother
\begin{document}
\title{Subindices and Subfactor Spectra in Finite Cyclic Groups}
\author{Chea Luke Berg\\\small Independent Researcher}
\date{11 December 2026\\\small Revised 14 December 2026}
\maketitle
\begin{abstract}
We study subindices, subfactor spectra, and index instability in finite cyclic groups in connection with Question 1 and Problems 1 and 2 of M. H. Hooshmand. The arguments use equal-neighborhood lattice replacements, affine-orbit counting, complementary packing and covering defects, spectrum-polynomial reconstruction, and additive gap-cycle characterization. We obtain a lower bound for index-unstable triples and arithmetic criteria for strong index instability and prescribed subfactor spectra. The finite-modulus witnesses are given explicitly, with explicit verification procedures. The methodological summary explains the reductions and inverse reconstruction procedures.
\end{abstract}
\par
\textbf{Source and organization.} The problem statements are taken from M. H. Hooshmand, \emph{Subindices and subfactors of $\Z_n$ and $k$-index stability of finite groups}, arXiv:2607.08805v2 \cite{Hooshmand}. The revised source presents the four proof parts and the methodological summary dated 12 December 2026 in native LaTeX. The finite certificate data retain the 115 original witness pairs; the individual calculations and verification procedure are included directly in the source. The proof arguments and labels have been reorganized in this native-source edition of the original manuscript. The methodological summary follows the supplied 12 December 2026 text; its cross-references and reading guide are adapted to the present edition. The arithmetic characterizations are exact necessary-and-sufficient criteria, not an assertion of a short list of geometric families or a complexity bound for arbitrary inputs.
\clearpage
\tableofcontents
\clearpage

% BEGIN common.tex
\section{Definitions and common reduction}\label{sec:common}
Let $G=\Z/n\Z$ with $n\ge1$, let $\varnothing\ne A\subseteq G$, and write
\[D=A-A=\{a-a':a,a'\in A\},\qquad k=|A|,\qquad d=|D|.\]
A subfactor $B$ is a maximal family of centers of pairwise disjoint translates $A+b$. Here maximal means that no further center can be inserted, not that $|B|$ is largest possible.
\step{Step 1. Disjointness is a difference condition.}
For distinct $b,b'\in B$, the translates intersect if and only if there are $a,a'\in A$ such that
\[a+b=a'+b'\quad\Longleftrightarrow\quad b'-b=a-a'\in D.\]
Since $D=-D$, all distinct centers must avoid the nonzero differences in $D$. Since $0\in D$ and $B$ is nonempty, this is equivalent to $D\cap(B-B)=\{0\}$.
\step{Step 2. Maximality is a covering condition.}
A proposed center $x\notin B$ cannot be added precisely when $x-b\in D$ for some $b\in B$, or equivalently $x\in D+B$. Existing centers also belong to $D+B$ because $0\in D$. Hence a nonempty independent set is maximal exactly when
\begin{equation}\label{eq:subfactor}\boxed{D\cap(B-B)=\{0\},\qquad D+B=G.}\end{equation}
In particular, a maximal family exists: start with one center and extend until no addition is possible in the finite group.
\step{Step 3. Determine the theoretical endpoints.}
The $|B|$ disjoint translates each contain $k$ residues, so $k|B|\le n$. The union of the $d$-element sets $D+b$ covers $G$, so $n\le d|B|$. Dividing by the positive integers $k,d$ yields
\[p=\left\lceil\frac nd\right\rceil\le |B|\le\left\lfloor\frac nk\right\rfloor=q.\]
Write $\Sp=\{|B|: B\text{ satisfies \eqref{eq:subfactor}}\}$. The lower and upper subindices are $\min\Sp$ and $\max\Sp$. Strong index instability means $\min\Sp=p<q=\max\Sp$. The task is to construct or characterize the actual sizes, not merely their theoretical bounds.

% END common.tex

\clearpage

% BEGIN question1.tex
\section{Part I. Question 1: lower bound for index-unstable triples}\label{sec:q1}
For $n>11$ composite, write $U_3(n)$ for the number of index-unstable three-element subsets of $G=\Z/n\Z$. We prove
\[U_3(n)\ge \frac{n\varphi(n)(n-2)}6.\]
A triple is index unstable when two subfactors have different sizes. Translation of the triple preserves its difference mask, and multiplication by a unit transports every subfactor by the same multiplication. We first treat $n\ge41$ by a fixed lattice replacement; then certify all smaller composite moduli in the stated range. All vectors and congruences below are taken in their specified domains.
\subsection{A local replacement that changes size}
For a three-element set $A=\{0,a,b\}$, put
\[E=\{(0,0),\pm(1,0),\pm(0,1),\pm(1,-1)\}\subset\Z^2.\]
The homomorphism $\pi(x,y)=xa+yb\pmod n$ satisfies $\pi(E)=D$. Work first on the lattice so that the construction is independent of the modulus. Define
\begin{align*}
S&=\{(1,1),(1,4),(2,2),(3,3),(4,0),(4,4)\},\\
T&=\{(1,1),(1,4),(3,2),(4,0),(4,4)\}.
\end{align*}
\step{Step 1. Check lattice independence (equal-neighborhood replacement).}
In the same column, the forbidden vertical differences are $\pm1$. The two-point columns of either set have vertical separations $3$ or $4$, so none is forbidden. Columns at horizontal distance at least two cannot conflict, because all vectors in $E$ have horizontal coordinate $0$ or $\pm1$. In adjacent columns, a difference $(1,y)$ is forbidden only for $y=0,-1$. In $S$, the differences of heights from column 1 to 2 are $1,-2$; from 2 to 3, $1$; from 3 to 4, $-3,1$. In $T$, the only adjacent occupied columns are 3 and 4, with differences $-2,2$. None is $0$ or $-1$. This proves independence in both sets.
\step{Step 2. Check equality of neighborhoods.}
A point $(u,v)$ contributes heights $v-1,v,v+1$ in column $u$, heights $v,v-1$ in column $u+1$, and heights $v,v+1$ in column $u-1$. Taking unions of these contributions for each set gives the following identical column sections:
\begin{center}\begin{tabular}{cl}\toprule
Column & Heights in both $S+E$ and $T+E$\\\midrule
0&$1,2,4,5$\\
1&$0,1,2,3,4,5$\\
2&$0,1,2,3,4$\\
3&$0,1,2,3,4,5$\\
4&$-1,0,1,2,3,4,5$\\
5&$-1,0,3,4$\\\bottomrule\end{tabular}\end{center}
Thus $S+E=T+E$, while direct counting gives $|S|=6$ and $|T|=5$. For example, the shared column 2 is obtained in $S$ from heights $\{1,0,4,3\}$ (column 1), $\{1,2,3\}$ (column 2), and $\{3,4\}$ (column 3). In $T$ it is obtained from $\{1,0,4,3\}$ (column 1) and $\{2,3\}$ (column 3). Both unions are $\{0,1,2,3,4\}$.

\step{Step 3. Project without introducing collisions.}
Let $Q_0$ contain one sign-normalized representative of each nonzero vector $s-t+e$ with $s\ne t$ in the same set $S$ or $T$ and $e\in E$. Normalize the first nonzero coordinate to be negative. Independence on the lattice ensures that none of these expressions is zero. Suppose $\pi(v)\ne0$ for every $v\in Q_0$. Taking $e=0$ shows that $\pi$ is injective separately on $S$ and $T$. If two distinct projected centers conflict, then $\pi(s-t)=\pi(e)$ for some $e\in E$, or $\pi(s-t-e)=0$. This is forbidden because $-e\in E$. Therefore the two projected sets remain independent and retain cardinalities 6 and 5.

Since projection respects addition,
\[\pi(S)+D=\pi(S+E)=\pi(T+E)=\pi(T)+D=:W.\]
Choose a maximal independent set $H$ in the induced difference graph on $G\setminus W$ (take $H=\varnothing$ if this complement is empty). The sets $H\cup\pi(S)$ and $H\cup\pi(T)$ are independent: otherwise a point of $H$ would lie in $W$. Every point in $W$ is covered by the projected centers, and every point outside $W$ is covered by $H$, by its maximality in the complement. Both unions therefore satisfy \eqref{eq:subfactor}. Their sizes are $|H|+6$ and $|H|+5$. Consequently $A$ is index unstable.

\textit{Why the replacement works.} Merely finding two independent sets of different sizes would not suffice; their maximal extensions could have the same size. Equality of neighborhoods allows the \emph{same} extension, so the difference of one is preserved exactly.

\subsection{Isolate the exceptional projections}
\step{Step 1. Generate the fixed obstruction list.}
To reproduce $Q_0$, subtract every pair of distinct points in $S$ and in $T$, add each of the seven vectors of $E$, normalize signs, and discard duplicate vectors. The resulting list (the obstruction list below) is
\begin{center}\begin{tabular}{rll}\toprule
$x$ & Possible $y$ & Count\\\midrule
$-4$&$-3,-2,0,1,2,4,5$&7\\
$-3$&$-4,-3,-2,-1,0,1,2,3,4,5$&10\\
$-2$&$-4,-3,-2,-1,0,1,2,3,4$&9\\
$-1$&$-4,-3,-2,-1,0,1,2,3,4,5$&10\\
$0$&$-5,-4,-3,-2,-1$&5\\\bottomrule\end{tabular}\end{center}
The total is $7+10+9+10+5=41$. For example $(4,4)-(1,1)+(1,0)=(4,3)$ gives $(-4,-3)$ after sign normalization.
\step{Step 2. Rotate and reflect the construction.}
Set $R_0(x,y)=(-y,x+y)$ and $F_0(x,y)=(y,x)$. Direct substitution shows that both permute $E$. The six rotations are
\[(x,y),\ (-y,x+y),\ (-x-y,x),\ (-x,-y),\ (y,-x-y),\ (x+y,-x).\]
The six reflections are obtained by applying these to $(y,x)$. Each of the twelve maps $M$ preserves the independence and equal-neighborhood identity of the lattice sets, because $M(E)=E$. If every replacement fails for $(a,b)$, then for each $M$ there is a vector $v_M\in MQ_0$ with $v_M\cdot(a,b)=0$ in $G$.
\step{Step 3. Bound determinants.}
The list above gives $|x|,|y|,|x+y|\le7$ and $|x-y|,|2x+y|,|x+2y|\le11$. Both groups of absolute linear forms are permuted by $R_0$ and $F_0$, so all transforms lie in the same polygon. Its vertices are the following six and their negatives, obtained by intersecting consecutive active boundary lines:
\[(7,-4),\ (7,-3),\ (4,3),\ (3,4),\ (-3,7),\ (-4,7).\]
For fixed one argument, determinant is linear in the other argument. Its maximum absolute value on a convex polygon is therefore achieved at a vertex; applying this to both arguments reduces the bound to the following matrix of absolute determinants of the six vertices (negatives do not change the absolute values):
\[\begin{pmatrix}0&7&37&40&37&33\\7&0&33&37&40&37\\37&33&0&7&37&40\\40&37&7&0&33&37\\37&40&37&33&0&7\\33&37&40&37&7&0\end{pmatrix}.\]
For example $|\det((7,-4),(3,4))|=|28+12|=40$. Thus $|\det(v,w)|\le40$ for every pair of transformed obstruction vectors.

\step{Row-wise verification of the polygon bounds.}
For each row of the obstruction list, take the maximum of $|x|,|y|,|x+y|$ and the maximum of $|x-y|,|2x+y|,|x+2y|$ over its displayed values of $y$. The calculations are
\begin{center}\begin{tabular}{rcc}\toprule
$x$ & First maximum & Second maximum\\\midrule
$-4$&$7$&$11$\\
$-3$&$7$&$11$\\
$-2$&$6$&$10$\\
$-1$&$5$&$9$\\
$0$&$5$&$10$\\
\bottomrule\end{tabular}\end{center}
Thus each row meets both required bounds. The orbit of $(-4,-3)$ under the twelve symmetries contains the vertices of the polygon up to sign, so the polygon is precisely the convex hull of the transformed obstruction list.

\step{Step 4. Use primitivity to force a single direction.}
Restrict to anchored pairs satisfying $a,b,a-b\ne0$ and $\gcd(n,a,b)=1$. If $v=(r,s)$ and $w=(u,v_2)$ are collision vectors, then
\[ra+sb\equiv0,\qquad ua+v_2 b\equiv0\pmod n.\]
Multiply the first by $v_2$, the second by $s$, and subtract; then multiply the second by $r$, the first by $u$, and subtract. This gives
\[(rv_2-su)a\equiv0,\qquad(rv_2-su)b\equiv0\pmod n.\]
By B\'ezout there exist integers $c_1,c_2,c_3$ with $c_1a+c_2b+c_3n=1$. Multiplication by $rv_2-su$ proves $n\mid\det(v,w)$. If $n\ge41$, the only multiple of $n$ between $-40$ and $40$ is zero. All selected collision vectors therefore lie on a common rational line.
\step{Step 5. Determine the surviving lines.}
Divide each obstruction vector by the gcd of its coordinates and normalize its sign. A direction can occur for every $M$ only if its entire symmetry orbit occurs in the primitive list: $q\in M Q_{\rm prim}$ for every $M$ is equivalent to $M^{-1}q\in Q_{\rm prim}$ for every $M$. The seven symmetry orbits, written using the rotation and reflection rules above, are listed here. A superscript $*$ denotes an absent direction.
\begin{align*}
H_1&=\{(-7,3)^*,(-7,4)^*,(-4,-3),(-4,7)^*,(-3,-4),(-3,7)^*\},\\
H_2&=\{(-4,1),(-4,3)^*,(-3,-1),(-3,4),(-1,-3),(-1,4)\},\\
H_3&=\{(-5,1)^*,(-5,4)^*,(-4,-1)^*,(-4,5),(-1,-4),(-1,5)\},\\
H_4&=\{(-5,2)^*,(-5,3)^*,(-3,-2),(-3,5),(-2,-3),(-2,5)^*\},\\
O_3&=\{(-3,1),(-3,2),(-2,-1),(-2,3),(-1,-2),(-1,3)\},\\
O_2&=\{(-2,1),(-1,-1),(-1,2)\},\\
O_0&=\{(-1,0),(-1,1),(0,-1)\}.
\end{align*}
Only $O_0,O_2,O_3$ are fully present. For a primitive direction $q_0$ put $K(q_0)=\{j\ge1: jq_0\in Q_0\text{ up to sign}\}$. If $e_0$ is the additive order of $q_0\cdot(a,b)$, the equation $j q_0\cdot(a,b)=0$ holds precisely when $e_0\mid j$. The possible multipliers in the three full orbits are
\begin{center}\small\begin{tabular}{ll}\toprule
Directions & Multipliers\\\midrule
$(-1,0),(-1,1)$ & $1,2,3,4$\\
$(0,-1)$ & $1,2,3,4,5$\\
$(-2,1),(-1,2)$ & $1,2$\\
$(-1,-1)$ & $1,2,3$\\
$(-3,1),(-3,2),(-2,3),(-1,3)$ & $1$\\
$(-2,-1),(-1,-2)$ & $1,2$\\\bottomrule\end{tabular}\end{center}
Intersecting the sets of divisors of the allowed multipliers across each orbit leaves $e_0\in\{1,2,3,4\}$ for $O_0$, $e_0\in\{1,2\}$ for $O_2$, and $e_0=1$ for $O_3$.

\subsection{Close the arithmetic obstruction}
\step{Step 1. Treat exact-zero relations.}
Order one means $q_0\cdot(a,b)=0$. For $O_0$, this gives $a=0$, $a=b$, or $b=0$, contradicting the distinctness assumption. For $O_2$ and $O_3$, the relations and the unit used to normalize the triple are as follows:
\begin{center}\begin{tabular}{lll}\toprule
Relation & Unit $u$ & Shape after ordering\\\midrule
$b=2a$&$a$&$\{0,u,2u\}$\\
$b=-a$&$a$&$\{0,u,-u\}$\\
$a=2b$&$b$&$\{0,u,2u\}$\\
$b=3a$&$a$&$\{0,u,3u\}$\\
$3a=2b$&$b-a$&$\{0,2u,3u\}$\\
$b=-2a$&$a$&$\{0,u,-2u\}$\\
$2a=3b$&$a-b$&$\{0,2u,3u\}$\\
$a=-2b$&$b$&$\{0,u,-2u\}$\\
$a=3b$&$b$&$\{0,u,3u\}$\\\bottomrule\end{tabular}\end{center}
For example if $3a=2b$, then $2(b-a)=a$ and $3(b-a)=b$, so both coordinates are multiples of $u=b-a$. In every row, primitivity implies $\gcd(n,u)=1$. Multiplication by $u^{-1}$, translation and reflection as necessary reduce the triple to $\{0,1,2\}$ or $\{0,1,3\}$.

For $A=\{0,1,m\}$, $m=2,3$, one has $D=\{0,\pm1,\ldots,\pm m\}$. A cyclic gap sequence $g_1,\ldots,g_h$ describes independent centers exactly when every gap is at least $m+1$. Maximality holds exactly when every gap is at most $2m+1$: otherwise the point at distance $m+1$ from one endpoint is uncovered, whereas a gap of length at most $2m+1$ is covered from its ends. Thus any $h$ with
\[(m+1)h\le n\le(2m+1)h\]
is attained by taking $h$ gaps of initial length $m+1$ and distributing the remaining $n-(m+1)h$ units, at most $m$ per gap. Take $h_1=\lfloor n/(m+1)\rfloor$ and $h_2=\lfloor n/(m+2)\rfloor$. For $n\ge41$,
\begin{align*}(2m+1)h_2&\ge (2m+1)\frac{n-m-1}{m+2}\ge n,\\
h_1-h_2&\ge\frac{n-m}{m+1}-\frac n{m+2}=\frac{n-m(m+2)}{(m+1)(m+2)}>0.
\end{align*}
The first inequality uses $(m-1)n\ge(2m+1)(m+1)$; the last uses $n>m(m+2)$. Both counts satisfy the lower gap bound, and $h_1\ge h_2$ ensures the upper bound also holds for $h_1$. This gives two distinct subfactor sizes. Exact-zero cases are therefore either impossible or already unstable.
\step{Step 2. Count the possible nonzero residual orders.}
For a primitive vector $q_0=(r,s)$ and a divisor $e\mid n$, extend $(r,s)$ to an integer matrix of determinant $\pm1$ by B\'ezout. Modulo $n$ this is a bijection taking $(a,b)$ to coordinates $(x,y)$ with $x=q_0\cdot(a,b)$, preserving primitivity. There are $\varphi(e)$ elements $x$ of additive order $e$ in $G$; each has $\gcd(n,x)=n/e$. For each one, $\gcd(n,x,y)=1$ is equivalent to $\gcd(n/e,y)=1$. There are $\varphi(n/e)$ choices modulo $n/e$, each with $e$ lifts modulo $n$. Hence the number of primitive pairs with this residual order is
\[e\varphi(e)\varphi(n/e).\]
There are six eligible directions for order 2 and three for each of orders 3 and 4. A union bound gives
\[B(n)=12\ind_{2\mid n}\varphi(n/2)+18\ind_{3\mid n}\varphi(n/3)+24\ind_{4\mid n}\varphi(n/4),\]
where each term is omitted if its divisor does not divide $n$. The bound need not count distinct exceptions exactly; counting some more than once only strengthens the upper bound.

The total number of primitive pairs is $J_2(n)=n^2\prod_{\ell\mid n,\ \ell\text{ prime}}(1-\ell^{-2})$ by inclusion--exclusion on the conditions that both coordinates are divisible by a prime divisor of $n$. Each of $a=0$, $b=0$ and $a=b$ contributes $\varphi(n)$ primitive pairs; their intersections would force both coordinates zero, impossible for $n>1$. Thus at least $J_2(n)-3\varphi(n)-B(n)$ anchored ordered pairs certify instability.
\step{Step 3. Prove the universal count.}
Using the product formula for Euler's totient function, write $P(n)=\prod_{\ell\mid n}(1+1/\ell)$ over primes. Then
\[\frac{J_2(n)}{\varphi(n)}=nP(n),\qquad \frac{J_2(n)-(n+1)\varphi(n)}{\varphi(n)}=n(P(n)-1)-1=:L(n).\]
For a prime $\ell\mid n$, $\varphi(n/\ell)/\varphi(n)$ is $1/(\ell-1)$ if its valuation is one, and $1/\ell$ otherwise; this follows by cancelling the prime-power factors. For $4\mid n$, the ratio $\varphi(n/4)/\varphi(n)$ is $1/2$ if $v_2(n)=2$, and $1/4$ otherwise. Now check all composite $n\ge41$:
\begin{itemize}\item If $n$ is odd and $3\nmid n$, then $B(n)=0$. A prime divisor $\ell$ gives $L(n)\ge n/\ell-1\ge1$.
\item If $n$ is odd and $3\mid n$, then $B(n)/\varphi(n)\le9$, whereas $L(n)\ge n/3-1\ge14$ (the first eligible modulus is 45).
\item If $2,3\mid n$, then $P(n)\ge(3/2)(4/3)=2$, hence $L(n)\ge n-1\ge41$. The 2- and 4-terms contribute at most 18, the 3-term at most 9, so $B(n)/\varphi(n)\le27$.
\item If $2\mid n$, $3\nmid n$, then $L(n)\ge n/2-1$. For $v_2(n)=1,2,\ge3$, respectively, the right-hand ratio is $12,18,12$; the lower bounds on $L(n)$ are $20,21,23$, respectively.
\end{itemize}
Thus $J_2(n)-(n+1)\varphi(n)\ge B(n)$, and substitution yields
\[J_2(n)-3\varphi(n)-B(n)\ge (n-2)\varphi(n).\]
Each anchored pair has $n$ translations. Every resulting three-element subset has at most six ordered anchored descriptions (three choices of anchor, two orders for the others). Dividing the number of descriptions by six gives
\[\boxed{U_3(n)\ge\frac{n\varphi(n)(n-2)}6\qquad(n\ge41,\ n\text{ composite}).}\]
\subsection{The finite range and the final conclusion}
For $12\le n\le40$ the determinant bound alone cannot force collinearity. We instead use explicit certificates $A_t=\{0,1,t\}$, $D_t=\{0,\pm1,\pm t,\pm(t-1)\}$, and two sets $B,C$ with
\[D_t\cap(B-B)=D_t\cap(C-C)=\{0\},\quad D_t+B=D_t+C=G,\quad |B|\ne|C|.\]
\step{Step 1. A concrete certificate.}
At $n=12,t=2$, take $B=\{1,5,9\}$ and $C=\{0,3,6,9\}$. Here $D_t=\{0,1,2,10,11\}$. The nonzero differences of $B$ are $4,8$, and those of $C$ are $3,6,9$. Neither set intersects the nonzero part of $D_t$. The translated neighborhoods of $B$ are
\begin{align*}D_t+1&=\{11,0,1,2,3\},\\ D_t+5&=\{3,4,5,6,7\},\\ D_t+9&=\{7,8,9,10,11\}.
\end{align*}
Their union is $G$. Likewise,
\begin{align*}D_t+0&=\{10,11,0,1,2\},&D_t+3&=\{1,2,3,4,5\},\\ D_t+6&=\{4,5,6,7,8\},&D_t+9&=\{7,8,9,10,11\}.
\end{align*}
Their union is also $G$. Thus \eqref{eq:subfactor} holds for both sets, and $3\ne4$ proves instability.
\step{Step 2. Transfer the certificate to an affine orbit.}
The maps $x\mapsto ux+v$ for $u\in G^\times$, $v\in G$ form a group of order $n\varphi(n)$. Translating $A$ leaves its difference set unchanged; multiplying $A$ by $u$ takes $D$ to $uD$ and takes any subfactor $B$ to $uB$. Hence the entire orbit of $A_t$ is unstable. To determine its stabilizer, choose a permutation $(x,y,z)$ of $(0,1,t)$. The images of 0 and 1 force $v=x,u=y-x$. Such a map is invertible exactly when $\gcd(y-x,n)=1$, and maps $t$ correctly exactly when $x+t(y-x)\equiv z\pmod n$. These six tests count the stabilizer size $h_n(t)$; the orbit contains $n\varphi(n)/h_n(t)$ triples.

For the example $t=2,n=12$, the possible ordered pairs of distinct points with unit difference are $(0,1),(1,0),(1,2),(2,1)$. The normalized third points $(z-x)(y-x)^{-1}$ are, respectively, $2,11,11,2$. The stabilizer has size two and the smallest normalized value is 2. The orbit therefore contains $12\cdot4/2=24$ unstable triples.
\step{Step 3. Avoid double counting and finish the range.}
Two triples with a unit difference lie in the same affine orbit exactly when their sets of normalized third values coincide: a normalization is an affine map to $\{0,1,t'\}$, and composition with another affine equivalence preserves the possible values. Thus distinct minima certify disjoint orbits. The 115 certificate pairs in the accompanying native source and data are supplied explicitly, not inferred from a numerical trend. Their orbit totals are as follows (finite certificate calculation). Write $V$ for the sum of the certified orbit sizes and $M=6V-n\varphi(n)(n-2)$ for the exact margin.
\begin{center}\small\begin{tabular}{rrrr|rrrr}\toprule
$n$&$\varphi(n)$&$V$&$M$&$n$&$\varphi(n)$&$V$&$M$\\\midrule
12&4&120&240&27&18&2187&972\\
14&6&210&252&28&12&1512&336\\
15&8&300&240&30&8&1320&1200\\
16&8&320&128&32&16&2816&1536\\
18&6&378&540&33&20&3630&1320\\
20&8&560&480&34&16&2992&544\\
21&12&966&1008&35&24&4620&0\\
22&10&770&220&36&12&2808&2160\\
24&8&768&384&38&18&4446&2052\\
25&20&2250&2000&39&24&6084&1872\\
26&12&1404&936&40&16&4160&640\\\bottomrule\end{tabular}\end{center}
Every margin is nonnegative. These are exactly the 22 composite integers between 12 and 40. The individual independence, coverage, stabilizer and orbit calculations follow in the certificate section. Combining that finite closure with the proof for $n\ge41$ gives the main theorem, namely $U_3(n)\ge n\varphi(n)(n-2)/6$ for every composite $n>11$.

\subsection{Verification of the finite certificate data}
The 115 original pairs of center sets are listed below. Each certificate may be checked directly by forming $D=A-A$ modulo $n$, testing independence and covering separately for $B,C$, and requiring distinct cardinalities. For the orbit calculations, compute the affine normalization multiset over the six permutations, divide $n\varphi(n)$ by the stabilizer count, check distinct minima within each modulus, and check the required lower bound after summing the orbit sizes. The fixed lattice data are checked by the obstruction list, symmetry transformations, determinant bound and surviving orders given in the preceding proof. The finite certificate list comprises exactly the 22 composite moduli $12\le n\le40$ and the original 115 records. All individual arithmetic calculations are supplied below; no external data or executable script is required to read or compile the proof.
\begingroup
\small
\setlength{\parskip}{3pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
\setlength{\jot}{2pt}

% BEGIN certificates.tex
\clearpage
\subsection*{Modulus 12: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/12\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,10,11\}.\]
Choose $B=\{1,5,9\}$ and $C=\{0,3,6,9\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,8\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,11\}\\
D+5&=\{3,4,5,6,7\}\\
D+9&=\{7,8,9,10,11\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+3=12$, so $D+B=\Z/12\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,10,11\}\\
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+9&=\{7,8,9,10,11\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+1=12$, so $D+C=\Z/12\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 11\pmod{12}$. Since $\gcd(2,12)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 12$, the inverse of $1$ is $1$; the last two values are $-1\equiv 11$ and $2\cdot 1\equiv 2\pmod{12}$. The normalization multiset is $(2,11,11,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $12\cdot 4/2=24$ members.

\clearpage
\subsection*{Modulus 12: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/12\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,9,10,11\}.\]
Choose $B=\{3,9\}$ and $C=\{1,5,9\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{6\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,1,2,3,4,5,6\}\\
D+9&=\{0,6,7,8,9,10,11\}.
\end{align*}
Counting newly covered residues in this order gives $7+5=12$, so $D+B=\Z/12\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,8\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,10,11\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+9&=\{0,6,7,8,9,10,11\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+1=12$, so $D+C=\Z/12\Z$.
The two families are therefore subfactors, and $|B|=2\ne 3=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 10\pmod{12}$. Since $\gcd(3,12)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $\gcd(2,12)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,10)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $12\cdot 4/1=48$ members.

\clearpage
\subsection*{Modulus 12: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/12\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,8,9,11\}.\]
Choose $B=\{1,7\}$ and $C=\{1,3,8\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{6\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,9,10\}\\
D+7&=\{3,4,6,7,8,10,11\}.
\end{align*}
Counting newly covered residues in this order gives $7+5=12$, so $D+B=\Z/12\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,9,10\}\\
D+3&=\{0,2,3,4,6,7,11\}\\
D+8&=\{0,4,5,7,8,9,11\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+1=12$, so $D+C=\Z/12\Z$.
The two families are therefore subfactors, and $|B|=2\ne 3=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 9\pmod{12}$. Since $\gcd(4,12)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $\gcd(3,12)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,9)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $12\cdot 4/1=48$ members.

\paragraph{Conclusion for modulus 12.} The distinct minima are $2,3,4$, hence these orbits are disjoint. Their total is $120$, and $6\cdot 120-12\cdot 4\cdot(12-2)=240\ge0$.

\clearpage
\subsection*{Modulus 14: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/14\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,12,13\}.\]
Choose $B=\{1,5,10\}$ and $C=\{3,6,10,13\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,13\}\\
D+5&=\{3,4,5,6,7\}\\
D+10&=\{8,9,10,11,12\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+5=14$, so $D+B=\Z/14\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,10\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{0,1,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+2=14$, so $D+C=\Z/14\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 13\pmod{14}$. Since $\gcd(2,14)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 14$, the inverse of $1$ is $1$; the last two values are $-1\equiv 13$ and $2\cdot 1\equiv 2\pmod{14}$. The normalization multiset is $(2,13,13,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $14\cdot 6/2=42$ members.

\clearpage
\subsection*{Modulus 14: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/14\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,11,12,13\}.\]
Choose $B=\{6,13\}$ and $C=\{1,5,10\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{7\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+6&=\{3,4,5,6,7,8,9\}\\
D+13&=\{0,1,2,10,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+7=14$, so $D+B=\Z/14\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,12,13\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+10&=\{7,8,9,10,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+3=14$, so $D+C=\Z/14\Z$.
The two families are therefore subfactors, and $|B|=2\ne 3=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 12\pmod{14}$. Since $3\cdot 5=1+1\cdot 14$, the inverse of $3$ is $5$; the next two values are $5$ and $1-5\equiv 10\pmod{14}$. Since $\gcd(2,14)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,12,5,10)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $14\cdot 6/1=84$ members.

\clearpage
\subsection*{Modulus 14: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/14\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,10,11,13\}.\]
Choose $B=\{3,9,11\}$ and $C=\{1,3,8,10\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,13\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+11&=\{0,1,7,8,10,11,12\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+2=14$, so $D+B=\Z/14\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,11,12\}\\
D+3&=\{0,2,3,4,6,7,13\}\\
D+8&=\{4,5,7,8,9,11,12\}\\
D+10&=\{0,6,7,9,10,11,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+2+1=14$, so $D+C=\Z/14\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 11\pmod{14}$. Since $\gcd(4,14)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 5=1+1\cdot 14$, the inverse of $3$ is $5$; the last two values are $-5\equiv 9$ and $4\cdot 5\equiv 6\pmod{14}$. The normalization multiset is $(4,11,9,6)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $14\cdot 6/1=84$ members.

\paragraph{Conclusion for modulus 14.} The distinct minima are $2,3,4$, hence these orbits are disjoint. Their total is $210$, and $6\cdot 210-14\cdot 6\cdot(14-2)=252\ge0$.

\clearpage
\subsection*{Modulus 15: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/15\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,13,14\}.\]
Choose $B=\{1,5,10,13\}$ and $C=\{0,3,6,9,12\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,8,9,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,14\}\\
D+5&=\{3,4,5,6,7\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{0,11,12,13,14\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+5+1=15$, so $D+B=\Z/15\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,13,14\}\\
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+9&=\{7,8,9,10,11\}\\
D+12&=\{10,11,12,13,14\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+1=15$, so $D+C=\Z/15\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 14\pmod{15}$. Since $2\cdot 8=1+1\cdot 15$, the inverse of $2$ is $8$; the next two values are $8$ and $1-8\equiv 8\pmod{15}$. Since $1\cdot 1=1+0\cdot 15$, the inverse of $1$ is $1$; the last two values are $-1\equiv 14$ and $2\cdot 1\equiv 2\pmod{15}$. The normalization multiset is $(2,14,8,8,14,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $15\cdot 8/2=60$ members.

\clearpage
\subsection*{Modulus 15: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/15\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,11,12,14\}.\]
Choose $B=\{2,7,12\}$ and $C=\{1,3,8,10\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{5,10\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,5,6,13,14\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+12&=\{0,1,8,9,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3=15$, so $D+B=\Z/15\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,12,13\}\\
D+3&=\{0,2,3,4,6,7,14\}\\
D+8&=\{4,5,7,8,9,11,12\}\\
D+10&=\{6,7,9,10,11,13,14\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+3+1=15$, so $D+C=\Z/15\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 12\pmod{15}$. Since $4\cdot 4=1+1\cdot 15$, the inverse of $4$ is $4$; the next two values are $4$ and $1-4\equiv 12\pmod{15}$. Since $\gcd(3,15)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,12,4,12)$. Its minimum is $4$ and the value $4$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $15\cdot 8/2=60$ members.

\clearpage
\subsection*{Modulus 15: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/15\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,10,11,14\}.\]
Choose $B=\{1,3,10\}$ and $C=\{0,3,6,9,12\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,7,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,5,6,11,12\}\\
D+3&=\{2,3,4,7,8,13,14\}\\
D+10&=\{0,5,6,9,10,11,14\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+2=15$, so $D+B=\Z/15\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,10,11,14\}\\
D+3&=\{2,3,4,7,8,13,14\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+12&=\{1,2,7,8,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+1+1+1=15$, so $D+C=\Z/15\Z$.
The two families are therefore subfactors, and $|B|=3\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 11\pmod{15}$. Since $\gcd(5,15)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $4\cdot 4=1+1\cdot 15$, the inverse of $4$ is $4$; the last two values are $-4\equiv 11$ and $5\cdot 4\equiv 5\pmod{15}$. The normalization multiset is $(5,11,11,5)$. Its minimum is $5$ and the value $5$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $15\cdot 8/2=60$ members.

\clearpage
\subsection*{Modulus 15: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/15\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,9,10,14\}.\]
Choose $B=\{10,12,14\}$ and $C=\{1,5,9,12\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,4\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+10&=\{0,1,4,5,9,10,11\}\\
D+12&=\{2,3,6,7,11,12,13\}\\
D+14&=\{0,4,5,8,9,13,14\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+2=15$, so $D+B=\Z/15\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,11\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,6,7,10,11\}\\
D+5&=\{0,4,5,6,10,11,14\}\\
D+9&=\{0,3,4,8,9,10,14\}\\
D+12&=\{2,3,6,7,11,12,13\}.
\end{align*}
Counting newly covered residues in this order gives $7+3+3+2=15$, so $D+C=\Z/15\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 10\pmod{15}$. Since $\gcd(6,15)=3$, the two choices with denominator $\pm 6$ are inadmissible. Since $\gcd(5,15)=5$, the two choices with denominator $\pm 5$ are inadmissible. The normalization multiset is $(6,10)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $15\cdot 8/1=120$ members.

\paragraph{Conclusion for modulus 15.} The distinct minima are $2,4,5,6$, hence these orbits are disjoint. Their total is $300$, and $6\cdot 300-15\cdot 8\cdot(15-2)=240\ge0$.

\clearpage
\subsection*{Modulus 16: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/16\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,14,15\}.\]
Choose $B=\{1,5,10,14\}$ and $C=\{1,4,7,10,14\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,9,13\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,15\}\\
D+5&=\{3,4,5,6,7\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{0,12,13,14,15\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+5+2=16$, so $D+B=\Z/16\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,9,10,13\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,15\}\\
D+4&=\{2,3,4,5,6\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{0,12,13,14,15\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+2=16$, so $D+C=\Z/16\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 15\pmod{16}$. Since $\gcd(2,16)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 16$, the inverse of $1$ is $1$; the last two values are $-1\equiv 15$ and $2\cdot 1\equiv 2\pmod{16}$. The normalization multiset is $(2,15,15,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $16\cdot 8/2=64$ members.

\clearpage
\subsection*{Modulus 16: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/16\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,13,14,15\}.\]
Choose $B=\{5,10,14\}$ and $C=\{2,6,10,14\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{2,3,4,5,6,7,8\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{0,1,11,12,13,14,15\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+4=16$, so $D+B=\Z/16\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,8,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,15\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{0,1,11,12,13,14,15\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+1=16$, so $D+C=\Z/16\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 14\pmod{16}$. Since $3\cdot 11=1+2\cdot 16$, the inverse of $3$ is $11$; the next two values are $11$ and $1-11\equiv 6\pmod{16}$. Since $\gcd(2,16)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,14,11,6)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $16\cdot 8/1=128$ members.

\clearpage
\subsection*{Modulus 16: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/16\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,12,13,15\}.\]
Choose $B=\{2,7,12\}$ and $C=\{3,5,10,12\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{5,10\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,5,6,14,15\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+12&=\{0,8,9,11,12,13,15\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+4=16$, so $D+B=\Z/16\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,15\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{0,8,9,11,12,13,15\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+1=16$, so $D+C=\Z/16\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 13\pmod{16}$. Since $\gcd(4,16)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 11=1+2\cdot 16$, the inverse of $3$ is $11$; the last two values are $-11\equiv 5$ and $4\cdot 11\equiv 12\pmod{16}$. The normalization multiset is $(4,13,5,12)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $16\cdot 8/1=128$ members.

\paragraph{Conclusion for modulus 16.} The distinct minima are $2,3,4$, hence these orbits are disjoint. Their total is $320$, and $6\cdot 320-16\cdot 8\cdot(16-2)=128\ge0$.

\clearpage
\subsection*{Modulus 18: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/18\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,16,17\}.\]
Choose $B=\{4,9,14,17\}$ and $C=\{0,3,6,11,15\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,5,8,10,13\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{2,3,4,5,6\}\\
D+9&=\{7,8,9,10,11\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{0,1,15,16,17\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+5+3=18$, so $D+B=\Z/18\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,8,9,11,12,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,16,17\}\\
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+11&=\{9,10,11,12,13\}\\
D+15&=\{13,14,15,16,17\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+5+2=18$, so $D+C=\Z/18\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 17\pmod{18}$. Since $\gcd(2,18)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 18$, the inverse of $1$ is $1$; the last two values are $-1\equiv 17$ and $2\cdot 1\equiv 2\pmod{18}$. The normalization multiset is $(2,17,17,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $18\cdot 6/2=54$ members.

\clearpage
\subsection*{Modulus 18: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/18\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,15,16,17\}.\]
Choose $B=\{0,5,11\}$ and $C=\{0,4,9,14\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{5,6,11\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,15,16,17\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6=18$, so $D+B=\Z/18\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,9,10,14\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,15,16,17\}\\
D+4&=\{1,2,3,4,5,6,7\}\\
D+9&=\{6,7,8,9,10,11,12\}\\
D+14&=\{11,12,13,14,15,16,17\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+2=18$, so $D+C=\Z/18\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 16\pmod{18}$. Since $\gcd(3,18)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $\gcd(2,18)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,16)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $18\cdot 6/1=108$ members.

\clearpage
\subsection*{Modulus 18: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/18\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,14,15,17\}.\]
Choose $B=\{0,6,12\}$ and $C=\{0,9,11,16\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{6,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,14,15,17\}\\
D+6&=\{2,3,5,6,7,9,10\}\\
D+12&=\{8,9,11,12,13,15,16\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5=18$, so $D+B=\Z/18\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9,11,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,14,15,17\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+16&=\{1,2,12,13,15,16,17\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+2+2=18$, so $D+C=\Z/18\Z$.
The two families are therefore subfactors, and $|B|=3\ne 4=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 15\pmod{18}$. Since $\gcd(4,18)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $\gcd(3,18)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,15)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $18\cdot 6/1=108$ members.

\clearpage
\subsection*{Modulus 18: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/18\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,13,14,17\}.\]
Choose $B=\{0,2,9,11\}$ and $C=\{2,5,8,11,14,17\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,7,9,11\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,13,14,17\}\\
D+2&=\{1,2,3,6,7,15,16\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+11&=\{6,7,10,11,12,15,16\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+2=18$, so $D+B=\Z/18\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,15,16\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{0,1,9,10,13,14,15\}\\
D+17&=\{0,3,4,12,13,16,17\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+1+1+1=18$, so $D+C=\Z/18\Z$.
The two families are therefore subfactors, and $|B|=4\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 14\pmod{18}$. Since $5\cdot 11=1+3\cdot 18$, the inverse of $5$ is $11$; the next two values are $11$ and $1-11\equiv 8\pmod{18}$. Since $\gcd(4,18)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,14,11,8)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $18\cdot 6/1=108$ members.

\paragraph{Conclusion for modulus 18.} The distinct minima are $2,3,4,5$, hence these orbits are disjoint. Their total is $378$, and $6\cdot 378-18\cdot 6\cdot(18-2)=540\ge0$.

\clearpage
\subsection*{Modulus 20: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/20\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,18,19\}.\]
Choose $B=\{2,5,10,14,18\}$ and $C=\{0,5,8,11,14,17\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,8,9,12,13,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{0,16,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+5+4+3=20$, so $D+B=\Z/20\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,5,6,8,9,11,12,14,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,18,19\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+3+3+3+1=20$, so $D+C=\Z/20\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 19\pmod{20}$. Since $\gcd(2,20)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 20$, the inverse of $1$ is $1$; the last two values are $-1\equiv 19$ and $2\cdot 1\equiv 2\pmod{20}$. The normalization multiset is $(2,19,19,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $20\cdot 8/2=80$ members.

\clearpage
\subsection*{Modulus 20: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/20\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,17,18,19\}.\]
Choose $B=\{1,5,11,17\}$ and $C=\{2,6,10,14,18\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,6,10,12,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,18,19\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+17&=\{0,14,15,16,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+6+3=20$, so $D+B=\Z/20\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,8,12,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,19\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+18&=\{0,1,15,16,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+4+1=20$, so $D+C=\Z/20\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 18\pmod{20}$. Since $3\cdot 7=1+1\cdot 20$, the inverse of $3$ is $7$; the next two values are $7$ and $1-7\equiv 14\pmod{20}$. Since $\gcd(2,20)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,18,7,14)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $20\cdot 8/1=160$ members.

\clearpage
\subsection*{Modulus 20: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/20\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,16,17,19\}.\]
Choose $B=\{5,11,17,19\}$ and $C=\{3,5,10,16,18\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,12,14\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{1,2,4,5,6,8,9\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+17&=\{0,1,13,14,16,17,18\}\\
D+19&=\{0,2,3,15,16,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+2=20$, so $D+B=\Z/20\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,11,13,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,19\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+16&=\{0,12,13,15,16,17,19\}\\
D+18&=\{1,2,14,15,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+4+1=20$, so $D+C=\Z/20\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 17\pmod{20}$. Since $\gcd(4,20)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 7=1+1\cdot 20$, the inverse of $3$ is $7$; the last two values are $-7\equiv 13$ and $4\cdot 7\equiv 8\pmod{20}$. The normalization multiset is $(4,17,13,8)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $20\cdot 8/1=160$ members.

\clearpage
\subsection*{Modulus 20: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/20\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,15,16,19\}.\]
Choose $B=\{7,9,17,19\}$ and $C=\{4,7,10,16,18\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,8,10,12\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+7&=\{2,3,6,7,8,11,12\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+17&=\{1,2,12,13,16,17,18\}\\
D+19&=\{0,3,4,14,15,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+3=20$, so $D+B=\Z/20\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,11,12,14\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,3,4,5,8,9,19\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+16&=\{0,1,11,12,15,16,17\}\\
D+18&=\{2,3,13,14,17,18,19\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+2=20$, so $D+C=\Z/20\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 16\pmod{20}$. Since $\gcd(5,20)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $\gcd(4,20)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,16)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $20\cdot 8/1=160$ members.

\paragraph{Conclusion for modulus 20.} The distinct minima are $2,3,4,5$, hence these orbits are disjoint. Their total is $560$, and $6\cdot 560-20\cdot 8\cdot(20-2)=480\ge0$.

\clearpage
\subsection*{Modulus 21: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/21\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,19,20\}.\]
Choose $B=\{2,5,10,14,19\}$ and $C=\{2,5,8,11,14,17,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,8,9,12,14,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+19&=\{0,17,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+5+4+4=21$, so $D+B=\Z/21\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{0,1,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+3+3+1=21$, so $D+C=\Z/21\Z$.
The two families are therefore subfactors, and $|B|=5\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 20\pmod{21}$. Since $2\cdot 11=1+1\cdot 21$, the inverse of $2$ is $11$; the next two values are $11$ and $1-11\equiv 11\pmod{21}$. Since $1\cdot 1=1+0\cdot 21$, the inverse of $1$ is $1$; the last two values are $-1\equiv 20$ and $2\cdot 1\equiv 2\pmod{21}$. The normalization multiset is $(2,20,11,11,20,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $21\cdot 12/2=126$ members.

\clearpage
\subsection*{Modulus 21: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/21\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,18,19,20\}.\]
Choose $B=\{5,11,16,20\}$ and $C=\{2,6,10,14,19\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,9,11,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+16&=\{13,14,15,16,17,18,19\}\\
D+20&=\{0,1,2,17,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+3=21$, so $D+B=\Z/21\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,8,9,12,13,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,20\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+19&=\{0,1,16,17,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+4+2=21$, so $D+C=\Z/21\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 19\pmod{21}$. Since $\gcd(3,21)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $2\cdot 11=1+1\cdot 21$, the inverse of $2$ is $11$; the last two values are $-11\equiv 10$ and $3\cdot 11\equiv 12\pmod{21}$. The normalization multiset is $(3,19,10,12)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $21\cdot 12/1=252$ members.

\clearpage
\subsection*{Modulus 21: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/21\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,17,18,20\}.\]
Choose $B=\{5,11,13,18,20\}$ and $C=\{3,5,10,12,17,19\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,9,13,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{1,2,4,5,6,8,9\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+18&=\{0,1,14,15,17,18,19\}\\
D+20&=\{0,2,3,16,17,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+3+2=21$, so $D+B=\Z/21\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9,12,14,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,20\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+17&=\{0,13,14,16,17,18,20\}\\
D+19&=\{1,2,15,16,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+3+2+1=21$, so $D+C=\Z/21\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 18\pmod{21}$. Since $4\cdot 16=1+3\cdot 21$, the inverse of $4$ is $16$; the next two values are $16$ and $1-16\equiv 6\pmod{21}$. Since $\gcd(3,21)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,18,16,6)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $21\cdot 12/1=252$ members.

\clearpage
\subsection*{Modulus 21: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/21\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,16,17,20\}.\]
Choose $B=\{4,7,10,17,19\}$ and $C=\{2,5,8,11,14,17,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,7,9,10,12,13,15\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,3,4,5,8,9,20\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+17&=\{0,1,12,13,16,17,18\}\\
D+19&=\{2,3,14,15,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+1=21$, so $D+B=\Z/21\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,18,19\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{0,1,12,13,16,17,18\}\\
D+20&=\{0,3,4,15,16,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+1+1+1=21$, so $D+C=\Z/21\Z$.
The two families are therefore subfactors, and $|B|=5\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 17\pmod{21}$. Since $5\cdot 17=1+4\cdot 21$, the inverse of $5$ is $17$; the next two values are $17$ and $1-17\equiv 5\pmod{21}$. Since $4\cdot 16=1+3\cdot 21$, the inverse of $4$ is $16$; the last two values are $-16\equiv 5$ and $5\cdot 16\equiv 17\pmod{21}$. The normalization multiset is $(5,17,17,5,5,17)$. Its minimum is $5$ and the value $5$ occurs $3$ times. Thus the stabilizer has order $3$, and this affine orbit has $21\cdot 12/3=84$ members.

\clearpage
\subsection*{Modulus 21: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/21\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,14,15,20\}.\]
Choose $B=\{2,6,10,14,19\}$ and $C=\{1,4,9,12,17,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,8,9,12,13,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,8,9,16,17\}\\
D+6&=\{0,5,6,7,12,13,20\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+14&=\{0,7,8,13,14,15,20\}\\
D+19&=\{4,5,12,13,18,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+3+2+2=21$, so $D+B=\Z/21\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,5,8,11,13,16,19\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,7,8,15,16\}\\
D+4&=\{3,4,5,10,11,18,19\}\\
D+9&=\{2,3,8,9,10,15,16\}\\
D+12&=\{5,6,11,12,13,18,19\}\\
D+17&=\{2,3,10,11,16,17,18\}\\
D+20&=\{0,5,6,13,14,19,20\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+1+3+1+2=21$, so $D+C=\Z/21\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 15\pmod{21}$. Since $\gcd(7,21)=7$, the two choices with denominator $\pm 7$ are inadmissible. Since $\gcd(6,21)=3$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,15)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $21\cdot 12/1=252$ members.

\paragraph{Conclusion for modulus 21.} The distinct minima are $2,3,4,5,7$, hence these orbits are disjoint. Their total is $966$, and $6\cdot 966-21\cdot 12\cdot(21-2)=1008\ge0$.

\clearpage
\subsection*{Modulus 22: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/22\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,20,21\}.\]
Choose $B=\{2,6,10,14,17,20\}$ and $C=\{2,5,8,11,14,18,21\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,6,7,8,10,11,12,14,15,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+6&=\{4,5,6,7,8\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{0,18,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+4+4+3+2=22$, so $D+B=\Z/22\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,9,10,12,13,16,19\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{16,17,18,19,20\}\\
D+21&=\{0,1,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+3+4+1=22$, so $D+C=\Z/22\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 21\pmod{22}$. Since $\gcd(2,22)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 22$, the inverse of $1$ is $1$; the last two values are $-1\equiv 21$ and $2\cdot 1\equiv 2\pmod{22}$. The normalization multiset is $(2,21,21,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $22\cdot 10/2=110$ members.

\clearpage
\subsection*{Modulus 22: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/22\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,19,20,21\}.\]
Choose $B=\{5,11,17,21\}$ and $C=\{2,6,10,14,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,6,10,12,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+21&=\{0,1,2,18,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+3=22$, so $D+B=\Z/22\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,6,8,10,12,14,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,21\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+20&=\{0,1,17,18,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+4+3=22$, so $D+C=\Z/22\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 20\pmod{22}$. Since $3\cdot 15=1+2\cdot 22$, the inverse of $3$ is $15$; the next two values are $15$ and $1-15\equiv 8\pmod{22}$. Since $\gcd(2,22)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,20,15,8)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $22\cdot 10/1=220$ members.

\clearpage
\subsection*{Modulus 22: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/22\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,18,19,21\}.\]
Choose $B=\{5,11,13,19,21\}$ and $C=\{3,5,10,12,18,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,10,14,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{1,2,4,5,6,8,9\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+19&=\{0,1,15,16,18,19,20\}\\
D+21&=\{0,2,3,17,18,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+4+2=22$, so $D+B=\Z/22\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,13,15,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,21\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+18&=\{0,14,15,17,18,19,21\}\\
D+20&=\{1,2,16,17,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+3+3+1=22$, so $D+C=\Z/22\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 19\pmod{22}$. Since $\gcd(4,22)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 15=1+2\cdot 22$, the inverse of $3$ is $15$; the last two values are $-15\equiv 7$ and $4\cdot 15\equiv 16\pmod{22}$. The normalization multiset is $(4,19,7,16)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $22\cdot 10/1=220$ members.

\clearpage
\subsection*{Modulus 22: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/22\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,17,18,21\}.\]
Choose $B=\{7,10,18,21\}$ and $C=\{4,7,10,18,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,8,11,14\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+18&=\{0,1,13,14,17,18,19\}\\
D+21&=\{0,3,4,16,17,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+4=22$, so $D+B=\Z/22\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,10,11,13,14,16\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,3,4,5,8,9,21\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+18&=\{0,1,13,14,17,18,19\}\\
D+20&=\{2,3,15,16,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+2=22$, so $D+C=\Z/22\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 18\pmod{22}$. Since $5\cdot 9=1+2\cdot 22$, the inverse of $5$ is $9$; the next two values are $9$ and $1-9\equiv 14\pmod{22}$. Since $\gcd(4,22)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,18,9,14)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $22\cdot 10/1=220$ members.

\paragraph{Conclusion for modulus 22.} The distinct minima are $2,3,4,5$, hence these orbits are disjoint. Their total is $770$, and $6\cdot 770-22\cdot 10\cdot(22-2)=220\ge0$.

\clearpage
\subsection*{Modulus 24: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,22,23\}.\]
Choose $B=\{0,4,7,11,14,17,21\}$ and $C=\{2,5,8,11,14,17,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,6,7,10,11,13,14,17,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,22,23\}\\
D+4&=\{2,3,4,5,6\}\\
D+7&=\{5,6,7,8,9\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+21&=\{19,20,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+3+4+3+3+2=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{0,1,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+3+3+3+1=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 23\pmod{24}$. Since $\gcd(2,24)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 24$, the inverse of $1$ is $1$; the last two values are $-1\equiv 23$ and $2\cdot 1\equiv 2\pmod{24}$. The normalization multiset is $(2,23,23,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $24\cdot 8/2=96$ members.

\clearpage
\subsection*{Modulus 24: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,21,22,23\}.\]
Choose $B=\{0,7,14,20\}$ and $C=\{0,5,11,16,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{6,7,13,14,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,21,22,23\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+20&=\{17,18,19,20,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+7+3=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,6,9,11,15,16,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,21,22,23\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+16&=\{13,14,15,16,17,18,19\}\\
D+20&=\{17,18,19,20,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+5+1=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 22\pmod{24}$. Since $\gcd(3,24)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $\gcd(2,24)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,22)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $24\cdot 8/1=192$ members.

\clearpage
\subsection*{Modulus 24: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,20,21,23\}.\]
Choose $B=\{5,7,13,18,23\}$ and $C=\{0,5,7,14,16,22\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,8,10,11,13,16,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+23&=\{0,2,3,19,20,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+5+3=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,11,14,15,16,17,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,20,21,23\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+16&=\{12,13,15,16,17,19,20\}\\
D+22&=\{1,2,18,19,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+3+1=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 21\pmod{24}$. Since $\gcd(4,24)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $\gcd(3,24)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,21)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $24\cdot 8/1=192$ members.

\clearpage
\subsection*{Modulus 24: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,19,20,23\}.\]
Choose $B=\{0,7,14,17\}$ and $C=\{2,5,8,11,14,17,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,7,10,14,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,19,20,23\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+4=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,21,22\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{0,1,15,16,19,20,21\}\\
D+23&=\{0,3,4,18,19,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+1+1+1=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=4\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 20\pmod{24}$. Since $5\cdot 5=1+1\cdot 24$, the inverse of $5$ is $5$; the next two values are $5$ and $1-5\equiv 20\pmod{24}$. Since $\gcd(4,24)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,20,5,20)$. Its minimum is $5$ and the value $5$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $24\cdot 8/2=96$ members.

\clearpage
\subsection*{Modulus 24: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,18,19,23\}.\]
Choose $B=\{9,11,13,20,23\}$ and $C=\{0,7,10,14,17,21\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,9,10,11,12,14\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+9&=\{3,4,8,9,10,14,15\}\\
D+11&=\{5,6,10,11,12,16,17\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+20&=\{1,2,14,15,19,20,21\}\\
D+23&=\{0,4,5,17,18,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+3=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,10,11,14,17,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,18,19,23\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+21&=\{2,3,15,16,20,21,22\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+2+2+2=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 19\pmod{24}$. Since $\gcd(6,24)=6$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 5=1+1\cdot 24$, the inverse of $5$ is $5$; the last two values are $-5\equiv 19$ and $6\cdot 5\equiv 6\pmod{24}$. The normalization multiset is $(6,19,19,6)$. Its minimum is $6$ and the value $6$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $24\cdot 8/2=96$ members.

\clearpage
\subsection*{Modulus 24: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/24\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,17,18,23\}.\]
Choose $B=\{0,2,11,14,22\}$ and $C=\{1,10,12,15,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,8,9,11,12,14,20,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,17,18,23\}\\
D+2&=\{1,2,3,8,9,19,20\}\\
D+11&=\{4,5,10,11,12,17,18\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+22&=\{4,5,15,16,21,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+4+2=24$, so $D+B=\Z/24\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,5,8,9,10,11,13,14,19,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,7,8,18,19\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+12&=\{5,6,11,12,13,18,19\}\\
D+15&=\{8,9,14,15,16,21,22\}\\
D+20&=\{2,3,13,14,19,20,21\}\\
D+23&=\{0,5,6,16,17,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+4+1+1=24$, so $D+C=\Z/24\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 18\pmod{24}$. Since $7\cdot 7=1+2\cdot 24$, the inverse of $7$ is $7$; the next two values are $7$ and $1-7\equiv 18\pmod{24}$. Since $\gcd(6,24)=6$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,18,7,18)$. Its minimum is $7$ and the value $7$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $24\cdot 8/2=96$ members.

\paragraph{Conclusion for modulus 24.} The distinct minima are $2,3,4,5,6,7$, hence these orbits are disjoint. Their total is $768$, and $6\cdot 768-24\cdot 8\cdot(24-2)=384\ge0$.

\clearpage
\subsection*{Modulus 25: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/25\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,23,24\}.\]
Choose $B=\{2,7,12,17,20,23\}$ and $C=\{0,3,6,10,14,18,22\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,5,6,8,10,11,13,15,16,18,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+7&=\{5,6,7,8,9\}\\
D+12&=\{10,11,12,13,14\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{0,21,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+5+5+3+2=25$, so $D+B=\Z/25\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,8,10,11,12,14,15,16,18,19,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,23,24\}\\
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{16,17,18,19,20\}\\
D+22&=\{20,21,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+4+4+4+2=25$, so $D+C=\Z/25\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 24\pmod{25}$. Since $2\cdot 13=1+1\cdot 25$, the inverse of $2$ is $13$; the next two values are $13$ and $1-13\equiv 13\pmod{25}$. Since $1\cdot 1=1+0\cdot 25$, the inverse of $1$ is $1$; the last two values are $-1\equiv 24$ and $2\cdot 1\equiv 2\pmod{25}$. The normalization multiset is $(2,24,13,13,24,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $25\cdot 20/2=250$ members.

\clearpage
\subsection*{Modulus 25: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/25\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,22,23,24\}.\]
Choose $B=\{6,10,17,24\}$ and $C=\{0,6,10,14,18\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,7,11,14,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+24&=\{0,1,2,21,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+7+7=25$, so $D+B=\Z/25\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,6,8,10,12,14,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,22,23,24\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+18&=\{15,16,17,18,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+4=25$, so $D+C=\Z/25\Z$.
The two families are therefore subfactors, and $|B|=4\ne 5=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 23\pmod{25}$. Since $3\cdot 17=1+2\cdot 25$, the inverse of $3$ is $17$; the next two values are $17$ and $1-17\equiv 9\pmod{25}$. Since $2\cdot 13=1+1\cdot 25$, the inverse of $2$ is $13$; the last two values are $-13\equiv 12$ and $3\cdot 13\equiv 14\pmod{25}$. The normalization multiset is $(3,23,17,9,12,14)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $25\cdot 20/1=500$ members.

\clearpage
\subsection*{Modulus 25: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/25\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,21,22,24\}.\]
Choose $B=\{3,9,11,17,23\}$ and $C=\{0,6,8,14,16,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,12,14,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,24\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+23&=\{1,2,19,20,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+5+4=25$, so $D+B=\Z/25\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,6,7,8,9,10,14,15,16,17,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,21,22,24\}\\
D+6&=\{2,3,5,6,7,9,10\}\\
D+8&=\{4,5,7,8,9,11,12\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+16&=\{12,13,15,16,17,19,20\}\\
D+23&=\{1,2,19,20,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+5+3+1=25$, so $D+C=\Z/25\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 22\pmod{25}$. Since $4\cdot 19=1+3\cdot 25$, the inverse of $4$ is $19$; the next two values are $19$ and $1-19\equiv 7\pmod{25}$. Since $3\cdot 17=1+2\cdot 25$, the inverse of $3$ is $17$; the last two values are $-17\equiv 8$ and $4\cdot 17\equiv 18\pmod{25}$. The normalization multiset is $(4,22,19,7,8,18)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $25\cdot 20/1=500$ members.

\clearpage
\subsection*{Modulus 25: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/25\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,20,21,24\}.\]
Choose $B=\{0,6,8,14,17,23\}$ and $C=\{1,4,7,10,13,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,8,9,11,14,15,17,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,20,21,24\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+23&=\{2,3,18,19,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+3+1=25$, so $D+B=\Z/25\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,7,9,10,12,13,16,19,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,5,6,21,22\}\\
D+4&=\{0,3,4,5,8,9,24\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+20&=\{0,15,16,19,20,21,24\}\\
D+23&=\{2,3,18,19,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+3+1=25$, so $D+C=\Z/25\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 21\pmod{25}$. Since $\gcd(5,25)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $4\cdot 19=1+3\cdot 25$, the inverse of $4$ is $19$; the last two values are $-19\equiv 6$ and $5\cdot 19\equiv 20\pmod{25}$. The normalization multiset is $(5,21,6,20)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $25\cdot 20/1=500$ members.

\clearpage
\subsection*{Modulus 25: certificate for $A_{10}=\{0,1,10\}$}
In $\Z/25\Z$ the difference mask is
\[D=\{0,\pm1,\pm 10,\pm(10-1)\}=\{0,1,9,10,15,16,24\}.\]
Choose $B=\{6,10,13,17,24\}$ and $C=\{0,6,12,14,18,20\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,7,11,14,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+6&=\{5,6,7,15,16,21,22\}\\
D+10&=\{0,1,9,10,11,19,20\}\\
D+13&=\{3,4,12,13,14,22,23\}\\
D+17&=\{1,2,7,8,16,17,18\}\\
D+24&=\{0,8,9,14,15,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+4+1=25$, so $D+B=\Z/25\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,4,6,8,12,14,18,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,9,10,15,16,24\}\\
D+6&=\{5,6,7,15,16,21,22\}\\
D+12&=\{2,3,11,12,13,21,22\}\\
D+14&=\{4,5,13,14,15,23,24\}\\
D+18&=\{2,3,8,9,17,18,19\}\\
D+20&=\{4,5,10,11,19,20,21\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+3+4+1=25$, so $D+C=\Z/25\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $10$ and $1-10\equiv 16\pmod{25}$. Since $\gcd(10,25)=5$, the two choices with denominator $\pm 10$ are inadmissible. Since $9\cdot 14=1+5\cdot 25$, the inverse of $9$ is $14$; the last two values are $-14\equiv 11$ and $10\cdot 14\equiv 15\pmod{25}$. The normalization multiset is $(10,16,11,15)$. Its minimum is $10$ and the value $10$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $25\cdot 20/1=500$ members.

\paragraph{Conclusion for modulus 25.} The distinct minima are $2,3,4,5,10$, hence these orbits are disjoint. Their total is $2250$, and $6\cdot 2250-25\cdot 20\cdot(25-2)=2000\ge0$.

\clearpage
\subsection*{Modulus 26: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/26\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,24,25\}.\]
Choose $B=\{0,3,6,10,14,18,23\}$ and $C=\{0,3,7,10,14,17,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,17,18,20,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,24,25\}\\
D+3&=\{1,2,3,4,5\}\\
D+6&=\{4,5,6,7,8\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{16,17,18,19,20\}\\
D+23&=\{21,22,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+4+4+4+3=26$, so $D+B=\Z/26\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,9,10,11,13,14,16,17,20,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,24,25\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+3+3+1=26$, so $D+C=\Z/26\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 25\pmod{26}$. Since $\gcd(2,26)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 26$, the inverse of $1$ is $1$; the last two values are $-1\equiv 25$ and $2\cdot 1\equiv 2\pmod{26}$. The normalization multiset is $(2,25,25,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $26\cdot 12/2=156$ members.

\clearpage
\subsection*{Modulus 26: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/26\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,23,24,25\}.\]
Choose $B=\{1,6,10,16,23\}$ and $C=\{0,6,10,14,18,22\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,7,9,10,13,15,17,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,24,25\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+16&=\{13,14,15,16,17,18,19\}\\
D+23&=\{0,20,21,22,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+4+6+4=26$, so $D+B=\Z/26\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,6,8,10,12,14,16,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,23,24,25\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+18&=\{15,16,17,18,19,20,21\}\\
D+22&=\{19,20,21,22,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+4+1=26$, so $D+C=\Z/26\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 24\pmod{26}$. Since $3\cdot 9=1+1\cdot 26$, the inverse of $3$ is $9$; the next two values are $9$ and $1-9\equiv 18\pmod{26}$. Since $\gcd(2,26)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,24,9,18)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $26\cdot 12/1=312$ members.

\clearpage
\subsection*{Modulus 26: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/26\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,22,23,25\}.\]
Choose $B=\{0,6,8,14,20\}$ and $C=\{5,11,13,18,23,25\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,12,14,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,22,23,25\}\\
D+6&=\{2,3,5,6,7,9,10\}\\
D+8&=\{4,5,7,8,9,11,12\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+20&=\{16,17,19,20,21,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+5+5=26$, so $D+B=\Z/26\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,10,12,13,14,18,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{1,2,4,5,6,8,9\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+23&=\{0,1,19,20,22,23,24\}\\
D+25&=\{0,2,3,21,22,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+4+4+2=26$, so $D+C=\Z/26\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 23\pmod{26}$. Since $\gcd(4,26)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 9=1+1\cdot 26$, the inverse of $3$ is $9$; the last two values are $-9\equiv 17$ and $4\cdot 9\equiv 10\pmod{26}$. The normalization multiset is $(4,23,17,10)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $26\cdot 12/1=312$ members.

\clearpage
\subsection*{Modulus 26: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/26\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,21,22,25\}.\]
Choose $B=\{5,11,13,23,25\}$ and $C=\{0,3,6,14,17,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,10,12,14,18,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+23&=\{1,2,18,19,22,23,24\}\\
D+25&=\{0,3,4,20,21,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+5+4=26$, so $D+B=\Z/26\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,8,9,11,14,17,20,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,21,22,25\}\\
D+3&=\{2,3,4,7,8,24,25\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+23&=\{1,2,18,19,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+6+3+1+1=26$, so $D+C=\Z/26\Z$.
The two families are therefore subfactors, and $|B|=5\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 22\pmod{26}$. Since $5\cdot 21=1+4\cdot 26$, the inverse of $5$ is $21$; the next two values are $21$ and $1-21\equiv 6\pmod{26}$. Since $\gcd(4,26)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,22,21,6)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $26\cdot 12/1=312$ members.

\clearpage
\subsection*{Modulus 26: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/26\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,19,20,25\}.\]
Choose $B=\{1,9,11,13,23,25\}$ and $C=\{0,2,5,10,14,18,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,4,8,10,12,14,16,22,24\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,7,8,20,21\}\\
D+9&=\{2,3,8,9,10,15,16\}\\
D+11&=\{4,5,10,11,12,17,18\}\\
D+13&=\{6,7,12,13,14,19,20\}\\
D+23&=\{3,4,16,17,22,23,24\}\\
D+25&=\{0,5,6,18,19,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+4+3+1=26$, so $D+B=\Z/26\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,8,9,10,12,13,14,16,18,21,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,19,20,25\}\\
D+2&=\{1,2,3,8,9,21,22\}\\
D+5&=\{4,5,6,11,12,24,25\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+18&=\{11,12,17,18,19,24,25\}\\
D+23&=\{3,4,16,17,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+3+3+1+1=26$, so $D+C=\Z/26\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 20\pmod{26}$. Since $7\cdot 15=1+4\cdot 26$, the inverse of $7$ is $15$; the next two values are $15$ and $1-15\equiv 12\pmod{26}$. Since $\gcd(6,26)=2$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,20,15,12)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $26\cdot 12/1=312$ members.

\paragraph{Conclusion for modulus 26.} The distinct minima are $2,3,4,5,7$, hence these orbits are disjoint. Their total is $1404$, and $6\cdot 1404-26\cdot 12\cdot(26-2)=936\ge0$.

\clearpage
\subsection*{Modulus 27: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/27\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,25,26\}.\]
Choose $B=\{1,5,8,11,16,19,23\}$ and $C=\{0,3,7,10,14,17,21,24\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,10,11,12,14,15,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,26\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+16&=\{14,15,16,17,18\}\\
D+19&=\{17,18,19,20,21\}\\
D+23&=\{21,22,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+3+3+5+3+4=27$, so $D+B=\Z/27\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,10,11,14,17,18,21,24\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,25,26\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+21&=\{19,20,21,22,23\}\\
D+24&=\{22,23,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+3+4+1=27$, so $D+C=\Z/27\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 26\pmod{27}$. Since $2\cdot 14=1+1\cdot 27$, the inverse of $2$ is $14$; the next two values are $14$ and $1-14\equiv 14\pmod{27}$. Since $1\cdot 1=1+0\cdot 27$, the inverse of $1$ is $1$; the last two values are $-1\equiv 26$ and $2\cdot 1\equiv 2\pmod{27}$. The normalization multiset is $(2,26,14,14,26,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $27\cdot 18/2=243$ members.

\clearpage
\subsection*{Modulus 27: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/27\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,24,25,26\}.\]
Choose $B=\{3,10,14,21,25\}$ and $C=\{1,5,11,15,19,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,7,11,15,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,1,2,3,4,5,6\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+21&=\{18,19,20,21,22,23,24\}\\
D+25&=\{0,1,22,23,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+7+2=27$, so $D+B=\Z/27\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,6,8,10,12,14,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,25,26\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+15&=\{12,13,14,15,16,17,18\}\\
D+19&=\{16,17,18,19,20,21,22\}\\
D+23&=\{20,21,22,23,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+6+4+4+2=27$, so $D+C=\Z/27\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 25\pmod{27}$. Since $\gcd(3,27)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $2\cdot 14=1+1\cdot 27$, the inverse of $2$ is $14$; the last two values are $-14\equiv 13$ and $3\cdot 14\equiv 15\pmod{27}$. The normalization multiset is $(3,25,13,15)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $27\cdot 18/1=486$ members.

\clearpage
\subsection*{Modulus 27: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/27\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,23,24,26\}.\]
Choose $B=\{3,5,12,14,19,21\}$ and $C=\{3,5,11,13,18,23,25\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,7,9,11,14,16,18\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,26\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+19&=\{15,16,18,19,20,22,23\}\\
D+21&=\{17,18,20,21,22,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+4+4+3=27$, so $D+B=\Z/27\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,10,12,13,14,15,18,20,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,26\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+23&=\{0,19,20,22,23,24,26\}\\
D+25&=\{1,2,21,22,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+3+4+3+1=27$, so $D+C=\Z/27\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 24\pmod{27}$. Since $4\cdot 7=1+1\cdot 27$, the inverse of $4$ is $7$; the next two values are $7$ and $1-7\equiv 21\pmod{27}$. Since $\gcd(3,27)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,24,7,21)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $27\cdot 18/1=486$ members.

\clearpage
\subsection*{Modulus 27: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/27\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,22,23,26\}.\]
Choose $B=\{5,11,13,23,25\}$ and $C=\{3,5,11,14,17,20,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,8,10,12,14,18,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+23&=\{0,1,18,19,22,23,24\}\\
D+25&=\{2,3,20,21,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+6=27$, so $D+B=\Z/27\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,11,12,14,15,17,18,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,7,8,25,26\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+23&=\{0,1,18,19,22,23,24\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+3+2+1=27$, so $D+C=\Z/27\Z$.
The two families are therefore subfactors, and $|B|=5\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 23\pmod{27}$. Since $5\cdot 11=1+2\cdot 27$, the inverse of $5$ is $11$; the next two values are $11$ and $1-11\equiv 17\pmod{27}$. Since $4\cdot 7=1+1\cdot 27$, the inverse of $4$ is $7$; the last two values are $-7\equiv 20$ and $5\cdot 7\equiv 8\pmod{27}$. The normalization multiset is $(5,23,11,17,20,8)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $27\cdot 18/1=486$ members.

\clearpage
\subsection*{Modulus 27: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/27\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,21,22,26\}.\]
Choose $B=\{0,3,7,10,14,17\}$ and $C=\{1,5,9,13,17,21,24\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,7,10,11,14,17\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,21,22,26\}\\
D+3&=\{2,3,4,8,9,24,25\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+17&=\{11,12,16,17,18,22,23\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+3+4+3+3=27$, so $D+B=\Z/27\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,11,12,15,16,19,20,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,6,7,22,23\}\\
D+5&=\{0,4,5,6,10,11,26\}\\
D+9&=\{3,4,8,9,10,14,15\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+21&=\{0,15,16,20,21,22,26\}\\
D+24&=\{2,3,18,19,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+2+2+2=27$, so $D+C=\Z/27\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 22\pmod{27}$. Since $\gcd(6,27)=3$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 11=1+2\cdot 27$, the inverse of $5$ is $11$; the last two values are $-11\equiv 16$ and $6\cdot 11\equiv 12\pmod{27}$. The normalization multiset is $(6,22,16,12)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $27\cdot 18/1=486$ members.

\paragraph{Conclusion for modulus 27.} The distinct minima are $2,3,4,5,6$, hence these orbits are disjoint. Their total is $2187$, and $6\cdot 2187-27\cdot 18\cdot(27-2)=972\ge0$.

\clearpage
\subsection*{Modulus 28: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/28\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,26,27\}.\]
Choose $B=\{2,6,11,14,18,22,27\}$ and $C=\{0,3,7,10,14,17,21,25\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,7,8,9,11,12,13,16,20,21,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+6&=\{4,5,6,7,8\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{16,17,18,19,20\}\\
D+22&=\{20,21,22,23,24\}\\
D+27&=\{0,1,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+5+3+4+4+3=28$, so $D+B=\Z/28\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,10,11,14,15,17,18,21,22,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,26,27\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+21&=\{19,20,21,22,23\}\\
D+25&=\{23,24,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+3+4+2=28$, so $D+C=\Z/28\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 27\pmod{28}$. Since $\gcd(2,28)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 28$, the inverse of $1$ is $1$; the last two values are $-1\equiv 27$ and $2\cdot 1\equiv 2\pmod{28}$. The normalization multiset is $(2,27,27,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $28\cdot 12/2=168$ members.

\clearpage
\subsection*{Modulus 28: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/28\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,25,26,27\}.\]
Choose $B=\{3,10,14,21,25\}$ and $C=\{1,5,11,15,19,23\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,7,11,15,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,1,2,3,4,5,6\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+21&=\{18,19,20,21,22,23,24\}\\
D+25&=\{0,22,23,24,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+7+3=28$, so $D+B=\Z/28\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,6,8,10,12,14,18,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,26,27\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+15&=\{12,13,14,15,16,17,18\}\\
D+19&=\{16,17,18,19,20,21,22\}\\
D+23&=\{20,21,22,23,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+6+4+4+3=28$, so $D+C=\Z/28\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 26\pmod{28}$. Since $3\cdot 19=1+2\cdot 28$, the inverse of $3$ is $19$; the next two values are $19$ and $1-19\equiv 10\pmod{28}$. Since $\gcd(2,28)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,26,19,10)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $28\cdot 12/1=336$ members.

\clearpage
\subsection*{Modulus 28: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/28\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,24,25,27\}.\]
Choose $B=\{1,6,11,13,21,23\}$ and $C=\{3,5,12,14,19,21,26\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,7,8,10,12,15,17,20,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,25,26\}\\
D+6&=\{2,3,5,6,7,9,10\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+21&=\{17,18,20,21,22,24,25\}\\
D+23&=\{19,20,22,23,24,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+3+5+3=28$, so $D+B=\Z/28\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9,11,12,14,16,18,21,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,27\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+19&=\{15,16,18,19,20,22,23\}\\
D+21&=\{17,18,20,21,22,24,25\}\\
D+26&=\{1,2,22,23,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+4+4+3+1=28$, so $D+C=\Z/28\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 25\pmod{28}$. Since $\gcd(4,28)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 19=1+2\cdot 28$, the inverse of $3$ is $19$; the last two values are $-19\equiv 9$ and $4\cdot 19\equiv 20\pmod{28}$. The normalization multiset is $(4,25,9,20)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $28\cdot 12/1=336$ members.

\clearpage
\subsection*{Modulus 28: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/28\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,23,24,27\}.\]
Choose $B=\{0,3,6,14,17,20\}$ and $C=\{3,5,11,14,17,23,25\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,6,8,11,14,17,20\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,23,24,27\}\\
D+3&=\{2,3,4,7,8,26,27\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{15,16,19,20,21,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+6+5+2=28$, so $D+B=\Z/28\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,11,12,14,18,20,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,7,8,26,27\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+23&=\{0,18,19,22,23,24,27\}\\
D+25&=\{1,2,20,21,24,25,26\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+3+2+2=28$, so $D+C=\Z/28\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 24\pmod{28}$. Since $5\cdot 17=1+3\cdot 28$, the inverse of $5$ is $17$; the next two values are $17$ and $1-17\equiv 12\pmod{28}$. Since $\gcd(4,28)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,24,17,12)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $28\cdot 12/1=336$ members.

\clearpage
\subsection*{Modulus 28: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/28\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,22,23,27\}.\]
Choose $B=\{7,9,11,19,23,26\}$ and $C=\{0,3,7,10,14,17,21,24\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,8,10,12,14,15,16,17,19\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+7&=\{1,2,6,7,8,12,13\}\\
D+9&=\{3,4,8,9,10,14,15\}\\
D+11&=\{5,6,10,11,12,16,17\}\\
D+19&=\{13,14,18,19,20,24,25\}\\
D+23&=\{0,1,17,18,22,23,24\}\\
D+26&=\{3,4,20,21,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+5+3+3=28$, so $D+B=\Z/28\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,10,11,14,17,18,21,24\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,22,23,27\}\\
D+3&=\{2,3,4,8,9,25,26\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+21&=\{15,16,20,21,22,26,27\}\\
D+24&=\{1,2,18,19,23,24,25\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+3+4+3+2+1+1=28$, so $D+C=\Z/28\Z$.
The two families are therefore subfactors, and $|B|=6\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 23\pmod{28}$. Since $\gcd(6,28)=2$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 17=1+3\cdot 28$, the inverse of $5$ is $17$; the last two values are $-17\equiv 11$ and $6\cdot 17\equiv 18\pmod{28}$. The normalization multiset is $(6,23,11,18)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $28\cdot 12/1=336$ members.

\paragraph{Conclusion for modulus 28.} The distinct minima are $2,3,4,5,6$, hence these orbits are disjoint. Their total is $1512$, and $6\cdot 1512-28\cdot 12\cdot(28-2)=336\ge0$.

\clearpage
\subsection*{Modulus 30: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,28,29\}.\]
Choose $B=\{1,5,9,14,17,21,26\}$ and $C=\{0,3,7,10,14,18,21,26\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,7,8,9,12,13,16,17,20,21,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,29\}\\
D+5&=\{3,4,5,6,7\}\\
D+9&=\{7,8,9,10,11\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+21&=\{19,20,21,22,23\}\\
D+26&=\{24,25,26,27,28\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+4+5+3+4+5=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,7,8,10,11,12,14,15,16,18,19,21,23,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,28,29\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+18&=\{16,17,18,19,20\}\\
D+21&=\{19,20,21,22,23\}\\
D+26&=\{24,25,26,27,28\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+4+3+4=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 29\pmod{30}$. Since $\gcd(2,30)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 30$, the inverse of $1$ is $1$; the last two values are $-1\equiv 29$ and $2\cdot 1\equiv 2\pmod{30}$. The normalization multiset is $(2,29,29,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $30\cdot 8/2=120$ members.

\clearpage
\subsection*{Modulus 30: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,27,28,29\}.\]
Choose $B=\{6,13,18,24,29\}$ and $C=\{3,10,14,18,22,26\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{5,6,7,11,12,16,18,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+6&=\{3,4,5,6,7,8,9\}\\
D+13&=\{10,11,12,13,14,15,16\}\\
D+18&=\{15,16,17,18,19,20,21\}\\
D+24&=\{21,22,23,24,25,26,27\}\\
D+29&=\{0,1,2,26,27,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+6+5=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,7,8,11,12,15,16,19,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,1,2,3,4,5,6\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+18&=\{15,16,17,18,19,20,21\}\\
D+22&=\{19,20,21,22,23,24,25\}\\
D+26&=\{23,24,25,26,27,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+4+4+4=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=5\ne 6=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 28\pmod{30}$. Since $\gcd(3,30)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $\gcd(2,30)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,28)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $30\cdot 8/1=240$ members.

\clearpage
\subsection*{Modulus 30: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,26,27,29\}.\]
Choose $B=\{1,3,9,11,16,21,26\}$ and $C=\{3,5,10,12,18,20,26,28\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,10,12,13,15,17,18,20,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,4,5,27,28\}\\
D+3&=\{0,2,3,4,6,7,29\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+16&=\{12,13,15,16,17,19,20\}\\
D+21&=\{17,18,20,21,22,24,25\}\\
D+26&=\{0,22,23,25,26,27,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+3+4+5+2=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,13,14,15,16,17,18,21,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,29\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+26&=\{0,22,23,25,26,27,29\}\\
D+28&=\{1,2,24,25,27,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+3+5+3+3+1=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 27\pmod{30}$. Since $\gcd(4,30)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $\gcd(3,30)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,27)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $30\cdot 8/1=240$ members.

\clearpage
\subsection*{Modulus 30: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,25,26,29\}.\]
Choose $B=\{0,3,10,12,18,20,27\}$ and $C=\{0,3,6,9,12,15,22,24\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,7,8,9,10,12,15,17,18,20,24,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,25,26,29\}\\
D+3&=\{2,3,4,7,8,28,29\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+12&=\{7,8,11,12,13,16,17\}\\
D+18&=\{13,14,17,18,19,22,23\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+27&=\{1,2,22,23,26,27,28\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+4+4+3+1=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,7,9,10,12,13,15,16,18,19,21,22,24\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,25,26,29\}\\
D+3&=\{2,3,4,7,8,28,29\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+12&=\{7,8,11,12,13,16,17\}\\
D+15&=\{10,11,14,15,16,19,20\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+24&=\{19,20,23,24,25,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+3+5+1=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 26\pmod{30}$. Since $\gcd(5,30)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $\gcd(4,30)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,26)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $30\cdot 8/1=240$ members.

\clearpage
\subsection*{Modulus 30: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,24,25,29\}.\]
Choose $B=\{5,7,9,16,19,23,26\}$ and $C=\{0,3,7,10,14,18,22,26\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,9,10,11,12,14,16,17,18,19,21\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{0,4,5,6,10,11,29\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+9&=\{3,4,8,9,10,14,15\}\\
D+16&=\{10,11,15,16,17,21,22\}\\
D+19&=\{13,14,18,19,20,24,25\}\\
D+23&=\{17,18,22,23,24,28,29\}\\
D+26&=\{1,2,20,21,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+5+2+2=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,10,11,12,14,15,16,18,19,22,23,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,24,25,29\}\\
D+3&=\{2,3,4,8,9,27,28\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+22&=\{16,17,21,22,23,27,28\}\\
D+26&=\{1,2,20,21,25,26,27\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+3+4+3+3+2+1=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 25\pmod{30}$. Since $\gcd(6,30)=6$, the two choices with denominator $\pm 6$ are inadmissible. Since $\gcd(5,30)=5$, the two choices with denominator $\pm 5$ are inadmissible. The normalization multiset is $(6,25)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $30\cdot 8/1=240$ members.

\clearpage
\subsection*{Modulus 30: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/30\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,23,24,29\}.\]
Choose $B=\{0,3,5,14,18,22\}$ and $C=\{1,11,13,16,21,26,29\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,8,9,11,13,14,15,17,18,19,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,23,24,29\}\\
D+3&=\{2,3,4,9,10,26,27\}\\
D+5&=\{4,5,6,11,12,28,29\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+18&=\{11,12,17,18,19,24,25\}\\
D+22&=\{15,16,21,22,23,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+6+4+2=30$, so $D+B=\Z/30\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,5,8,10,12,13,15,16,18,20,25,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,7,8,24,25\}\\
D+11&=\{4,5,10,11,12,17,18\}\\
D+13&=\{6,7,12,13,14,19,20\}\\
D+16&=\{9,10,15,16,17,22,23\}\\
D+21&=\{14,15,20,21,22,27,28\}\\
D+26&=\{2,3,19,20,25,26,27\}\\
D+29&=\{0,5,6,22,23,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+3+2+1=30$, so $D+C=\Z/30\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 24\pmod{30}$. Since $7\cdot 13=1+3\cdot 30$, the inverse of $7$ is $13$; the next two values are $13$ and $1-13\equiv 18\pmod{30}$. Since $\gcd(6,30)=6$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,24,13,18)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $30\cdot 8/1=240$ members.

\paragraph{Conclusion for modulus 30.} The distinct minima are $2,3,4,5,6,7$, hence these orbits are disjoint. Their total is $1320$, and $6\cdot 1320-30\cdot 8\cdot(30-2)=1200\ge0$.

\clearpage
\subsection*{Modulus 32: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,30,31\}.\]
Choose $B=\{1,5,8,11,14,17,22,26,30\}$ and $C=\{0,3,7,10,14,17,20,23,26,29\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,21,22,25,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,31\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+22&=\{20,21,22,23,24\}\\
D+26&=\{24,25,26,27,28\}\\
D+30&=\{0,28,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $5+4+3+3+3+3+5+4+2=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,9,10,11,12,13,14,15,16,17,19,20,22,23,26,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,30,31\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+26&=\{24,25,26,27,28\}\\
D+29&=\{27,28,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+3+3+3+3+1=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 31\pmod{32}$. Since $\gcd(2,32)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 32$, the inverse of $1$ is $1$; the last two values are $-1\equiv 31$ and $2\cdot 1\equiv 2\pmod{32}$. The normalization multiset is $(2,31,31,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $32\cdot 16/2=256$ members.

\clearpage
\subsection*{Modulus 32: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,29,30,31\}.\]
Choose $B=\{3,7,14,20,25,29\}$ and $C=\{1,5,9,14,20,24,28\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,7,9,11,13,15,17,18,22,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,1,2,3,4,5,6\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+25&=\{22,23,24,25,26,27,28\}\\
D+29&=\{0,26,27,28,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+7+6+5+3=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,6,8,9,10,11,13,14,15,19,23,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,3,4,30,31\}\\
D+5&=\{2,3,4,5,6,7,8\}\\
D+9&=\{6,7,8,9,10,11,12\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+24&=\{21,22,23,24,25,26,27\}\\
D+28&=\{25,26,27,28,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+5+6+4+2=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 30\pmod{32}$. Since $3\cdot 11=1+1\cdot 32$, the inverse of $3$ is $11$; the next two values are $11$ and $1-11\equiv 22\pmod{32}$. Since $\gcd(2,32)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,30,11,22)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $32\cdot 16/1=512$ members.

\clearpage
\subsection*{Modulus 32: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,28,29,31\}.\]
Choose $B=\{4,10,16,18,23,25,31\}$ and $C=\{3,5,10,12,20,22,27,29\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,9,12,13,14,15,19,21,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,1,3,4,5,7,8\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+16&=\{12,13,15,16,17,19,20\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+23&=\{19,20,22,23,24,26,27\}\\
D+25&=\{21,22,24,25,26,28,29\}\\
D+31&=\{0,2,3,27,28,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+3+4+3+3=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,8,9,10,12,15,17,19,22,24,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,31\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+29&=\{0,1,25,26,28,29,30\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+3+6+4+3+1=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 29\pmod{32}$. Since $\gcd(4,32)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 11=1+1\cdot 32$, the inverse of $3$ is $11$; the last two values are $-11\equiv 21$ and $4\cdot 11\equiv 12\pmod{32}$. The normalization multiset is $(4,29,21,12)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $32\cdot 16/1=512$ members.

\clearpage
\subsection*{Modulus 32: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,27,28,31\}.\]
Choose $B=\{3,5,11,17,19,26,28\}$ and $C=\{3,5,11,14,17,20,23,26,29\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,7,8,9,11,12,14,15,16,17,21,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,7,8,30,31\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+26&=\{21,22,25,26,27,30,31\}\\
D+28&=\{0,1,23,24,27,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+5+5+3+2=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,11,12,14,15,17,18,20,21,23,24,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,7,8,30,31\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+23&=\{18,19,22,23,24,27,28\}\\
D+26&=\{21,22,25,26,27,30,31\}\\
D+29&=\{1,2,24,25,28,29,30\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+3+3+3+1+1=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=7\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 28\pmod{32}$. Since $5\cdot 13=1+2\cdot 32$, the inverse of $5$ is $13$; the next two values are $13$ and $1-13\equiv 20\pmod{32}$. Since $\gcd(4,32)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,28,13,20)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $32\cdot 16/1=512$ members.

\clearpage
\subsection*{Modulus 32: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,26,27,31\}.\]
Choose $B=\{3,5,7,17,20,24,27\}$ and $C=\{0,4,7,14,16,18,25,29\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,10,12,13,14,15,17,19,20,21,22,24\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,8,9,29,30\}\\
D+5&=\{0,4,5,6,10,11,31\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+24&=\{18,19,23,24,25,29,30\}\\
D+27&=\{0,1,21,22,26,27,28\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+5+7+1+2=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,7,9,10,11,12,13,14,15,16,18,21,22,25,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,26,27,31\}\\
D+4&=\{3,4,5,9,10,30,31\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+16&=\{10,11,15,16,17,21,22\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+25&=\{19,20,24,25,26,30,31\}\\
D+29&=\{2,3,23,24,28,29,30\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+5+3+1+2=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 27\pmod{32}$. Since $\gcd(6,32)=2$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 13=1+2\cdot 32$, the inverse of $5$ is $13$; the last two values are $-13\equiv 19$ and $6\cdot 13\equiv 14\pmod{32}$. The normalization multiset is $(6,27,19,14)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $32\cdot 16/1=512$ members.

\clearpage
\subsection*{Modulus 32: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/32\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,25,26,31\}.\]
Choose $B=\{5,7,9,17,26,28\}$ and $C=\{3,5,7,17,20,22,25\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,4,8,9,10,11,12,17,19,21,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{4,5,6,11,12,30,31\}\\
D+7&=\{0,1,6,7,8,13,14\}\\
D+9&=\{2,3,8,9,10,15,16\}\\
D+17&=\{10,11,16,17,18,23,24\}\\
D+26&=\{0,1,19,20,25,26,27\}\\
D+28&=\{2,3,21,22,27,28,29\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+4+5+4=32$, so $D+B=\Z/32\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,8,10,12,13,14,15,17,18,19,20,22\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,9,10,28,29\}\\
D+5&=\{4,5,6,11,12,30,31\}\\
D+7&=\{0,1,6,7,8,13,14\}\\
D+17&=\{10,11,16,17,18,23,24\}\\
D+20&=\{13,14,19,20,21,26,27\}\\
D+22&=\{15,16,21,22,23,28,29\}\\
D+25&=\{0,18,19,24,25,26,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+5+5+2+1=32$, so $D+C=\Z/32\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 26\pmod{32}$. Since $7\cdot 23=1+5\cdot 32$, the inverse of $7$ is $23$; the next two values are $23$ and $1-23\equiv 10\pmod{32}$. Since $\gcd(6,32)=2$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,26,23,10)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $32\cdot 16/1=512$ members.

\paragraph{Conclusion for modulus 32.} The distinct minima are $2,3,4,5,6,7$, hence these orbits are disjoint. Their total is $2816$, and $6\cdot 2816-32\cdot 16\cdot(32-2)=1536\ge0$.

\clearpage
\subsection*{Modulus 33: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,31,32\}.\]
Choose $B=\{2,7,10,13,17,22,27,30\}$ and $C=\{0,3,7,10,13,17,20,23,27,30\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,17,20,23,25,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+17&=\{15,16,17,18,19\}\\
D+22&=\{20,21,22,23,24\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+3+3+4+5+5+3=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,10,13,14,16,17,20,23,24,27,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,31,32\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+3+4+3+3+4+1=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=8\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 32\pmod{33}$. Since $2\cdot 17=1+1\cdot 33$, the inverse of $2$ is $17$; the next two values are $17$ and $1-17\equiv 17\pmod{33}$. Since $1\cdot 1=1+0\cdot 33$, the inverse of $1$ is $1$; the last two values are $-1\equiv 32$ and $2\cdot 1\equiv 2\pmod{33}$. The normalization multiset is $(2,32,17,17,32,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $33\cdot 20/2=330$ members.

\clearpage
\subsection*{Modulus 33: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,30,31,32\}.\]
Choose $B=\{0,7,13,20,25,29\}$ and $C=\{2,6,10,17,22,26,30\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,7,9,12,13,16,18,20,22,25,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,30,31,32\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+13&=\{10,11,12,13,14,15,16\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+25&=\{22,23,24,25,26,27,28\}\\
D+29&=\{26,27,28,29,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+7+5+1=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,7,8,9,11,12,13,15,16,20,24,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,32\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+22&=\{19,20,21,22,23,24,25\}\\
D+26&=\{23,24,25,26,27,28,29\}\\
D+30&=\{0,27,28,29,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+7+5+4+2=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 31\pmod{33}$. Since $\gcd(3,33)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $2\cdot 17=1+1\cdot 33$, the inverse of $2$ is $17$; the last two values are $-17\equiv 16$ and $3\cdot 17\equiv 18\pmod{33}$. The normalization multiset is $(3,31,16,18)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $33\cdot 20/1=660$ members.

\clearpage
\subsection*{Modulus 33: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,29,30,32\}.\]
Choose $B=\{0,5,7,13,15,20,22,31\}$ and $C=\{3,5,10,12,17,19,24,26,31\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,9,10,11,13,15,16,17,18,20,22,24,26,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,29,30,32\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+31&=\{1,2,27,28,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+3+4+3+3=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9,12,14,16,19,21,23,26,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,32\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+19&=\{15,16,18,19,20,22,23\}\\
D+24&=\{20,21,23,24,25,27,28\}\\
D+26&=\{22,23,25,26,27,29,30\}\\
D+31&=\{1,2,27,28,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+3+4+3+4+3+1=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 30\pmod{33}$. Since $4\cdot 25=1+3\cdot 33$, the inverse of $4$ is $25$; the next two values are $25$ and $1-25\equiv 9\pmod{33}$. Since $\gcd(3,33)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,30,25,9)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $33\cdot 20/1=660$ members.

\clearpage
\subsection*{Modulus 33: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,28,29,32\}.\]
Choose $B=\{0,7,10,13,20,22,30\}$ and $C=\{0,2,8,10,17,19,25,27\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,7,8,9,10,12,13,15,17,20,22,23,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,28,29,32\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+30&=\{1,2,25,26,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+6+4+2=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,6,7,8,9,10,11,15,17,19,23,25,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,28,29,32\}\\
D+2&=\{1,2,3,6,7,30,31\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+25&=\{20,21,24,25,26,29,30\}\\
D+27&=\{22,23,26,27,28,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+5+4+2+1=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 29\pmod{33}$. Since $5\cdot 20=1+3\cdot 33$, the inverse of $5$ is $20$; the next two values are $20$ and $1-20\equiv 14\pmod{33}$. Since $4\cdot 25=1+3\cdot 33$, the inverse of $4$ is $25$; the last two values are $-25\equiv 8$ and $5\cdot 25\equiv 26\pmod{33}$. The normalization multiset is $(5,29,20,14,8,26)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $33\cdot 20/1=660$ members.

\clearpage
\subsection*{Modulus 33: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,27,28,32\}.\]
Choose $B=\{0,7,10,18,20,22,30\}$ and $C=\{7,9,16,18,20,28,30,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,8,10,11,12,13,15,18,20,22,23,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,27,28,32\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+22&=\{16,17,21,22,23,27,28\}\\
D+30&=\{2,3,24,25,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+5+5+1+4=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,4,7,8,9,10,11,12,13,14,16,19,21,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+7&=\{1,2,6,7,8,12,13\}\\
D+9&=\{3,4,8,9,10,14,15\}\\
D+16&=\{10,11,15,16,17,21,22\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+28&=\{0,1,22,23,27,28,29\}\\
D+30&=\{2,3,24,25,29,30,31\}\\
D+32&=\{0,4,5,26,27,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+4+3+4+2+2=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 28\pmod{33}$. Since $\gcd(6,33)=3$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 20=1+3\cdot 33$, the inverse of $5$ is $20$; the last two values are $-20\equiv 13$ and $6\cdot 20\equiv 21\pmod{33}$. The normalization multiset is $(6,28,13,21)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $33\cdot 20/1=660$ members.

\clearpage
\subsection*{Modulus 33: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/33\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,26,27,32\}.\]
Choose $B=\{7,16,18,20,28,30,32\}$ and $C=\{2,5,7,10,18,20,22,30\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,4,8,9,10,11,12,13,14,16,21,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+7&=\{0,1,6,7,8,13,14\}\\
D+16&=\{9,10,15,16,17,22,23\}\\
D+18&=\{11,12,17,18,19,24,25\}\\
D+20&=\{13,14,19,20,21,26,27\}\\
D+28&=\{1,2,21,22,27,28,29\}\\
D+30&=\{3,4,23,24,29,30,31\}\\
D+32&=\{0,5,6,25,26,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+4+3+4+2=33$, so $D+B=\Z/33\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,8,10,11,12,13,15,16,17,18,20,23,25,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,8,9,28,29\}\\
D+5&=\{4,5,6,11,12,31,32\}\\
D+7&=\{0,1,6,7,8,13,14\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+18&=\{11,12,17,18,19,24,25\}\\
D+20&=\{13,14,19,20,21,26,27\}\\
D+22&=\{15,16,21,22,23,28,29\}\\
D+30&=\{3,4,23,24,29,30,31\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+4+4+3+1=33$, so $D+C=\Z/33\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 27\pmod{33}$. Since $7\cdot 19=1+4\cdot 33$, the inverse of $7$ is $19$; the next two values are $19$ and $1-19\equiv 15\pmod{33}$. Since $\gcd(6,33)=3$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,27,19,15)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $33\cdot 20/1=660$ members.

\paragraph{Conclusion for modulus 33.} The distinct minima are $2,3,4,5,6,7$, hence these orbits are disjoint. Their total is $3630$, and $6\cdot 3630-33\cdot 20\cdot(33-2)=1320\ge0$.

\clearpage
\subsection*{Modulus 34: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,32,33\}.\]
Choose $B=\{2,7,10,13,18,23,27,32\}$ and $C=\{0,3,7,10,13,17,20,23,27,31\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,8,9,10,11,13,14,16,17,19,20,21,22,25,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+18&=\{16,17,18,19,20\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+32&=\{0,30,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+3+3+5+5+4+4=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,8,10,11,13,14,16,17,18,20,21,23,24,27,28,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,32,33\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+31&=\{29,30,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+3+4+3+3+4+2=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=8\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 33\pmod{34}$. Since $\gcd(2,34)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 34$, the inverse of $1$ is $1$; the last two values are $-1\equiv 33$ and $2\cdot 1\equiv 2\pmod{34}$. The normalization multiset is $(2,33,33,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $34\cdot 16/2=272$ members.

\clearpage
\subsection*{Modulus 34: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,31,32,33\}.\]
Choose $B=\{0,7,13,20,27\}$ and $C=\{2,6,10,14,18,23,27,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{6,7,13,14,20,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,31,32,33\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+13&=\{10,11,12,13,14,15,16\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+27&=\{24,25,26,27,28,29,30\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+7+7=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,8,9,12,13,14,16,17,18,21,22,25,26,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,33\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+18&=\{15,16,17,18,19,20,21\}\\
D+23&=\{20,21,22,23,24,25,26\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+32&=\{0,1,29,30,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+4+4+5+4+2=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=5\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 32\pmod{34}$. Since $3\cdot 23=1+2\cdot 34$, the inverse of $3$ is $23$; the next two values are $23$ and $1-23\equiv 12\pmod{34}$. Since $\gcd(2,34)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,32,23,12)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $34\cdot 16/1=544$ members.

\clearpage
\subsection*{Modulus 34: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,30,31,33\}.\]
Choose $B=\{2,4,10,12,18,23,25,31\}$ and $C=\{0,5,7,13,15,20,22,27,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,10,11,13,14,15,16,19,21,23,27,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,5,6,32,33\}\\
D+4&=\{0,1,3,4,5,7,8\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+18&=\{14,15,17,18,19,21,22\}\\
D+23&=\{19,20,22,23,24,26,27\}\\
D+25&=\{21,22,24,25,26,28,29\}\\
D+31&=\{0,1,27,28,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+3+5+5+3+2=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,12,13,14,15,17,19,20,22,25,27,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,30,31,33\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+32&=\{1,2,28,29,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+3+4+3+2+2=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 31\pmod{34}$. Since $\gcd(4,34)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 23=1+2\cdot 34$, the inverse of $3$ is $23$; the last two values are $-23\equiv 11$ and $4\cdot 23\equiv 24\pmod{34}$. The normalization multiset is $(4,31,11,24)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $34\cdot 16/1=544$ members.

\clearpage
\subsection*{Modulus 34: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,29,30,33\}.\]
Choose $B=\{0,7,10,13,20,27\}$ and $C=\{2,10,12,18,21,24,27,30,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,6,7,10,13,14,17,20,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,29,30,33\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+27&=\{22,23,26,27,28,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+6+7=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,10,11,12,14,15,16,17,18,19,20,21,22,23,25,28,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,31,32\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+12&=\{7,8,11,12,13,16,17\}\\
D+18&=\{13,14,17,18,19,22,23\}\\
D+21&=\{16,17,20,21,22,25,26\}\\
D+24&=\{19,20,23,24,25,28,29\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+30&=\{0,1,25,26,29,30,31\}\\
D+33&=\{0,3,4,28,29,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+4+4+3+1+2+2=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=6\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 30\pmod{34}$. Since $5\cdot 7=1+1\cdot 34$, the inverse of $5$ is $7$; the next two values are $7$ and $1-7\equiv 28\pmod{34}$. Since $\gcd(4,34)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,30,7,28)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $34\cdot 16/1=544$ members.

\clearpage
\subsection*{Modulus 34: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,28,29,33\}.\]
Choose $B=\{0,7,10,17,20,24,27,31\}$ and $C=\{2,6,10,14,18,21,25,28,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,7,10,11,13,14,17,20,21,24,27,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,28,29,33\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+24&=\{18,19,23,24,25,29,30\}\\
D+27&=\{21,22,26,27,28,32,33\}\\
D+31&=\{2,3,25,26,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+4+6+2+2+2=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,10,11,12,14,15,16,18,19,22,23,26,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,7,8,30,31\}\\
D+6&=\{0,1,5,6,7,11,12\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+21&=\{15,16,20,21,22,26,27\}\\
D+25&=\{19,20,24,25,26,30,31\}\\
D+28&=\{0,22,23,27,28,29,33\}\\
D+32&=\{3,4,26,27,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+4+4+1+3+1=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 29\pmod{34}$. Since $\gcd(6,34)=2$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 7=1+1\cdot 34$, the inverse of $5$ is $7$; the last two values are $-7\equiv 27$ and $6\cdot 7\equiv 8\pmod{34}$. The normalization multiset is $(6,29,27,8)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $34\cdot 16/1=544$ members.

\clearpage
\subsection*{Modulus 34: certificate for $A_{9}=\{0,1,9\}$}
In $\Z/34\Z$ the difference mask is
\[D=\{0,\pm1,\pm 9,\pm(9-1)\}=\{0,1,8,9,25,26,33\}.\]
Choose $B=\{2,5,7,18,21,23,25\}$ and $C=\{0,3,5,7,10,17,20,22,24,27\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,7,11,13,14,16,18,19,20,21,23\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,10,11,27,28\}\\
D+5&=\{4,5,6,13,14,30,31\}\\
D+7&=\{6,7,8,15,16,32,33\}\\
D+18&=\{9,10,17,18,19,26,27\}\\
D+21&=\{12,13,20,21,22,29,30\}\\
D+23&=\{14,15,22,23,24,31,32\}\\
D+25&=\{0,16,17,24,25,26,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+5+5+2+2=34$, so $D+B=\Z/34\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,7,10,12,13,14,15,17,19,20,21,22,24,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,8,9,25,26,33\}\\
D+3&=\{2,3,4,11,12,28,29\}\\
D+5&=\{4,5,6,13,14,30,31\}\\
D+7&=\{6,7,8,15,16,32,33\}\\
D+10&=\{1,2,9,10,11,18,19\}\\
D+17&=\{8,9,16,17,18,25,26\}\\
D+20&=\{11,12,19,20,21,28,29\}\\
D+22&=\{13,14,21,22,23,30,31\}\\
D+24&=\{15,16,23,24,25,32,33\}\\
D+27&=\{1,2,18,19,26,27,28\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+4+3+1+2+2+1+1=34$, so $D+C=\Z/34\Z$.
The two families are therefore subfactors, and $|B|=7\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $9$ and $1-9\equiv 26\pmod{34}$. Since $9\cdot 19=1+5\cdot 34$, the inverse of $9$ is $19$; the next two values are $19$ and $1-19\equiv 16\pmod{34}$. Since $\gcd(8,34)=2$, the two choices with denominator $\pm 8$ are inadmissible. The normalization multiset is $(9,26,19,16)$. Its minimum is $9$ and the value $9$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $34\cdot 16/1=544$ members.

\paragraph{Conclusion for modulus 34.} The distinct minima are $2,3,4,5,6,9$, hence these orbits are disjoint. Their total is $2992$, and $6\cdot 2992-34\cdot 16\cdot(34-2)=544\ge0$.

\clearpage
\subsection*{Modulus 35: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,33,34\}.\]
Choose $B=\{2,7,10,15,18,22,27,30,34\}$ and $C=\{0,3,7,10,13,17,20,23,27,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,7,8,9,11,12,13,15,16,17,19,20,23,24,25,27,28,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+15&=\{13,14,15,16,17\}\\
D+18&=\{16,17,18,19,20\}\\
D+22&=\{20,21,22,23,24\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}\\
D+34&=\{0,1,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+3+5+3+4+5+3+2=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,7,9,10,12,13,14,15,16,17,19,20,22,23,24,25,27,29,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,33,34\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+32&=\{30,31,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+3+4+3+3+4+3=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 34\pmod{35}$. Since $2\cdot 18=1+1\cdot 35$, the inverse of $2$ is $18$; the next two values are $18$ and $1-18\equiv 18\pmod{35}$. Since $1\cdot 1=1+0\cdot 35$, the inverse of $1$ is $1$; the last two values are $-1\equiv 34$ and $2\cdot 1\equiv 2\pmod{35}$. The normalization multiset is $(2,34,18,18,34,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $35\cdot 24/2=420$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,32,33,34\}.\]
Choose $B=\{0,7,13,20,27,31\}$ and $C=\{2,6,10,17,22,29,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,6,7,11,13,14,18,20,24,27,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,32,33,34\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+13&=\{10,11,12,13,14,15,16\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+31&=\{28,29,30,31,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+7+7+1=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,7,8,11,12,15,16,19,20,23,27,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,34\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+22&=\{19,20,21,22,23,24,25\}\\
D+29&=\{26,27,28,29,30,31,32\}\\
D+33&=\{0,1,30,31,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+7+5+7+1=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=6\ne 7=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 33\pmod{35}$. Since $3\cdot 12=1+1\cdot 35$, the inverse of $3$ is $12$; the next two values are $12$ and $1-12\equiv 24\pmod{35}$. Since $2\cdot 18=1+1\cdot 35$, the inverse of $2$ is $18$; the last two values are $-18\equiv 17$ and $3\cdot 18\equiv 19\pmod{35}$. The normalization multiset is $(3,33,12,24,17,19)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $35\cdot 24/1=840$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,31,32,34\}.\]
Choose $B=\{4,10,15,20,22,27,29,34\}$ and $C=\{0,5,7,13,15,20,22,27,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,9,10,11,12,14,16,17,18,19,23,24,25,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,1,3,4,5,7,8\}\\
D+10&=\{6,7,9,10,11,13,14\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+29&=\{25,26,28,29,30,32,33\}\\
D+34&=\{0,2,3,30,31,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+5+3+4+3+2=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,11,12,13,14,15,17,18,20,22,26,27,28,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,31,32,34\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+33&=\{1,2,29,30,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+3+4+3+3+2=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 32\pmod{35}$. Since $4\cdot 9=1+1\cdot 35$, the inverse of $4$ is $9$; the next two values are $9$ and $1-9\equiv 27\pmod{35}$. Since $3\cdot 12=1+1\cdot 35$, the inverse of $3$ is $12$; the last two values are $-12\equiv 23$ and $4\cdot 12\equiv 13\pmod{35}$. The normalization multiset is $(4,32,9,27,23,13)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $35\cdot 24/1=840$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,30,31,34\}.\]
Choose $B=\{0,7,10,13,20,27,33\}$ and $C=\{1,4,7,10,13,16,19,22,25,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,6,7,10,13,14,17,20,23,26,27,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,30,31,34\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+33&=\{2,3,28,29,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+6+6+2=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,8,9,11,12,14,15,17,18,20,21,23,24,26,29,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,5,6,31,32\}\\
D+4&=\{0,3,4,5,8,9,34\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+16&=\{11,12,15,16,17,20,21\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+25&=\{20,21,24,25,26,29,30\}\\
D+33&=\{2,3,28,29,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+3+3+3+3+2=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=7\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 31\pmod{35}$. Since $\gcd(5,35)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $4\cdot 9=1+1\cdot 35$, the inverse of $4$ is $9$; the last two values are $-9\equiv 26$ and $5\cdot 9\equiv 10\pmod{35}$. The normalization multiset is $(5,31,26,10)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $35\cdot 24/1=840$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,29,30,34\}.\]
Choose $B=\{2,6,10,19,22,26,29,33\}$ and $C=\{0,3,7,10,17,20,24,27,31\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,7,8,9,10,11,12,13,14,16,17,19,20,23,24,27,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,7,8,31,32\}\\
D+6&=\{0,1,5,6,7,11,12\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+19&=\{13,14,18,19,20,24,25\}\\
D+22&=\{16,17,21,22,23,27,28\}\\
D+26&=\{20,21,25,26,27,31,32\}\\
D+29&=\{0,23,24,28,29,30,34\}\\
D+33&=\{3,4,27,28,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+7+6+1+3+1=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,10,11,13,14,17,20,21,24,27,28,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,29,30,34\}\\
D+3&=\{2,3,4,8,9,32,33\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+24&=\{18,19,23,24,25,29,30\}\\
D+27&=\{21,22,26,27,28,32,33\}\\
D+31&=\{1,2,25,26,30,31,32\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+3+4+4+6+1+2+1=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 30\pmod{35}$. Since $6\cdot 6=1+1\cdot 35$, the inverse of $6$ is $6$; the next two values are $6$ and $1-6\equiv 30\pmod{35}$. Since $\gcd(5,35)=5$, the two choices with denominator $\pm 5$ are inadmissible. The normalization multiset is $(6,30,6,30)$. Its minimum is $6$ and the value $6$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $35\cdot 24/2=420$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,28,29,34\}.\]
Choose $B=\{0,2,14,17,19,22,33\}$ and $C=\{5,7,10,19,22,27,30,32\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,5,8,11,12,14,15,16,17,19,20,22,31,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,28,29,34\}\\
D+2&=\{1,2,3,8,9,30,31\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+17&=\{10,11,16,17,18,23,24\}\\
D+19&=\{12,13,18,19,20,25,26\}\\
D+22&=\{15,16,21,22,23,28,29\}\\
D+33&=\{4,5,26,27,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+7+4+1+5=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,5,8,9,10,11,12,13,14,15,17,20,22,23,25,27\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{4,5,6,11,12,33,34\}\\
D+7&=\{0,1,6,7,8,13,14\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+19&=\{12,13,18,19,20,25,26\}\\
D+22&=\{15,16,21,22,23,28,29\}\\
D+27&=\{20,21,26,27,28,33,34\}\\
D+30&=\{1,2,23,24,29,30,31\}\\
D+32&=\{3,4,25,26,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+5+6+1+4+1=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 29\pmod{35}$. Since $\gcd(7,35)=7$, the two choices with denominator $\pm 7$ are inadmissible. Since $6\cdot 6=1+1\cdot 35$, the inverse of $6$ is $6$; the last two values are $-6\equiv 29$ and $7\cdot 6\equiv 7\pmod{35}$. The normalization multiset is $(7,29,29,7)$. Its minimum is $7$ and the value $7$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $35\cdot 24/2=420$ members.

\clearpage
\subsection*{Modulus 35: certificate for $A_{8}=\{0,1,8\}$}
In $\Z/35\Z$ the difference mask is
\[D=\{0,\pm1,\pm 8,\pm(8-1)\}=\{0,1,7,8,27,28,34\}.\]
Choose $B=\{1,5,7,10,21,23,25,27\}$ and $C=\{2,7,13,17,19,22,28,31,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,6,9,11,13,14,15,16,17,18,20,22,24,26\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,8,9,28,29\}\\
D+5&=\{4,5,6,12,13,32,33\}\\
D+7&=\{0,6,7,8,14,15,34\}\\
D+10&=\{2,3,9,10,11,17,18\}\\
D+21&=\{13,14,20,21,22,28,29\}\\
D+23&=\{15,16,22,23,24,30,31\}\\
D+25&=\{17,18,24,25,26,32,33\}\\
D+27&=\{0,19,20,26,27,28,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+5+3+5+2+2=35$, so $D+B=\Z/35\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,6,9,10,11,12,14,15,16,17,18,20,21,24,26,29,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,9,10,29,30\}\\
D+7&=\{0,6,7,8,14,15,34\}\\
D+13&=\{5,6,12,13,14,20,21\}\\
D+17&=\{9,10,16,17,18,24,25\}\\
D+19&=\{11,12,18,19,20,26,27\}\\
D+22&=\{14,15,21,22,23,29,30\}\\
D+28&=\{0,1,20,21,27,28,29\}\\
D+31&=\{3,4,23,24,30,31,32\}\\
D+33&=\{5,6,25,26,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+4+2+1+3+1=35$, so $D+C=\Z/35\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $8$ and $1-8\equiv 28\pmod{35}$. Since $8\cdot 22=1+5\cdot 35$, the inverse of $8$ is $22$; the next two values are $22$ and $1-22\equiv 14\pmod{35}$. Since $\gcd(7,35)=7$, the two choices with denominator $\pm 7$ are inadmissible. The normalization multiset is $(8,28,22,14)$. Its minimum is $8$ and the value $8$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $35\cdot 24/1=840$ members.

\paragraph{Conclusion for modulus 35.} The distinct minima are $2,3,4,5,6,7,8$, hence these orbits are disjoint. Their total is $4620$, and $6\cdot 4620-35\cdot 24\cdot(35-2)=0\ge0$.

\clearpage
\subsection*{Modulus 36: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,34,35\}.\]
Choose $B=\{2,7,11,15,20,23,26,30,35\}$ and $C=\{0,3,7,10,14,19,22,27,30,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,15,16,18,19,20,21,23,24,28,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+7&=\{5,6,7,8,9\}\\
D+11&=\{9,10,11,12,13\}\\
D+15&=\{13,14,15,16,17\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+26&=\{24,25,26,27,28\}\\
D+30&=\{28,29,30,31,32\}\\
D+35&=\{0,1,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+4+4+5+3+3+4+3=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,19,20,22,23,24,26,27,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,34,35\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+14&=\{12,13,14,15,16\}\\
D+19&=\{17,18,19,20,21\}\\
D+22&=\{20,21,22,23,24\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}\\
D+33&=\{31,32,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+4+5+3+5+3+1=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 35\pmod{36}$. Since $\gcd(2,36)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 36$, the inverse of $1$ is $1$; the last two values are $-1\equiv 35$ and $2\cdot 1\equiv 2\pmod{36}$. The normalization multiset is $(2,35,35,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $36\cdot 12/2=216$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,33,34,35\}.\]
Choose $B=\{0,7,14,19,23,30\}$ and $C=\{2,6,10,17,22,26,30,34\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,7,9,11,12,14,16,19,23,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,33,34,35\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+14&=\{11,12,13,14,15,16,17\}\\
D+19&=\{16,17,18,19,20,21,22\}\\
D+23&=\{20,21,22,23,24,25,26\}\\
D+30&=\{27,28,29,30,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+7+5+4+6=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,7,8,9,11,12,13,15,16,17,20,24,28,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,35\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+10&=\{7,8,9,10,11,12,13\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+22&=\{19,20,21,22,23,24,25\}\\
D+26&=\{23,24,25,26,27,28,29\}\\
D+30&=\{27,28,29,30,31,32,33\}\\
D+34&=\{0,1,31,32,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+4+7+5+4+4+1=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=6\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 34\pmod{36}$. Since $\gcd(3,36)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $\gcd(2,36)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,34)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,32,33,35\}.\]
Choose $B=\{4,6,15,17,26,28,33,35\}$ and $C=\{0,5,7,12,14,19,21,28,30\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,7,9,11,13,16,18,20,22,24,27,29,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,1,3,4,5,7,8\}\\
D+6&=\{2,3,5,6,7,9,10\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+26&=\{22,23,25,26,27,29,30\}\\
D+28&=\{24,25,27,28,29,31,32\}\\
D+33&=\{0,1,29,30,32,33,34\}\\
D+35&=\{0,2,3,31,32,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+7+4+7+4+2+1=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,7,9,11,12,14,16,18,19,21,23,25,28,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,32,33,35\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+19&=\{15,16,18,19,20,22,23\}\\
D+21&=\{17,18,20,21,22,24,25\}\\
D+28&=\{24,25,27,28,29,31,32\}\\
D+30&=\{26,27,29,30,31,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+4+3+4+3+4+3=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 33\pmod{36}$. Since $\gcd(4,36)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $\gcd(3,36)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,33)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,31,32,35\}.\]
Choose $B=\{0,7,10,13,19,21,27,30,33\}$ and $C=\{1,4,7,10,13,16,19,22,25,28,31,34\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,7,8,9,10,11,12,13,14,17,19,20,21,23,26,27,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,31,32,35\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+21&=\{16,17,20,21,22,25,26\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+30&=\{25,26,29,30,31,34,35\}\\
D+33&=\{1,2,28,29,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+4+5+2+3+1=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18,21,24,27,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+1&=\{0,1,2,5,6,32,33\}\\
D+4&=\{0,3,4,5,8,9,35\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+16&=\{11,12,15,16,17,20,21\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+25&=\{20,21,24,25,26,29,30\}\\
D+28&=\{23,24,27,28,29,32,33\}\\
D+31&=\{0,26,27,30,31,32,35\}\\
D+34&=\{2,3,29,30,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+3+3+3+3+1+1+1=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=9\ne 12=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 32\pmod{36}$. Since $5\cdot 29=1+4\cdot 36$, the inverse of $5$ is $29$; the next two values are $29$ and $1-29\equiv 8\pmod{36}$. Since $\gcd(4,36)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,32,29,8)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,30,31,35\}.\]
Choose $B=\{0,7,10,17,19,21,29,33\}$ and $C=\{2,4,6,13,15,17,26,28,30\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,8,9,10,11,12,14,16,17,19,21,22,23,26,29,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,30,31,35\}\\
D+7&=\{1,2,6,7,8,12,13\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+19&=\{13,14,18,19,20,24,25\}\\
D+21&=\{15,16,20,21,22,26,27\}\\
D+29&=\{23,24,28,29,30,34,35\}\\
D+33&=\{2,3,27,28,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+4+5+3+3+3=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,4,7,9,11,13,15,17,20,22,24,26,28\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,7,8,32,33\}\\
D+4&=\{3,4,5,9,10,34,35\}\\
D+6&=\{0,1,5,6,7,11,12\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+15&=\{9,10,14,15,16,20,21\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+26&=\{20,21,25,26,27,31,32\}\\
D+28&=\{22,23,27,28,29,33,34\}\\
D+30&=\{0,24,25,29,30,31,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+4+3+4+2+2=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 31\pmod{36}$. Since $\gcd(6,36)=6$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 29=1+4\cdot 36$, the inverse of $5$ is $29$; the last two values are $-29\equiv 7$ and $6\cdot 29\equiv 30\pmod{36}$. The normalization multiset is $(6,31,7,30)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{9}=\{0,1,9\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 9,\pm(9-1)\}=\{0,1,8,9,27,28,35\}.\]
Choose $B=\{0,3,7,14,17,19,21,33\}$ and $C=\{0,2,5,12,15,17,19,22,34\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,7,10,11,12,14,16,17,18,19,21,26,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,8,9,27,28,35\}\\
D+3&=\{2,3,4,11,12,30,31\}\\
D+7&=\{6,7,8,15,16,34,35\}\\
D+14&=\{5,6,13,14,15,22,23\}\\
D+17&=\{8,9,16,17,18,25,26\}\\
D+19&=\{10,11,18,19,20,27,28\}\\
D+21&=\{12,13,20,21,22,29,30\}\\
D+33&=\{5,6,24,25,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+4+3+2+3=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,7,10,12,13,14,15,17,19,20,22,29,32,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,8,9,27,28,35\}\\
D+2&=\{1,2,3,10,11,29,30\}\\
D+5&=\{4,5,6,13,14,32,33\}\\
D+12&=\{3,4,11,12,13,20,21\}\\
D+15&=\{6,7,14,15,16,23,24\}\\
D+17&=\{8,9,16,17,18,25,26\}\\
D+19&=\{10,11,18,19,20,27,28\}\\
D+22&=\{13,14,21,22,23,30,31\}\\
D+34&=\{6,7,25,26,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+7+3+5+4+1+2+1=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $9$ and $1-9\equiv 28\pmod{36}$. Since $\gcd(9,36)=9$, the two choices with denominator $\pm 9$ are inadmissible. Since $\gcd(8,36)=4$, the two choices with denominator $\pm 8$ are inadmissible. The normalization multiset is $(9,28)$. Its minimum is $9$ and the value $9$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\clearpage
\subsection*{Modulus 36: certificate for $A_{10}=\{0,1,10\}$}
In $\Z/36\Z$ the difference mask is
\[D=\{0,\pm1,\pm 10,\pm(10-1)\}=\{0,1,9,10,26,27,35\}.\]
Choose $B=\{0,3,14,17,19,21,25,33\}$ and $C=\{9,11,13,15,17,28,30,32,34\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,6,7,8,11,12,14,16,17,18,19,21,22,25,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,9,10,26,27,35\}\\
D+3&=\{2,3,4,12,13,29,30\}\\
D+14&=\{4,5,13,14,15,23,24\}\\
D+17&=\{7,8,16,17,18,26,27\}\\
D+19&=\{9,10,18,19,20,28,29\}\\
D+21&=\{11,12,20,21,22,30,31\}\\
D+25&=\{15,16,24,25,26,34,35\}\\
D+33&=\{6,7,23,24,32,33,34\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+3+4+2+3=36$, so $D+B=\Z/36\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,4,6,8,11,13,15,17,19,21,23,25\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+9&=\{0,8,9,10,18,19,35\}\\
D+11&=\{1,2,10,11,12,20,21\}\\
D+13&=\{3,4,12,13,14,22,23\}\\
D+15&=\{5,6,14,15,16,24,25\}\\
D+17&=\{7,8,16,17,18,26,27\}\\
D+28&=\{1,2,18,19,27,28,29\}\\
D+30&=\{3,4,20,21,29,30,31\}\\
D+32&=\{5,6,22,23,31,32,33\}\\
D+34&=\{7,8,24,25,33,34,35\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+6+4+2+2+2+1=36$, so $D+C=\Z/36\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $10$ and $1-10\equiv 27\pmod{36}$. Since $\gcd(10,36)=2$, the two choices with denominator $\pm 10$ are inadmissible. Since $\gcd(9,36)=9$, the two choices with denominator $\pm 9$ are inadmissible. The normalization multiset is $(10,27)$. Its minimum is $10$ and the value $10$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $36\cdot 12/1=432$ members.

\paragraph{Conclusion for modulus 36.} The distinct minima are $2,3,4,5,6,9,10$, hence these orbits are disjoint. Their total is $2808$, and $6\cdot 2808-36\cdot 12\cdot(36-2)=2160\ge0$.

\clearpage
\subsection*{Modulus 38: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,36,37\}.\]
Choose $B=\{2,5,9,14,17,21,24,29,34,37\}$ and $C=\{0,3,7,10,13,17,22,25,28,31,35\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,7,8,9,10,12,13,15,16,17,19,20,22,23,24,25,27,28,29,32,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+9&=\{7,8,9,10,11\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+21&=\{19,20,21,22,23\}\\
D+24&=\{22,23,24,25,26\}\\
D+29&=\{27,28,29,30,31\}\\
D+34&=\{32,33,34,35,36\}\\
D+37&=\{0,1,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+5+3+4+3+5+5+1=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,17,18,19,21,22,24,25,28,31,32,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,36,37\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+10&=\{8,9,10,11,12\}\\
D+13&=\{11,12,13,14,15\}\\
D+17&=\{15,16,17,18,19\}\\
D+22&=\{20,21,22,23,24\}\\
D+25&=\{23,24,25,26,27\}\\
D+28&=\{26,27,28,29,30\}\\
D+31&=\{29,30,31,32,33\}\\
D+35&=\{33,34,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+3+3+4+5+3+3+3+2=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=10\ne 11=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 37\pmod{38}$. Since $\gcd(2,38)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 38$, the inverse of $1$ is $1$; the last two values are $-1\equiv 37$ and $2\cdot 1\equiv 2\pmod{38}$. The normalization multiset is $(2,37,37,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $38\cdot 18/2=342$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,35,36,37\}.\]
Choose $B=\{0,7,13,17,22,28,34\}$ and $C=\{4,9,15,20,25,29,33,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,7,9,10,11,12,13,15,17,21,22,27,28,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,35,36,37\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+13&=\{10,11,12,13,14,15,16\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+22&=\{19,20,21,22,23,24,25\}\\
D+28&=\{25,26,27,28,29,30,31\}\\
D+34&=\{31,32,33,34,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+4+5+6+3=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,6,8,9,10,11,12,13,14,16,17,18,20,21,22,24,25,28,29,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{1,2,3,4,5,6,7\}\\
D+9&=\{6,7,8,9,10,11,12\}\\
D+15&=\{12,13,14,15,16,17,18\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+25&=\{22,23,24,25,26,27,28\}\\
D+29&=\{26,27,28,29,30,31,32\}\\
D+33&=\{30,31,32,33,34,35,36\}\\
D+37&=\{0,1,2,34,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+5+5+4+4+2=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 36\pmod{38}$. Since $3\cdot 13=1+1\cdot 38$, the inverse of $3$ is $13$; the next two values are $13$ and $1-13\equiv 26\pmod{38}$. Since $\gcd(2,38)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,36,13,26)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,34,35,37\}.\]
Choose $B=\{4,9,15,17,25,27,35,37\}$ and $C=\{0,5,7,13,15,20,22,28,30,36\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,8,10,11,12,13,16,18,20,21,22,23,26,28,31,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,1,3,4,5,7,8\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+25&=\{21,22,24,25,26,28,29\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+35&=\{0,1,31,32,34,35,36\}\\
D+37&=\{0,2,3,33,34,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+3+6+4+4+3=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,13,14,15,16,17,20,21,22,23,25,28,29,30,31,36\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,34,35,37\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+13&=\{9,10,12,13,14,16,17\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+28&=\{24,25,27,28,29,31,32\}\\
D+30&=\{26,27,29,30,31,33,34\}\\
D+36&=\{1,2,32,33,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+5+3+4+3+5+2+1=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=8\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 35\pmod{38}$. Since $\gcd(4,38)=2$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 13=1+1\cdot 38$, the inverse of $3$ is $13$; the last two values are $-13\equiv 25$ and $4\cdot 13\equiv 14\pmod{38}$. The normalization multiset is $(4,35,25,14)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,33,34,37\}.\]
Choose $B=\{0,7,10,13,20,22,28,35\}$ and $C=\{2,9,11,18,21,24,27,34,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,7,8,9,10,12,13,15,18,20,21,22,25,28,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,33,34,37\}\\
D+7&=\{2,3,6,7,8,11,12\}\\
D+10&=\{5,6,9,10,11,14,15\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+28&=\{23,24,27,28,29,32,33\}\\
D+35&=\{1,2,30,31,34,35,36\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+3+6+4+3+4=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,7,9,10,12,13,15,16,18,19,22,23,25,26,28,32,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,35,36\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+18&=\{13,14,17,18,19,22,23\}\\
D+21&=\{16,17,20,21,22,25,26\}\\
D+24&=\{19,20,23,24,25,28,29\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+34&=\{0,1,29,30,33,34,35\}\\
D+37&=\{0,3,4,32,33,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+5+4+3+3+4+1=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 34\pmod{38}$. Since $5\cdot 23=1+3\cdot 38$, the inverse of $5$ is $23$; the next two values are $23$ and $1-23\equiv 16\pmod{38}$. Since $\gcd(4,38)=2$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,34,23,16)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,32,33,37\}.\]
Choose $B=\{0,10,13,20,22,24,31,35\}$ and $C=\{5,9,13,17,21,24,32,34,36\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,9,10,11,12,13,14,15,18,20,21,22,24,25,31,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,32,33,37\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+22&=\{16,17,21,22,23,27,28\}\\
D+24&=\{18,19,23,24,25,29,30\}\\
D+31&=\{25,26,30,31,32,36,37\}\\
D+35&=\{2,3,29,30,34,35,36\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+7+4+5+3+2+4=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,7,8,10,11,12,13,15,16,17,19,21,23,25,27,29,31\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+5&=\{0,4,5,6,10,11,37\}\\
D+9&=\{3,4,8,9,10,14,15\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+17&=\{11,12,16,17,18,22,23\}\\
D+21&=\{15,16,20,21,22,26,27\}\\
D+24&=\{18,19,23,24,25,29,30\}\\
D+32&=\{0,26,27,31,32,33,37\}\\
D+34&=\{1,2,28,29,33,34,35\}\\
D+36&=\{3,4,30,31,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+4+4+3+5+1=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 33\pmod{38}$. Since $\gcd(6,38)=2$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 23=1+3\cdot 38$, the inverse of $5$ is $23$; the last two values are $-23\equiv 15$ and $6\cdot 23\equiv 24\pmod{38}$. The normalization multiset is $(6,33,15,24)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,31,32,37\}.\]
Choose $B=\{8,10,13,18,21,23,26,35,37\}$ and $C=\{0,5,8,13,17,22,25,27,30,35\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,5,8,9,10,11,12,13,14,15,16,17,18,19,22,24,25,27,29\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+8&=\{1,2,7,8,9,14,15\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+13&=\{6,7,12,13,14,19,20\}\\
D+18&=\{11,12,17,18,19,24,25\}\\
D+21&=\{14,15,20,21,22,27,28\}\\
D+23&=\{16,17,22,23,24,29,30\}\\
D+26&=\{19,20,25,26,27,32,33\}\\
D+35&=\{3,4,28,29,34,35,36\}\\
D+37&=\{0,5,6,30,31,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+3+4+3+3+3+4=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,8,9,10,12,13,14,17,18,19,20,22,25,27,30,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,31,32,37\}\\
D+5&=\{4,5,6,11,12,36,37\}\\
D+8&=\{1,2,7,8,9,14,15\}\\
D+13&=\{6,7,12,13,14,19,20\}\\
D+17&=\{10,11,16,17,18,23,24\}\\
D+22&=\{15,16,21,22,23,28,29\}\\
D+25&=\{18,19,24,25,26,31,32\}\\
D+27&=\{20,21,26,27,28,33,34\}\\
D+30&=\{23,24,29,30,31,36,37\}\\
D+35&=\{3,4,28,29,34,35,36\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+3+6+4+2+3+1+2=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 32\pmod{38}$. Since $7\cdot 11=1+2\cdot 38$, the inverse of $7$ is $11$; the next two values are $11$ and $1-11\equiv 28\pmod{38}$. Since $\gcd(6,38)=2$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,32,11,28)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\clearpage
\subsection*{Modulus 38: certificate for $A_{8}=\{0,1,8\}$}
In $\Z/38\Z$ the difference mask is
\[D=\{0,\pm1,\pm 8,\pm(8-1)\}=\{0,1,7,8,30,31,37\}.\]
Choose $B=\{0,3,13,17,19,22,28,32\}$ and $C=\{3,5,9,14,19,25,28,31,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,6,9,10,11,13,14,15,16,17,19,22,25,28,29,32\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,7,8,30,31,37\}\\
D+3&=\{2,3,4,10,11,33,34\}\\
D+13&=\{5,6,12,13,14,20,21\}\\
D+17&=\{9,10,16,17,18,24,25\}\\
D+19&=\{11,12,18,19,20,26,27\}\\
D+22&=\{14,15,21,22,23,29,30\}\\
D+28&=\{20,21,27,28,29,35,36\}\\
D+32&=\{1,2,24,25,31,32,33\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+7+6+3+4+3+1=38$, so $D+B=\Z/38\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,5,6,9,10,11,12,14,16,17,18,19,20,22,23,25,26,28,32,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,10,11,33,34\}\\
D+5&=\{4,5,6,12,13,35,36\}\\
D+9&=\{1,2,8,9,10,16,17\}\\
D+14&=\{6,7,13,14,15,21,22\}\\
D+19&=\{11,12,18,19,20,26,27\}\\
D+25&=\{17,18,24,25,26,32,33\}\\
D+28&=\{20,21,27,28,29,35,36\}\\
D+31&=\{0,1,23,24,30,31,32\}\\
D+37&=\{0,6,7,29,30,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+5+5+3+2+4+1=38$, so $D+C=\Z/38\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $8$ and $1-8\equiv 31\pmod{38}$. Since $\gcd(8,38)=2$, the two choices with denominator $\pm 8$ are inadmissible. Since $7\cdot 11=1+2\cdot 38$, the inverse of $7$ is $11$; the last two values are $-11\equiv 27$ and $8\cdot 11\equiv 12\pmod{38}$. The normalization multiset is $(8,31,27,12)$. Its minimum is $8$ and the value $8$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $38\cdot 18/1=684$ members.

\paragraph{Conclusion for modulus 38.} The distinct minima are $2,3,4,5,6,7,8$, hence these orbits are disjoint. Their total is $4446$, and $6\cdot 4446-38\cdot 18\cdot(38-2)=2052\ge0$.

\clearpage
\subsection*{Modulus 39: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,37,38\}.\]
Choose $B=\{0,3,7,12,17,20,23,27,30,34\}$ and $C=\{2,5,8,11,14,17,20,23,27,32,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,20,22,23,24,27,30,31,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,37,38\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+12&=\{10,11,12,13,14\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}\\
D+34&=\{32,33,34,35,36\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+5+5+3+3+4+3+4=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,7,9,10,12,13,14,15,16,17,18,19,20,21,22,23,24,25,26,27,29,30,32,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4\}\\
D+5&=\{3,4,5,6,7\}\\
D+8&=\{6,7,8,9,10\}\\
D+11&=\{9,10,11,12,13\}\\
D+14&=\{12,13,14,15,16\}\\
D+17&=\{15,16,17,18,19\}\\
D+20&=\{18,19,20,21,22\}\\
D+23&=\{21,22,23,24,25\}\\
D+27&=\{25,26,27,28,29\}\\
D+32&=\{30,31,32,33,34\}\\
D+37&=\{0,35,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+3+3+3+3+3+3+4+5+4=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=10\ne 11=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 38\pmod{39}$. Since $2\cdot 20=1+1\cdot 39$, the inverse of $2$ is $20$; the next two values are $20$ and $1-20\equiv 20\pmod{39}$. Since $1\cdot 1=1+0\cdot 39$, the inverse of $1$ is $1$; the last two values are $-1\equiv 38$ and $2\cdot 1\equiv 2\pmod{39}$. The normalization multiset is $(2,38,20,20,38,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $39\cdot 24/2=468$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,36,37,38\}.\]
Choose $B=\{0,7,12,16,20,27,34\}$ and $C=\{2,6,11,17,23,27,32,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,7,8,9,11,12,13,14,15,16,18,20,22,27,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,36,37,38\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+12&=\{9,10,11,12,13,14,15\}\\
D+16&=\{13,14,15,16,17,18,19\}\\
D+20&=\{17,18,19,20,21,22,23\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+34&=\{31,32,33,34,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+4+4+7+5=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,6,9,10,11,12,14,15,16,17,20,21,25,26,30,31,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,38\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+23&=\{20,21,22,23,24,25,26\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+32&=\{29,30,31,32,33,34,35\}\\
D+37&=\{0,1,34,35,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+6+6+4+5+2=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 37\pmod{39}$. Since $\gcd(3,39)=3$, the two choices with denominator $\pm 3$ are inadmissible. Since $2\cdot 20=1+1\cdot 39$, the inverse of $2$ is $20$; the last two values are $-20\equiv 19$ and $3\cdot 20\equiv 21\pmod{39}$. The normalization multiset is $(3,37,19,21)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,35,36,38\}.\]
Choose $B=\{3,9,11,17,22,27,29,35,37\}$ and $C=\{0,5,7,12,14,20,22,27,29,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,7,8,10,11,12,13,14,15,16,18,19,20,24,26,28,32,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{0,2,3,4,6,7,38\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+11&=\{7,8,10,11,12,14,15\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+29&=\{25,26,28,29,30,32,33\}\\
D+35&=\{0,31,32,34,35,36,38\}\\
D+37&=\{1,2,33,34,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+3+5+5+5+3+3+2=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,12,13,14,15,17,20,22,23,24,25,27,29,30,32,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,35,36,38\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+20&=\{16,17,19,20,21,23,24\}\\
D+22&=\{18,19,21,22,23,25,26\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+29&=\{25,26,28,29,30,32,33\}\\
D+37&=\{1,2,33,34,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+4+3+5+3+4+3+2=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 36\pmod{39}$. Since $4\cdot 10=1+1\cdot 39$, the inverse of $4$ is $10$; the next two values are $10$ and $1-10\equiv 30\pmod{39}$. Since $\gcd(3,39)=3$, the two choices with denominator $\pm 3$ are inadmissible. The normalization multiset is $(4,36,10,30)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,34,35,38\}.\]
Choose $B=\{0,6,12,14,20,27,29,37\}$ and $C=\{3,5,13,16,19,22,25,31,33\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,6,7,8,9,10,12,13,14,15,17,20,21,23,25,27,29,31,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,34,35,38\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+12&=\{7,8,11,12,13,16,17\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+29&=\{24,25,28,29,30,33,34\}\\
D+37&=\{2,3,32,33,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+5+4+7+3+3=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,6,8,9,10,11,12,13,14,15,16,17,18,19,20,22,26,28,30\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+3&=\{2,3,4,7,8,37,38\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+13&=\{8,9,12,13,14,17,18\}\\
D+16&=\{11,12,15,16,17,20,21\}\\
D+19&=\{14,15,18,19,20,23,24\}\\
D+22&=\{17,18,21,22,23,26,27\}\\
D+25&=\{20,21,24,25,26,29,30\}\\
D+31&=\{26,27,30,31,32,35,36\}\\
D+33&=\{28,29,32,33,34,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+5+3+3+3+4+3=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 35\pmod{39}$. Since $5\cdot 8=1+1\cdot 39$, the inverse of $5$ is $8$; the next two values are $8$ and $1-8\equiv 32\pmod{39}$. Since $4\cdot 10=1+1\cdot 39$, the inverse of $4$ is $10$; the last two values are $-10\equiv 29$ and $5\cdot 10\equiv 11\pmod{39}$. The normalization multiset is $(5,35,8,32,29,11)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,33,34,38\}.\]
Choose $B=\{0,2,10,12,14,25,27,29,37\}$ and $C=\{2,6,10,13,20,23,27,31,34,38\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,4,8,10,11,12,13,14,15,17,19,23,25,27,29,35,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,33,34,38\}\\
D+2&=\{1,2,3,7,8,35,36\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+12&=\{6,7,11,12,13,17,18\}\\
D+14&=\{8,9,13,14,15,19,20\}\\
D+25&=\{19,20,24,25,26,30,31\}\\
D+27&=\{21,22,26,27,28,32,33\}\\
D+29&=\{23,24,28,29,30,34,35\}\\
D+37&=\{3,4,31,32,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+6+4+3+5+5+2+1=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,7,8,10,11,13,14,15,17,18,21,24,25,28,29,32,36\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,7,8,35,36\}\\
D+6&=\{0,1,5,6,7,11,12\}\\
D+10&=\{4,5,9,10,11,15,16\}\\
D+13&=\{7,8,12,13,14,18,19\}\\
D+20&=\{14,15,19,20,21,25,26\}\\
D+23&=\{17,18,22,23,24,28,29\}\\
D+27&=\{21,22,26,27,28,32,33\}\\
D+31&=\{25,26,30,31,32,36,37\}\\
D+34&=\{0,1,28,29,33,34,35\}\\
D+38&=\{0,4,5,32,33,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+4+4+6+3+3+1+1=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 34\pmod{39}$. Since $\gcd(6,39)=3$, the two choices with denominator $\pm 6$ are inadmissible. Since $5\cdot 8=1+1\cdot 39$, the inverse of $5$ is $8$; the last two values are $-8\equiv 31$ and $6\cdot 8\equiv 9\pmod{39}$. The normalization multiset is $(6,34,31,9)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,32,33,38\}.\]
Choose $B=\{0,10,12,14,25,29,34,37\}$ and $C=\{2,6,11,14,19,23,27,32,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,8,9,10,11,12,13,14,15,17,19,20,22,23,24,25,27,29,34,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,32,33,38\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+12&=\{5,6,11,12,13,18,19\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+25&=\{18,19,24,25,26,31,32\}\\
D+29&=\{22,23,28,29,30,35,36\}\\
D+34&=\{1,2,27,28,33,34,35\}\\
D+37&=\{4,5,30,31,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+4+7+3+1=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,8,9,10,12,13,14,16,17,18,21,23,25,26,30,31,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,8,9,34,35\}\\
D+6&=\{0,5,6,7,12,13,38\}\\
D+11&=\{4,5,10,11,12,17,18\}\\
D+14&=\{7,8,13,14,15,20,21\}\\
D+19&=\{12,13,18,19,20,25,26\}\\
D+23&=\{16,17,22,23,24,29,30\}\\
D+27&=\{20,21,26,27,28,33,34\}\\
D+32&=\{0,25,26,31,32,33,38\}\\
D+37&=\{4,5,30,31,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+4+3+6+3+2+2=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=8\ne 9=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 33\pmod{39}$. Since $7\cdot 28=1+5\cdot 39$, the inverse of $7$ is $28$; the next two values are $28$ and $1-28\equiv 12\pmod{39}$. Since $\gcd(6,39)=3$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,33,28,12)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\clearpage
\subsection*{Modulus 39: certificate for $A_{13}=\{0,1,13\}$}
In $\Z/39\Z$ the difference mask is
\[D=\{0,\pm1,\pm 13,\pm(13-1)\}=\{0,1,12,13,26,27,38\}.\]
Choose $B=\{0,5,9,14,20,23,29,34,37\}$ and $C=\{2,5,9,13,16,19,23,27,30,33,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,8,9,11,14,15,17,18,20,23,24,25,28,29,32,34,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,12,13,26,27,38\}\\
D+5&=\{4,5,6,17,18,31,32\}\\
D+9&=\{8,9,10,21,22,35,36\}\\
D+14&=\{1,2,13,14,15,26,27\}\\
D+20&=\{7,8,19,20,21,32,33\}\\
D+23&=\{10,11,22,23,24,35,36\}\\
D+29&=\{2,3,16,17,28,29,30\}\\
D+34&=\{7,8,21,22,33,34,35\}\\
D+37&=\{10,11,24,25,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+7+3+4+3+5+1+2=39$, so $D+B=\Z/39\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,6,7,8,10,11,14,17,18,20,21,22,24,25,28,31,32,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,14,15,28,29\}\\
D+5&=\{4,5,6,17,18,31,32\}\\
D+9&=\{8,9,10,21,22,35,36\}\\
D+13&=\{0,1,12,13,14,25,26\}\\
D+16&=\{3,4,15,16,17,28,29\}\\
D+19&=\{6,7,18,19,20,31,32\}\\
D+23&=\{10,11,22,23,24,35,36\}\\
D+27&=\{0,1,14,15,26,27,28\}\\
D+30&=\{3,4,17,18,29,30,31\}\\
D+33&=\{6,7,20,21,32,33,34\}\\
D+37&=\{10,11,24,25,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+7+5+1+3+3+1+1+2+2=39$, so $D+C=\Z/39\Z$.
The two families are therefore subfactors, and $|B|=9\ne 11=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $13$ and $1-13\equiv 27\pmod{39}$. Since $\gcd(13,39)=13$, the two choices with denominator $\pm 13$ are inadmissible. Since $\gcd(12,39)=3$, the two choices with denominator $\pm 12$ are inadmissible. The normalization multiset is $(13,27)$. Its minimum is $13$ and the value $13$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $39\cdot 24/1=936$ members.

\paragraph{Conclusion for modulus 39.} The distinct minima are $2,3,4,5,6,7,13$, hence these orbits are disjoint. Their total is $6084$, and $6\cdot 6084-39\cdot 24\cdot(39-2)=1872\ge0$.

\clearpage
\subsection*{Modulus 40: certificate for $A_{2}=\{0,1,2\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 2,\pm(2-1)\}=\{0,1,2,38,39\}.\]
Choose $B=\{4,9,12,15,18,22,26,29,34,39\}$ and $C=\{0,3,7,12,15,18,21,24,27,30,34,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{3,4,5,6,7,8,9,10,11,12,13,14,16,17,18,19,20,21,22,24,25,27,30,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{2,3,4,5,6\}\\
D+9&=\{7,8,9,10,11\}\\
D+12&=\{10,11,12,13,14\}\\
D+15&=\{13,14,15,16,17\}\\
D+18&=\{16,17,18,19,20\}\\
D+22&=\{20,21,22,23,24\}\\
D+26&=\{24,25,26,27,28\}\\
D+29&=\{27,28,29,30,31\}\\
D+34&=\{32,33,34,35,36\}\\
D+39&=\{0,1,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $5+5+3+3+3+4+4+3+5+5=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,20,21,22,23,24,25,27,30,31,34,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,38,39\}\\
D+3&=\{1,2,3,4,5\}\\
D+7&=\{5,6,7,8,9\}\\
D+12&=\{10,11,12,13,14\}\\
D+15&=\{13,14,15,16,17\}\\
D+18&=\{16,17,18,19,20\}\\
D+21&=\{19,20,21,22,23\}\\
D+24&=\{22,23,24,25,26\}\\
D+27&=\{25,26,27,28,29\}\\
D+30&=\{28,29,30,31,32\}\\
D+34&=\{32,33,34,35,36\}\\
D+37&=\{35,36,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $5+3+4+5+3+3+3+3+3+3+4+1=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=10\ne 12=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $2$ and $1-2\equiv 39\pmod{40}$. Since $\gcd(2,40)=2$, the two choices with denominator $\pm 2$ are inadmissible. Since $1\cdot 1=1+0\cdot 40$, the inverse of $1$ is $1$; the last two values are $-1\equiv 39$ and $2\cdot 1\equiv 2\pmod{40}$. The normalization multiset is $(2,39,39,2)$. Its minimum is $2$ and the value $2$ occurs $2$ times. Thus the stabilizer has order $2$, and this affine orbit has $40\cdot 16/2=320$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{3}=\{0,1,3\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 3,\pm(3-1)\}=\{0,1,2,3,37,38,39\}.\]
Choose $B=\{0,7,12,17,21,27,34\}$ and $C=\{2,6,11,17,23,27,32,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{4,5,6,7,9,10,12,13,14,15,17,20,21,22,27,34\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,2,3,37,38,39\}\\
D+7&=\{4,5,6,7,8,9,10\}\\
D+12&=\{9,10,11,12,13,14,15\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+21&=\{18,19,20,21,22,23,24\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+34&=\{31,32,33,34,35,36,37\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+5+5+4+6+6=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{4,5,6,9,10,11,12,14,15,16,17,20,21,25,26,30,31,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{0,1,2,3,4,5,39\}\\
D+6&=\{3,4,5,6,7,8,9\}\\
D+11&=\{8,9,10,11,12,13,14\}\\
D+17&=\{14,15,16,17,18,19,20\}\\
D+23&=\{20,21,22,23,24,25,26\}\\
D+27&=\{24,25,26,27,28,29,30\}\\
D+32&=\{29,30,31,32,33,34,35\}\\
D+37&=\{0,34,35,36,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+4+5+6+6+4+5+3=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=7\ne 8=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $3$ and $1-3\equiv 38\pmod{40}$. Since $3\cdot 27=1+2\cdot 40$, the inverse of $3$ is $27$; the next two values are $27$ and $1-27\equiv 14\pmod{40}$. Since $\gcd(2,40)=2$, the two choices with denominator $\pm 2$ are inadmissible. The normalization multiset is $(3,38,27,14)$. Its minimum is $3$ and the value $3$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{4}=\{0,1,4\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 4,\pm(4-1)\}=\{0,1,3,4,36,37,39\}.\]
Choose $B=\{4,9,15,17,26,28,34,39\}$ and $C=\{0,5,7,12,14,19,21,27,29,38\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,5,6,8,9,11,13,17,19,22,24,25,30,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{0,1,3,4,5,7,8\}\\
D+9&=\{5,6,8,9,10,12,13\}\\
D+15&=\{11,12,14,15,16,18,19\}\\
D+17&=\{13,14,16,17,18,20,21\}\\
D+26&=\{22,23,25,26,27,29,30\}\\
D+28&=\{24,25,27,28,29,31,32\}\\
D+34&=\{30,31,33,34,35,37,38\}\\
D+39&=\{0,2,3,35,36,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+6+3+7+4+5+3=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,5,6,7,8,9,10,11,12,13,14,15,16,17,19,20,21,22,24,26,27,29,31,33,38\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,3,4,36,37,39\}\\
D+5&=\{1,2,4,5,6,8,9\}\\
D+7&=\{3,4,6,7,8,10,11\}\\
D+12&=\{8,9,11,12,13,15,16\}\\
D+14&=\{10,11,13,14,15,17,18\}\\
D+19&=\{15,16,18,19,20,22,23\}\\
D+21&=\{17,18,20,21,22,24,25\}\\
D+27&=\{23,24,26,27,28,30,31\}\\
D+29&=\{25,26,28,29,30,32,33\}\\
D+38&=\{1,2,34,35,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+4+3+4+3+5+3+3=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=8\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $4$ and $1-4\equiv 37\pmod{40}$. Since $\gcd(4,40)=4$, the two choices with denominator $\pm 4$ are inadmissible. Since $3\cdot 27=1+2\cdot 40$, the inverse of $3$ is $27$; the last two values are $-27\equiv 13$ and $4\cdot 27\equiv 28\pmod{40}$. The normalization multiset is $(4,37,13,28)$. Its minimum is $4$ and the value $4$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{5}=\{0,1,5\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 5,\pm(5-1)\}=\{0,1,4,5,35,36,39\}.\]
Choose $B=\{0,6,9,12,15,18,21,27,29,38\}$ and $C=\{2,5,8,11,14,17,20,23,26,29,32,35\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,6,8,9,11,12,14,15,17,18,20,21,23,26,27,29,32,38\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,4,5,35,36,39\}\\
D+6&=\{1,2,5,6,7,10,11\}\\
D+9&=\{4,5,8,9,10,13,14\}\\
D+12&=\{7,8,11,12,13,16,17\}\\
D+15&=\{10,11,14,15,16,19,20\}\\
D+18&=\{13,14,17,18,19,22,23\}\\
D+21&=\{16,17,20,21,22,25,26\}\\
D+27&=\{22,23,26,27,28,31,32\}\\
D+29&=\{24,25,28,29,30,33,34\}\\
D+38&=\{2,3,33,34,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+4+3+3+3+3+4+5+3=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,6,9,12,15,18,21,24,27,30,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,6,7,37,38\}\\
D+5&=\{0,1,4,5,6,9,10\}\\
D+8&=\{3,4,7,8,9,12,13\}\\
D+11&=\{6,7,10,11,12,15,16\}\\
D+14&=\{9,10,13,14,15,18,19\}\\
D+17&=\{12,13,16,17,18,21,22\}\\
D+20&=\{15,16,19,20,21,24,25\}\\
D+23&=\{18,19,22,23,24,27,28\}\\
D+26&=\{21,22,25,26,27,30,31\}\\
D+29&=\{24,25,28,29,30,33,34\}\\
D+32&=\{27,28,31,32,33,36,37\}\\
D+35&=\{0,30,31,34,35,36,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+3+3+3+3+3+3+3+3+2+2=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=10\ne 12=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $5$ and $1-5\equiv 36\pmod{40}$. Since $\gcd(5,40)=5$, the two choices with denominator $\pm 5$ are inadmissible. Since $\gcd(4,40)=4$, the two choices with denominator $\pm 4$ are inadmissible. The normalization multiset is $(5,36)$. Its minimum is $5$ and the value $5$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{6}=\{0,1,6\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 6,\pm(6-1)\}=\{0,1,5,6,34,35,39\}.\]
Choose $B=\{0,8,12,15,19,27,29,36,38\}$ and $C=\{4,6,8,15,18,22,26,30,34,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,7,8,9,10,11,12,14,15,17,19,21,23,24,26,27,28,29,30,36,38\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,5,6,34,35,39\}\\
D+8&=\{2,3,7,8,9,13,14\}\\
D+12&=\{6,7,11,12,13,17,18\}\\
D+15&=\{9,10,14,15,16,20,21\}\\
D+19&=\{13,14,18,19,20,24,25\}\\
D+27&=\{21,22,26,27,28,32,33\}\\
D+29&=\{23,24,28,29,30,34,35\}\\
D+36&=\{1,2,30,31,35,36,37\}\\
D+38&=\{3,4,32,33,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+4+5+3+6+3+3+2=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,4,7,8,9,10,11,12,14,15,16,18,19,20,22,24,26,28,29,30,31,33\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+4&=\{3,4,5,9,10,38,39\}\\
D+6&=\{0,1,5,6,7,11,12\}\\
D+8&=\{2,3,7,8,9,13,14\}\\
D+15&=\{9,10,14,15,16,20,21\}\\
D+18&=\{12,13,17,18,19,23,24\}\\
D+22&=\{16,17,21,22,23,27,28\}\\
D+26&=\{20,21,25,26,27,31,32\}\\
D+30&=\{24,25,29,30,31,35,36\}\\
D+34&=\{0,28,29,33,34,35,39\}\\
D+37&=\{2,3,31,32,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+4+4+5+3+4+4+2+1=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $6$ and $1-6\equiv 35\pmod{40}$. Since $\gcd(6,40)=2$, the two choices with denominator $\pm 6$ are inadmissible. Since $\gcd(5,40)=5$, the two choices with denominator $\pm 5$ are inadmissible. The normalization multiset is $(6,35)$. Its minimum is $6$ and the value $6$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{7}=\{0,1,7\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 7,\pm(7-1)\}=\{0,1,6,7,33,34,39\}.\]
Choose $B=\{0,2,10,12,15,25,27,29,38\}$ and $C=\{2,4,7,12,15,17,26,29,31,34,39\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,8,9,10,11,12,13,14,15,17,19,23,25,26,27,28,29,36,38\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,6,7,33,34,39\}\\
D+2&=\{1,2,3,8,9,35,36\}\\
D+10&=\{3,4,9,10,11,16,17\}\\
D+12&=\{5,6,11,12,13,18,19\}\\
D+15&=\{8,9,14,15,16,21,22\}\\
D+25&=\{18,19,24,25,26,31,32\}\\
D+27&=\{20,21,26,27,28,33,34\}\\
D+29&=\{22,23,28,29,30,35,36\}\\
D+38&=\{4,5,31,32,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+5+4+5+3+3+2=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{2,3,5,8,9,10,11,12,13,14,15,16,17,19,22,24,25,27,29,30,32,35,37\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,8,9,35,36\}\\
D+4&=\{3,4,5,10,11,37,38\}\\
D+7&=\{0,1,6,7,8,13,14\}\\
D+12&=\{5,6,11,12,13,18,19\}\\
D+15&=\{8,9,14,15,16,21,22\}\\
D+17&=\{10,11,16,17,18,23,24\}\\
D+26&=\{19,20,25,26,27,32,33\}\\
D+29&=\{22,23,28,29,30,35,36\}\\
D+31&=\{24,25,30,31,32,37,38\}\\
D+34&=\{0,1,27,28,33,34,35\}\\
D+39&=\{0,5,6,32,33,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+6+5+3+4+3+6+3+1+1+1=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=9\ne 11=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $7$ and $1-7\equiv 34\pmod{40}$. Since $7\cdot 23=1+4\cdot 40$, the inverse of $7$ is $23$; the next two values are $23$ and $1-23\equiv 18\pmod{40}$. Since $\gcd(6,40)=2$, the two choices with denominator $\pm 6$ are inadmissible. The normalization multiset is $(7,34,23,18)$. Its minimum is $7$ and the value $7$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\clearpage
\subsection*{Modulus 40: certificate for $A_{8}=\{0,1,8\}$}
In $\Z/40\Z$ the difference mask is
\[D=\{0,\pm1,\pm 8,\pm(8-1)\}=\{0,1,7,8,32,33,39\}.\]
Choose $B=\{0,10,12,15,21,25,27,36,38\}$ and $C=\{2,8,11,14,17,20,23,26,32,37\}$.
\paragraph{Independence and coverage of $B$.} The positive differences between distinct ordered representatives are
\[\Delta_+(B)=\{2,3,4,5,6,9,10,11,12,13,15,17,21,23,24,25,26,27,28,36,38\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+0&=\{0,1,7,8,32,33,39\}\\
D+10&=\{2,3,9,10,11,17,18\}\\
D+12&=\{4,5,11,12,13,19,20\}\\
D+15&=\{7,8,14,15,16,22,23\}\\
D+21&=\{13,14,20,21,22,28,29\}\\
D+25&=\{17,18,24,25,26,32,33\}\\
D+27&=\{19,20,26,27,28,34,35\}\\
D+36&=\{3,4,28,29,35,36,37\}\\
D+38&=\{5,6,30,31,37,38,39\}.
\end{align*}
Counting newly covered residues in this order gives $7+7+6+5+3+3+3+2+4=40$, so $D+B=\Z/40\Z$.
\paragraph{Independence and coverage of $C$.} The positive differences between distinct ordered representatives are
\[\Delta_+(C)=\{3,5,6,9,11,12,14,15,17,18,20,21,23,24,26,29,30,35\}.\]
This set avoids the nonzero part of $D$; symmetry of $D$ excludes the negatives as well. The individual translates are
\begin{align*}
D+2&=\{1,2,3,9,10,34,35\}\\
D+8&=\{0,1,7,8,9,15,16\}\\
D+11&=\{3,4,10,11,12,18,19\}\\
D+14&=\{6,7,13,14,15,21,22\}\\
D+17&=\{9,10,16,17,18,24,25\}\\
D+20&=\{12,13,19,20,21,27,28\}\\
D+23&=\{15,16,22,23,24,30,31\}\\
D+26&=\{18,19,25,26,27,33,34\}\\
D+32&=\{0,24,25,31,32,33,39\}\\
D+37&=\{4,5,29,30,36,37,38\}.
\end{align*}
Counting newly covered residues in this order gives $7+5+5+5+3+3+3+2+2+5=40$, so $D+C=\Z/40\Z$.
The two families are therefore subfactors, and $|B|=9\ne 10=|C|$.
\paragraph{Affine normalization.} The first two normalized values are $8$ and $1-8\equiv 33\pmod{40}$. Since $\gcd(8,40)=8$, the two choices with denominator $\pm 8$ are inadmissible. Since $7\cdot 23=1+4\cdot 40$, the inverse of $7$ is $23$; the last two values are $-23\equiv 17$ and $8\cdot 23\equiv 24\pmod{40}$. The normalization multiset is $(8,33,17,24)$. Its minimum is $8$ and the value $8$ occurs $1$ times. Thus the stabilizer has order $1$, and this affine orbit has $40\cdot 16/1=640$ members.

\paragraph{Conclusion for modulus 40.} The distinct minima are $2,3,4,5,6,7,8$, hence these orbits are disjoint. Their total is $4160$, and $6\cdot 4160-40\cdot 16\cdot(40-2)=640\ge0$.

% END certificates.tex

\clearpage
\endgroup
\paragraph{Conclusion.} The finite certificates and the universal argument for $n\ge41$ exhaust all composite $n>11$. This proves the lower bound.

% END question1.tex

\clearpage

% BEGIN problem1.tex
\section{Part II. Problem 1: arithmetic characterization of strong index instability}\label{sec:p1}
\subsection{Separate the two endpoint conditions}
The endpoints $p,q$ defined in Section~\ref{sec:common} must both occur and be distinct. If $p=q$, strong instability is impossible. Assume $p<q$, translate $A$ so that $0\in A$, and put
\[r=n-kq,\qquad s=dp-n,\qquad 0\le r<k,\quad 0\le s<d.\]
These are the unused packing capacity at the upper endpoint and the extra covering multiplicity at the lower endpoint. They are different quantities and need not vanish.
\step{Step 1. Express the constraints in a cyclic binary word.}
For a proposed center set $B$, let $b_t=1$ if $t\in B$ and 0 otherwise, with indices modulo $n$. For any mask $C\subseteq G$ define
\[(M_Cb)_t=\sum_{c\in C}b_{t-c}.\]
This is the number of translates $C+x$ with $x\in B$ containing $t$, since $t=c+x$ exactly when $x=t-c$. Summing over all residues and using the fact that each translation permutes $G$ yields
\begin{align*}\sum_{t\in G}(M_Cb)_t&=\sum_{c\in C}\sum_{t\in G}b_{t-c}\\&=\sum_{c\in C}\sum_{j\in G}b_j=|C||B|.\end{align*}
\step{Step 2. Upper endpoint.}
The conditions are
\[(M_Ab)_t\in\{0,1\}\quad(\forall t),\qquad \sum_{t\in G}(1-(M_Ab)_t)=r.\]
The first is precisely disjointness, since two translates containing the same $t$ would give multiplicity at least two. By the preceding summation formula the second gives
\[n-k|B|=r=n-kq\quad\Longrightarrow\quad |B|=q.\]
Such a packing is maximal: adding another center would require $k(q+1)=n-r+k>n$. Conversely a subfactor of size $q$ has disjoint translates and exactly $r$ uncovered positions, so both conditions follow.
\step{Step 3. Lower endpoint.}
The conditions are
\[(M_Db)_t\ge1,\qquad b_tb_{t-\delta}=0\quad(\delta\in D\setminus\{0\}),\qquad \sum_t((M_Db)_t-1)=s.\]
The first gives $D+B=G$; the products forbid precisely the nonzero differences in $D$. Hence \eqref{eq:subfactor} holds. Summing gives
\[d|B|-n=s=dp-n\quad\Longrightarrow\quad |B|=p.\]
Conversely a subfactor of size $p$ satisfies \eqref{eq:subfactor}, so its covering multiplicities and products meet these conditions, and the sum is $s$. Thus the endpoint questions are now exact existence questions with fixed nonnegative defect budgets, not approximate density conditions.

Denote the numbers of subfactors of size $q$ and $p$ respectively by $N_+(A,n)$ and $N_-(A,n)$. Thus strong instability holds precisely when $p<q$ and both counts are positive. The complementary and collision calculations below give additional exact criteria; the subsequent state reconstruction calculates these counts directly.

% BEGIN problem1_complementary.tex
\subsection{Complementary incidence and integral polynomial reconstruction}
For $b\in G$ let $U_b=\ind_{A+b}$. The symmetric and antisymmetric incidence channels satisfy
\begin{align*}
 \|U_b+U_c\|_2^2-\|U_b-U_c\|_2^2
 &=\sum_{x\in G}4U_b(x)U_c(x)\\
 &=4|(A+b)\cap(A+c)|.
\end{align*}
For binary $u$ with $m_x=(M_Au)_x$, define the packing energy
\begin{align*}
 E_{\rm pack}(u)&=\sum_x\binom{m_x}{2}\\
 &=\sum_x\sum_{b<c}u_bu_c U_b(x)U_c(x)\\
 &=\sum_{b<c}u_bu_c|(A+b)\cap(A+c)|.
\end{align*}
Here $<$ is a fixed ordering of $G$. Every summand is nonnegative, so vanishing is equivalent to disjointness. For the proposed upper and lower endpoint occupancies $u,v$ respectively, set
\[ e_+=\mathbf1-M_Au,\qquad e_-=M_Dv-\mathbf1.\]
The exact constraints are $u,v$ binary, $e_+$ binary of mass $r$, $e_-$ nonnegative integral of mass $s$, and
\begin{equation}\label{eq:defect}
 M_Au=\mathbf1-e_+,\qquad M_Dv=\mathbf1+e_-,\qquad E_{\rm pack}(v)=0.
\end{equation}
Summing the first two equations gives $|\operatorname{supp}u|=q$ and $|\operatorname{supp}v|=p$. The lower packing condition is essential; covering alone is insufficient. Conversely the endpoint conditions give precisely these equations.

For a mask $C$ write $P_C(X)=\sum_{c\in C}X^c$ with representatives in $[0,n-1]$, and for a vector $b$ put $P_b(X)=\sum_{j=0}^{n-1}b_jX^j$. Let $Q_n=X^n-1$. Cyclic convolution is multiplication modulo $Q_n$, since the coefficient at residue $t$ sums all products with exponents adding to $t$ modulo $n$. To solve $M_Cb=y$ integrally, put $Y=P_y$ and factor
\[G_C=\gcd(P_C,Q_n),\qquad K_C=Q_n/G_C,\qquad V_C=P_C/G_C.\]
Take the gcd monic; because $Q_n$ is a product of distinct monic cyclotomic polynomials these are integral polynomials. If a solution exists, $P_CP_b-Y=Q_nL$ for an integral $L$, so $G_C\mid Y$. Assuming divisibility, put $Y_0=Y/G_C$. As $\gcd(V_C,K_C)=1$ over $\mathbb Q$, find $U,W\in\mathbb Q[X]$ with $UV_C+WK_C=1$. Thus any solution has residue
\[ R=\operatorname{rem}_{K_C}(UY_0).\]
An integral solution forces $R$ integral by monic division. Conversely if $R$ is integral, $V_CR-Y_0$ is a multiple of $K_C$ over $\mathbb Q$ and monic division shows its quotient integral. It follows that all integral solutions of degree less than $n$ are
\begin{equation}P_b=R+K_CT,\quad T\in\Z[X],\quad \deg T<\deg G_C,\label{eq:polynomial-inverse}\end{equation}
with $T=0$ if $G_C=1$. The degree restriction follows because $\deg R<\deg K_C$. In the degenerate case $K_C=1$ take $R=0$. This is an exact integral inverse, not an assertion that its solutions are binary. For prescribed binary upper limits $l_j$, the extra constraint $0\le b_j\le l_j$ for integers $b_j$ is equivalent to
\[\sum_j(b_j-l_j/2)^2=\tfrac14\sum_jl_j.\]
Indeed each term with $l_j=0$ is at least zero and each with $l_j=1$ is at least $1/4$, with equality only for the allowed occupancies. Thus no spectral cancellation can replace the local binary tests.

\subsection{Large--small flip, cyclic flux, and weighted inverse}
For a vector $z$ define $\check z(t)=z(-t)$ and cyclic convolution $(z*w)(t)=\sum_x z(x)w(t-x)$. Commutativity follows by replacing $x$ by $t-x$; associativity follows by expanding the two sums and replacing the inner variable by its difference from the outer variable. For proposed endpoint configurations define the correlation
\[c=u*\check v,\qquad c(t)=\sum_xu(x)v(x-t),\quad 0\le c(t)\le p,\quad \sum_t c(t)=pq.\]
Assuming \eqref{eq:defect}, convolve the upper equation with $\check v$ and the reversed lower equation with $u$. Since $D=-D$, reversal commutes with $M_D$. This yields
\[M_Ac=p\mathbf1-f,\quad M_Dc=q\mathbf1+g_0,\quad f=e_+*\check v,\quad g_0=u*\check e_-.\]
The bounds are $0\le f(t)\le r$, $0\le g_0(t)\le s$, $\sum f=rp$, $\sum g_0=sq$, by summing the convolution and using the binary factors. Subtracting the two equations after multiplication by $d$ and $k$ gives
\[ (dM_A-kM_D)c=(r+s)\mathbf1-df-kg_0=:\rho.\]
Here $dp-kq=(n+s)-(n-r)=r+s$ and $\sum\rho=n(r+s)-r(n+s)-s(n-r)=0$. Let $(Pz)(t)=z(t-1)$ and $T(X)=(dP_A(X)-kP_D(X))/(1-X)$. The numerator vanishes at $1$, so $T\in\Z[X]$. Setting $J=T(P)c$ gives
\[(I-P)J=\rho,\qquad \sum_{t=a}^{b}\rho(t)=J(b)-J(a-1)\]
for any cyclic interval of length at most $n$, by telescoping. Simultaneous conjugation by any permutation matrix $H$ gives $(I-HPH^{-1})(HJ)=H\rho$.

Let $\zeta=\exp(2\pi i/n)$. In the unitary Fourier basis $n^{-1/2}\zeta^{-jt}$ the eigenvalues of $M_C$ are $P_C(\zeta^j)$. Define
\[I=\{a>1:a\mid n,\ \Phi_a\mid P_A,\ \Phi_a\mid P_D\},\quad m=\operatorname{lcm}(\{1\}\cup I),\quad h=n/m.\]
A root of unity of order $a$ has minimal polynomial $\Phi_a$, so every common-kernel Fourier mode has period dividing $m$. If $r=s=0$, the two correlation equations force all other nonconstant Fourier coefficients to vanish. Then $c$ is $m$-periodic and $h\mid pq$ since $c$ is integral. Since $pq=n^2/(kd)$, this is equivalent to $kd\mid nm$.

For nonzero defects let $\Pi_m z(t)=h^{-1}\sum_{a=0}^{h-1}z(t+am)$ and $c_\perp=(I-\Pi_m)c$. The projection is orthogonal and commutes with convolution, giving $M_Ac_\perp=-(I-\Pi_m)f$ and $M_Dc_\perp=(I-\Pi_m)g_0$. When $m<n$, let $\lambda_*>0$ be the minimum of $|P_A(\zeta^j)|^2+|P_D(\zeta^j)|^2$ over modes perpendicular to the $m$-periodic space. It is positive because the common kernel lies in that space. Parseval's identity and projection onto a space containing the constants give
\begin{align*}
\lambda_*\|c_\perp\|_2^2
&\le \|(I-\Pi_m)f\|_2^2+\|(I-\Pi_m)g_0\|_2^2\\
&\le\sum_t(f(t)-rp/n)^2+\sum_t(g_0(t)-sq/n)^2\\
&\le r^2p(1-p/n)+s^2q(1-q/n).
\end{align*}
The last inequality follows from $f^2\le rf$, $g_0^2\le sg_0$ and their masses. Write $pq=hu+v_0$, $0\le v_0<h$ (the integer $u$ here is a quotient, not the occupancy). An $h$-entry integral fiber of mass $ha+b$, $0\le b<h$, has squared deviation from its mean at least $b(h-b)/h$. If two entries differ by at least two, moving a unit from the larger to the smaller decreases the squared sum by $2(x-y-1)>0$. At a minimum the entries are $a$ or $a+1$, with $b$ of the latter; substitution gives the bound. With $F(b)=b(h-b)$, for $a+b<h$ one has $F(a)+F(b)-F(a+b)=2ab$; for $a+b\ge h$ one has $F(a)+F(b)-F(a+b-h)=2(h-a)(h-b)$. Both are nonnegative. Iterating over the fiber residues gives $\|c_\perp\|_2^2\ge v_0(h-v_0)/h$. Hence a necessary obstruction is
\[\lambda_*\frac{v_0(h-v_0)}h\le r^2p(1-p/n)+s^2q(1-q/n).\]
For $m=n$ the perpendicular space is zero and this test is vacuous. These conditions are necessary, not sufficient.

Indeed the unweighted flip may erase residuals. Put $R_+=M_Au-\mathbf1+e_+$, $R_-=M_Dv-\mathbf1-e_-$. The coupled equations alone impose $R_+*\check v=0$ and $u*\check R_-=0$, allowing Fourier support in zeros of the other factor. In $\Z/36\Z$ take $A=\{0,1,3,4,6,7\}$, so $D=[-7,7]$ modulo $36$, $p=3,q=6,r=0,s=9$. Take $U=\{0,2,4,6,8,10\}$ and $V=\{0,12,24\}$. Their differences cover each even residue once and no odd residue, so $c=\ind_{2G}$. Three even and three odd mask elements give $M_Ac=3\mathbf1$. The seven even and eight odd members of $D$ give $M_Dc=7$ on even and $8$ on odd residues, agreeing with the relaxed $g_0$ of values $1,2$ and mass $54=sq$. Yet the upper multiplicities at residues $0,\ldots,35$ are
\[\big(\underbrace{1,1,1}_{0-2},\underbrace{2,2,2}_{3-5},\underbrace{3,\ldots,3}_{6-11},\underbrace{2,2,2}_{12-14},\underbrace{1,1,1}_{15-17},\underbrace{0,\ldots,0}_{18-35}\big).\]
The squared norm of $R_+$ with $e_+=0$ is $18+6+24=48$. No upper configuration of size six exists since independent centers require cyclic gaps at least eight. The relaxed data need not factor as actual defects.

For a nonempty binary $b$, put $b^\sharp(j)=2^j b(j)$ for $0\le j<n$. If $l$ is its largest occupied index, then for $|z|=1$
\[\left|\sum_j b^\sharp(j)z^j\right|\ge 2^l-\sum_{j<l}2^j=1.\]
Thus convolution by $b^\sharp$ or its reversal is invertible and all singular values are at least one. Set $c_+^\sharp=u*\check v^\sharp$, $c_-^\sharp=u^\sharp*\check v$, $P^\sharp=\sum_jv^\sharp(j)$, $Q^\sharp=\sum_ju^\sharp(j)$, where $\check v^\sharp$ denotes the reversal of the weighted vector. The exact coupled equations are
\[M_Ac_+^\sharp=P^\sharp\mathbf1-e_+*\check v^\sharp,\qquad M_Dc_-^\sharp=Q^\sharp\mathbf1+u^\sharp*\check e_-.\]
They follow by convolution from \eqref{eq:defect}; conversely subtract the right sides and invert the respective weighted convolutions to obtain $R_+=R_-=0$. In particular
\[\mathcal E=\|R_+*\check v^\sharp\|_2^2+\|u^\sharp*\check R_-\|_2^2+E_{\rm pack}(v)\]
vanishes exactly when \eqref{eq:defect} holds, and bounds the sum of squared unweighted residuals and the packing energy below. The nonempty assumption follows from $p,q\ge1$.

\subsection{Signed modular collision reconstruction}
Let $\mathcal G$ be a directed labelled multigraph on $t$ vertices, each edge $i\to j$ of label $\delta\in G$ forbidding equality $x_j-x_i=\delta$. For a subset $F$ of its edges, the equalities are consistent if and only if the signed sum of labels along every closed path vanishes modulo $n$ (traversing backwards negates the label). Necessity follows by telescoping. Conversely fix a root and spanning tree in each undirected component; let $\eta_i$ be the path sum from its root. Every tree equality forces $x_i=y_{\gamma(i)}+\eta_i$, where $y_{\gamma(i)}$ is the root value. Each nontree equality closes a tree path, and is satisfied by the zero signed cycle condition. This includes loops and parallel edges. Writing $\beta_n(F)$ for the consistency indicator and $\kappa(F)$ for the number of components including isolated vertices, there are exactly $\beta_n(F)n^{\kappa(F)}$ solutions.
By inclusion--exclusion over the forbidden equalities the number avoiding every edge is the nonnegative integer
\[\Xi_n(\mathcal G)=\sum_{F\subseteq E(\mathcal G)}(-1)^{|F|}\beta_n(F)n^{\kappa(F)}.\]
Indeed expand the product of $1$ minus each equality indicator and sum over $G^t$. For a nonloop edge $e:i\to j$ with label $\delta$, impose $x_j=x_i+\delta$ to get twisted contraction $\mathcal G/e$: a label for $x_h-x_j=\epsilon$ becomes $\epsilon+\delta$ on $x_h-x_i$, and a label for $x_j-x_h=\epsilon$ becomes $\epsilon-\delta$ on $x_i-x_h$. This substitution is bijective on the imposed-equality assignments, proving $\Xi_n(\mathcal G)=\Xi_n(\mathcal G-e)-\Xi_n(\mathcal G/e)$. A zero loop forces value zero; a nonzero loop may be deleted; an edgeless graph gives $n^t$. These rules terminate without testing assignments.

For the upper endpoint take $q$ labelled vertices and for every $i<j$ forbid all $x_j-x_i\in D$. Since $0\in D$ all entries are distinct; symmetry of $D$ identifies independence. At size $q$ independence implies maximality by the floor bound. Each unordered configuration gives $q!$ assignments, hence $\Xi_n(\mathcal G_+)=q!N_+(A,n)$.

For the lower endpoint let $\Omega=\{1,\ldots,p\}\times D$ be the $dp=n+s$ labelled slots. The values $x_i+a$ for $(i,a)\in\Omega$ induce a partition $\pi$ by equality. Covering is equivalent to exactly $n$ blocks. Normalize $0\in A\subseteq D$. Independence requires at most one slot in $\{1,\ldots,p\}\times A$ per block; this also excludes repeated centers. No two distinct slots at a fixed center may coincide. Since $\sum_{C\in\pi}(|C|-1)=s$, there are at most $s$ nonsingleton blocks and at most $2s$ slots in them. For each admissible partition impose the equalities $x_j-x_i=a-b$ for slots $(i,a),(j,b)$ in the same block. If inconsistent discard it; otherwise reconstruct $x_i=y_{\gamma(i)}+\eta_i$ by the cycle lemma. Slots in different blocks must be unequal. When their components coincide this is the constant test $\eta_i+a\ne\eta_j+b$; otherwise forbid
\[y_{\gamma(j)}-y_{\gamma(i)}=\eta_i+a-\eta_j-b.\]
The resulting forbidden graph is $\mathcal G_\pi$. Discard failed constant tests. All permissible assignments reconstruct exactly the given partition, so different partitions count disjoint assignments. Conversely each lower subfactor gives $p!$ labelled assignments and one such partition. Consequently
\[\sum_{\pi\ \text{admissible and consistent}}\Xi_n(\mathcal G_\pi)=p!N_-(A,n).\]
Thus $p<q$ and positivity of the two counts give another necessary-and-sufficient arithmetic criterion.

% END problem1_complementary.tex

\subsection{Reconstruct a cyclic word from arithmetic transitions}
\step{Step 1. Define the state and transition.}
Choose residue representatives in $[0,n-1]$. For the upper channel take $C=A,F=\varnothing$; for the lower take $C=D,F=D\setminus\{0\}$. In either channel put $w=\max C$. Because $p<q$, both masks have positive width; also $0,w\in C$ and $F\subseteq\{1,\ldots,w\}$. A state $x=(x_1,\ldots,x_w)\in\{0,1\}^w$ records the last $w$ bits. Append $e\in\{0,1\}$ and move to $y=(x_2,\ldots,x_w,e)$ (if $w=1$, $y=(e)$). Define
\[z_0=e,\quad z_j=x_{w+1-j}\ (1\le j\le w),\quad M=\sum_{a\in C}z_a,\quad I_F=\prod_{a\in F}(1-ez_a).\]
For an actual word $z_a=b_{t-a}$ and $M$ is the multiplicity at position $t$. In the lower channel $I_F=1$ exactly when no forbidden pair of centers is introduced.
\step{Step 2. Assign weights and build the matrices.}
Keep an upper transition only when $M\le1$, and give it the monomial $X^{1-M}$. Keep a lower transition only when $M\ge1$ and $I_F=1$, and give it $X^{M-1}$. All other entries are zero. These are the matrices $P_+(X)$ and $P_-(X)$. Equivalently the weight is the nonnegative integer exponent of $X$. The use of nonnegative coefficients ensures that a positive coefficient means an actual allowed walk, not cancellation between formal terms.
\step{Step 3. Prove the forward and reverse maps.}
For a labelled periodic word $(b_0,\ldots,b_{L-1})$ extend $b_{t+L}=b_t$ to all integer $t$. Set $x_i^{(t)}=b_{t-w+i-1}$ and append $e_t=b_t$. Then
\[x_i^{(t+1)}=x_{i+1}^{(t)}\ (i<w),\qquad x_w^{(t+1)}=b_t,\qquad x^{(L)}=x^{(0)}.\]
The local conditions in the endpoint conditions ensure every transition is permitted, so the word produces a closed walk. In reverse, extend a closed walk periodically and set $b_t=x_w^{(t+1)}$. For every $i$ the shift identity gives
\[x_i^{(t)}=x_{i+1}^{(t-1)}=\cdots=x_w^{(t-w+i)}=b_{t-w+i-1}.\]
Thus the original state and appended bit are recovered uniquely; the transitions impose exactly the original local conditions. This works even when $L\le w$, since all indices refer to periodic lifts rather than to an assumed long nonoverlapping window.

Matrix multiplication sums products of entries over all walks; taking the trace restricts the endpoint to equal the initial state. For either channel a nonzero walk contributes a monomial whose exponent is the sum of the local defects, since $X^{h_1}\cdots X^{h_L}=X^{h_1+\cdots+h_L}$. Therefore the coefficient $[X^H]\operatorname{tr}(P(X)^L)$ counts exactly the labelled valid periodic words of weight $H$. A word is labelled by its residue positions; there is no division by cyclic rotations. For $L=n$, the endpoint conditions gives
\begin{align*}N_+(A,n)&=[X^r]\operatorname{tr}(P_+(X)^n)=\#\{B: B\text{ subfactor},\ |B|=q\},\\N_-(A,n)&=[X^s]\operatorname{tr}(P_-(X)^n)=\#\{B: B\text{ subfactor},\ |B|=p\}.
\end{align*}
Consequently the exact endpoint criterion is
\[\boxed{A\text{ strongly index unstable}\iff p<q\text{ and }N_+(A,n)N_-(A,n)>0.}\]
The reverse map recovers the center sets from the corresponding walks, so the criterion is constructive.

\subsection{Compress and restore the zero-defect recurrence}
\step{Step 1. Derive the affine recurrence.}
A transition of weight zero has $M=1$ as an integer in either channel. Reducing that equality modulo two gives
\[e=1+\sum_{a\in C\setminus\{0\}}x_{w+1-a}\quad\text{in }\F_2.\]
Since $w\in C$, the coefficient of $x_1$ in this expression is one. The map $T:x\mapsto(x_2,\ldots,x_w,e)$ is invertible: from its output recover $x_2,\ldots,x_w,e$, and then recover
\[x_1=1+e+\sum_{a\in C\setminus\{0,w\}}x_{w+1-a}.\]
It is affine over $\F_2^w$, so it has a finite permutation order $\tau$, with $T^\tau=\mathrm{id}$. The actual clean graph $Z=P(0)$ retains only those transitions satisfying the integer and independence conditions. It is a subgraph of the permutation graph of $T$, so each vertex has at most one incoming and one outgoing clean edge. Its directed cycle lengths divide $\tau$. The congruence alone is not used as a substitute for the integer constraints.
\step{Step 2. Shorten a positive-defect walk.}
Suppose an admissible closed walk of length $N$ has total integer weight $H>0$. Let $j$ be the number of positive-weight edges. Each has weight at least 1, so $1\le j\le H$. Between those edges are $j$ clean runs of lengths $L_i\ge0$, with $N=j+\sum_i L_i$. Euclidean division gives $L_i=\tau a_i+b_i$, where $0\le b_i<\tau$. Every $\tau$ consecutive clean steps in a run return to their starting state by $T^\tau=\mathrm{id}$. Remove such complete blocks. Each join retains the same state, so no edge is made invalid and no positive weight is lost. The shortened length is
\begin{align*}N_0&=j+\sum_i b_i\le j+j(\tau-1)=j\tau\le H\tau,\\N-N_0&=\tau\sum_i a_i\ge0.
\end{align*}
Thus $1\le N_0\le H\tau$ and $N_0\equiv N\pmod\tau$.
\step{Step 3. Reverse the compression exactly.}
If a block was removed, its starting vertex lies on a clean cycle, because the removed block is itself a nonempty closed walk in the clean permutation subgraph. That vertex is retained at the join, even when $b_i=0$. At any clean-cycle vertex, $\tau$ clean steps return to the vertex and preserve weight. Insert $(N-N_0)/\tau$ such blocks to reconstruct length $N$. Conversely a bounded core that visits a clean-cycle vertex may be extended by any nonnegative multiple of $\tau$ without changing weight. A core with no clean-cycle vertex can be used at its own length, not arbitrarily extended.
\step{Step 4. State the exact finite criterion.}
For one channel set $V_0=\{x:(Z^\tau)_{xx}=1\}$ and let $P^\circ$ be the principal submatrix on its complement. For $H>0$ define
\begin{align*}f_H(j)&=[X^H]\operatorname{tr}(P(X)^j),\\g_H(j)&=[X^H]\big(\operatorname{tr}(P(X)^j)-\operatorname{tr}((P^\circ(X))^j)\big),\\F_H&=\{1\le j\le H\tau:f_H(j)>0\},\\\mu_H(a)&=\min\{1\le j\le H\tau:j\equiv a\pmod\tau,\ g_H(j)>0\}.
\end{align*}
Use $+\infty$ for an empty minimum. The difference defining $g_H$ counts exactly the walks visiting $V_0$, since the deleted submatrix counts walks avoiding it. Hence a length $N$ walk of weight $H>0$ exists exactly when $N\in F_H$ or $N\ge\mu_H(N\bmod\tau)$. Necessity follows by shortening, and sufficiency by the reinsertion just proved. If $H=0$, the test is simply $\operatorname{tr}(Z^N)>0$. Apply these tests separately with $H=r$ and $H=s$, and require $p<q$. The positive-defect core bounds are $r\tau_+\le(k-1)\tau_+$ and $s\tau_-\le(d-1)\tau_-$. Short cores are abstract state walks; they are not asserted to be subfactors in smaller moduli where mask elements might coincide. This is the bounded-core characterization.

\subsection{Exact subgroup and period-quotient reconstruction}
These reductions may be applied before the endpoint tests. Let $H=\langle D\rangle$ and $g=[G:H]$. Because $0\in A$, every element of $A$ belongs to $H$. Choose coset representatives $x_1,\ldots,x_g$, and write $B_i=(B\cap(x_i+H))-x_i$. Points in distinct cosets have difference outside $H$ and hence outside $D$. Within a coset the difference test is unchanged by translation. Also
\[D+B=\bigcup_{i=1}^g\big(x_i+(D+B_i)\big).\]
The terms lie in distinct cosets, so $D+B=G$ if and only if $D+B_i=H$ for every $i$. Thus $B$ is a subfactor in $G$ precisely when all $B_i$ are subfactors in $H$. Conversely take any such $B_i$ and form $B=\bigcup_i(x_i+B_i)$. The cardinalities add, proving that the original spectrum is the $g$-fold sumset of the spectrum in $H$.

Now let $K=\{z\in H:D+z=D\}$, a subgroup because periods are closed under addition and negation and include zero. As $0\in D$, one has $K\subseteq D$. Write $h=|K|$, $M=|H/K|$, $\pi:H\to H/K$, $\bar A=\pi(A)$ and $\bar D=\pi(D)=\bar A-\bar A$. The identity $D=\pi^{-1}(\bar D)$ follows because $D$ is a union of complete $K$-cosets. An independent $B_i$ contains at most one point in any $K$-coset, since distinct points there differ by a nonzero element of $K\subseteq D$. For distinct centers in different cosets, a forbidden difference occurs exactly when their quotient difference belongs to $\bar D$. The covering identity is
\[D+B_i=\pi^{-1}\big(\bar D+\pi(B_i)\big).\]
It follows that $B_i$ projects to a quotient subfactor with unchanged cardinality. Conversely, choose one representative of each occupied coset of a quotient subfactor; both identities guarantee a subfactor upstairs. Combining the two inverse lifts proves that the original spectrum is the $g$-fold sumset of the quotient spectrum.

For completeness, the theoretical endpoints must be checked in the original group. Put $\bar k=|\bar A|$, $\bar d=|\bar D|$, $\bar p=\lceil M/\bar d\rceil$, $\bar q=\lfloor M/\bar k\rfloor$, $r_0=M-\bar k\bar q$, $s_0=\bar d\bar p-M$, and $e=h\bar k-k\ge0$. Since $n=ghM$ and $d=h\bar d$, direct substitution gives
\begin{align*}n-kg\bar q&=ghM-g(h\bar k-e)\bar q=g(hr_0+e\bar q),\\dg\bar p-n&=hg\bar d\bar p-ghM=ghs_0.\end{align*}
The first quantity is nonnegative, so $g\bar q\le q$ and equality holds exactly when the remainder is below $k$. The second is nonnegative, so $p\le g\bar p$ and equality holds exactly when $ghs_0<d$, or $gs_0<\bar d$. If $\bar\alpha,\bar\beta$ are the actual quotient endpoints, the inverse lifts give
\[p\le g\bar p\le g\bar\alpha\le g\bar\beta\le g\bar q\le q.\]
Therefore original strong instability forces quotient strong instability and both remainder equalities of endpoints. Conversely quotient strong instability and the conditions $g(hr_0+e\bar q)<k$, $gs_0<\bar d$ give original actual endpoints $p<q$. This proves the exact restoration criterion, rather than assuming that floor and ceiling operations commute with multiplication by the coset count.

\subsection{Fixed-mask eventual periodicity}
Let $A_0\subset\Z$ be a fixed finite set normalized to minimum 0 and maximum $w_0$. For $n>2w_0$, the distinct members of $A_0$ and $D_0=A_0-A_0$ remain distinct modulo $n$. The upper mask is $A_0$; the lower mask is $D_0+w_0$ with forbidden positive lags $D_0\cap\Z_{>0}$. Translation of the covering mask only translates its multiplicities. Consequently the two graphs and their affine orders $\tau_+,\tau_-$ are fixed, independently of $n$. If $d=k$, strong instability is impossible. If $d>k$, then
\[q-p\ge n/k-1-n/d-1=n(d-k)/(kd)-2.\]
Set $L=\operatorname{lcm}(k,d,\tau_+,\tau_-)$ and choose $N_*$ strictly greater than $2w_0,(k-1)\tau_+,(d-1)\tau_-,2kd/(d-k)$. For $n\ge N_*$ the endpoints are distinct and the defects $r=n\bmod k$, $s=(-n)\bmod d$ depend only on $n\bmod L$. A positive-defect core is shorter than $N_*$, so the test at length $n$ is exactly whether the appropriate minimum $\mu_H(n\bmod\tau)$ is finite. A zero-defect test depends only on $n\bmod\tau$ because each clean cycle length divides $\tau$. Both endpoint tests are therefore unchanged when $n$ is replaced by $n+L$. This yields the stated eventual periodicity for fixed masks; the initial range uses the exact transition-matrix criterion.

\subsection{A concrete reconstruction with nonzero defects}
Take $G=\Z/11\Z$, $A=\{0,1\}$. Then $D=\{-1,0,1\}$, $k=2$, $d=3$, $q=5$, $p=4$, and $r=s=1$.
\step{Upper channel.} The states are 0 and 1. The possible transitions $0\to0$, $0\to1$, $1\to0$, $1\to1$ have multiplicities $0,1,1,2$, respectively. The last is forbidden, so
\[P_+(X)=\begin{pmatrix}X&1\\1&0\end{pmatrix}.\]
A weight-one closed walk uses exactly one $0\to0$ edge and all remaining edges alternate. Its core has length 1, with ten clean steps inserted in five 2-cycles. The reconstructed centers can be $B_+=\{0,2,4,6,8\}$. Their $A$-translates are $\{0,1\},\{2,3\},\{4,5\},\{6,7\},\{8,9\}$; they cover ten residues without overlap and leave exactly one hole. A sixth translate is impossible because $6\cdot2>11$.
\step{Lower channel.} Translate the covering mask to $C=\{0,1,2\}$, which merely translates the covering multiplicities. Forbid lag 1, which is sufficient for independence since $D$ is symmetric. In the order $00,01,10,11$, testing each possible appended bit gives
\[P_-(X)=\begin{pmatrix}0&1&0&0\\0&0&1&0\\1&X&0&0\\0&0&X&0\end{pmatrix}.\]
For example $10\to01$ appends 1, has multiplicity $1+0+1=2$, obeys the forbidden-lag constraint and has weight 1. The clean cycle is $00\to01\to10\to00$. The core $10\to01\to10$ has length 2 and weight 1, and three clean 3-cycles restore length $2+9=11$. The centers $B_-=\{0,3,6,9\}$ have cyclic gaps $3,3,3,2$, so no pair differs by $\pm1$. The four neighborhoods are
\[\{10,0,1\},\quad\{2,3,4\},\quad\{5,6,7\},\quad\{8,9,10\}.\]
They cover all eleven residues; only residue 10 is covered twice. Thus the excess is 1 as required, and $|B_-|=4$. Since $4<5$ and the general bounds exclude sizes outside this interval, the subset is strongly index unstable. Both weighted traces have coefficient 11 at $X^1$: in each channel there are eleven choices of the labelled position of the unique weight-one edge, and the other edges are then forced by the clean return. This illustrates how a small core reconstructs the actual endpoint sets rather than only recording a numerical condition.

% BEGIN problem1_examples.tex
\subsection{Further evaluation and explicit examples}
For either state matrix write $P(X)=\sum_{j\ge0}P_jX^j$. With $C_{0,0}=I$, $C_{0,h}=0$ for $h>0$ and $C_{i,h}=0$ for $h<0$, the coefficient recurrence is
\[C_{i+1,h}=\sum_{j=0}^h C_{i,h-j}P_j,\qquad C_{i,h}=[X^h]P(X)^i.\]
It follows from multiplication of polynomials. All terms have nonnegative coefficients, so terms above the desired total degree $H$ can be discarded at every stage, including repeated squaring. From a positive diagonal entry at $(n,H)$ select a positive summand, decreasing length by one and subtracting the edge weight from $H$. At length zero the only nonzero term is the identity with degree zero. Reversing these selections reconstructs a closed path and thus the original binary word. The two endpoint witnesses need not share the same initial state or centers. To calculate the affine order of the clean rule, write it as $x\mapsto Lx+c$ and use the invertible augmented matrix $\left(\begin{smallmatrix}L&c\\0&1\end{smallmatrix}\right)$ over $\F_2$. Its order equals the order of the affine map, since fixing all $(x,1)$ forces the linear part to be identity and the translation part zero.

For $A=\{0,1\}$ in $\Z/12\Z$, $k=2,d=3,p=4,q=6,r=s=0$. Upper multiplicity one forces $b_t+b_{t-1}=1$, hence precisely two alternating words. Lower multiplicity one forces $b_{t-1}+b_t+b_{t+1}=1$; subtracting consecutive equations gives $b_{t-1}=b_{t+2}$, so there are three words of period three with one occupied position per period. All are independent. For example $B_+=\{0,2,4,6,8,10\}$ and $B_-=\{0,3,6,9\}$. The two counts are $2$ and $3$ and their product is positive.

For $A=\{0,1,3,4,6,7\}$ in $\Z/36\Z$, $D=[-7,7]$ modulo 36, since each of $1,\ldots,7$ occurs as a positive difference and none larger can occur. The parameters are $k=6,d=15,p=3,q=6,r=0,s=9$. Independence forces gaps at least eight and covering forces gaps at most fifteen. Indeed a gap of sixteen leaves its midpoint uncovered; a gap of at most fifteen is covered from its ends. Thus $8|B|\le36$, excluding the theoretical upper size six. The centers $\{0,12,24\}$ and $\{0,9,18,27\}$ attain sizes three and four. For size three write gaps $g_i=8+h_i$; then $0\le h_i\le7$ and $\sum h_i=12$. The number of ordered gap triples is $\binom{14}{2}-3\binom{6}{2}=46$ by subtracting those with one $h_i\ge8$ (two cannot occur). Each size-three set has three choices of distinguished center, so $N_-=36\cdot46/3=552$, whereas $N_+=0$. This subset is unstable but not strongly unstable.

\subsection{Factorized family with many clean cycles}
Let $m\ge3$ be divisible by three. In $\Z/12m\Z$ take $A_m=\{0,1,2m,2m+1\}$. Its difference mask is
\[D_m=\{-1,0,1\}+\{-2m,0,2m\},\]
with nine distinct residues, because $2m>2$ and $4m+2<12m$. Here $p=4m/3$, $q=3m$, and both defects vanish. The upper polynomial factors as $(1+X)(1+X^{2m})$. Choose a binary word $c$ modulo $2m$ with $c_j+c_{j+m}=1$. The first $m$ entries are free and uniquely determine the remaining ones, giving $2^m$ choices. Define $b_{2j}=c_j,b_{2j+1}=0$, periodically modulo $12m$. For even $t=2j$ the mask convolution is $c_j+c_{j-m}=1$, and for odd $t=2j+1$ the odd mask entries give the same sum. Thus $M_{A_m}b=\mathbf1$ and $|B_+|=3m$. These $2^m$ distinct words have periods dividing $4m$, so at least $2^m/(4m)$ different clean directed cycles are needed to produce them, since each such cycle yields at most $4m$ labelled words.

For the lower channel put $h_0=2m/3$ and choose $B_-=\{3j:0\le j<h_0\}+\{0,6m\}$. In units of three, the subgroup of multiples of three has order $4m=6h_0$ and the centers become intervals $[0,h_0-1]$ and $[3h_0,4h_0-1]$. Adding $\{-h_0,0,h_0\}$ partitions respectively $[-h_0,2h_0-1]$ and $[2h_0,5h_0-1]$. Together they give all $6h_0$ residues exactly once. Restoring units of three and adding $\{-1,0,1\}$ covers every residue of $\Z/12m\Z$ exactly once, as these choices distinguish residue classes modulo three. The direct tiling $D_m+B_-$ implies independence, for a nonzero forbidden difference $b-b'\in D_m$ would give the collision $b+0=b'+(b-b')$. Therefore $|B_-|=2h_0=4m/3$ attains the lower endpoint. Since $4m/3<3m$, this proves strong instability for the family.

% END problem1_examples.tex

% END problem1.tex

\clearpage

% BEGIN problem2.tex
\section{Part III. Problem 2: spectrum-polynomial characterization}\label{sec:p2}
We retain the notation of Section~\ref{sec:common} and characterize all three specified classes: $\Sp=[p,q]\cap\Z$, $\Sp=\{p,q\}$, and $\{p,q\}\subseteq\Sp$. Unlike the two endpoint channels, the spectrum calculation must use a single occupancy for each candidate size.
\subsection{Complementary defects at every cardinality}
Let $b$ be binary and $B=\{x:b_x=1\}$. The convolution $(M_Cb)_x$ counts translates of $C$ containing $x$. Therefore the subfactor conditions are equivalent to the simultaneous identities
\[M_Ab=\mathbf1-e_+,\quad M_Db=\mathbf1+e_-,\qquad e_+(x)\in\{0,1\},\quad e_-(x)\in\N.\]
At size $t\in[p,q]\cap\Z$ the defect masses are $r_t=n-kt$, $s_t=dt-n$. Indeed summing over $x$ and substituting $y=x-c$ in each term gives $\sum_x(M_Cb)_x=|C|\sum_yb_y$. Thus $\sum e_+=r_t$ and $\sum e_-=s_t$, and
\[dr_t+ks_t=d(n-kt)+k(dt-n)=n(d-k).\]
Conversely these simultaneous defect equations for one binary $b$ enforce independence and maximality, and the mass of either channel forces $|B|=t$.

\subsection{Difference-wall matrix and local acceptance}
For a cyclic binary function the condition of independence and covering can be expressed directly as
\begin{equation}\label{eq:localbinary}
b_x\sum_{\delta\in D\setminus\{0\}}b_{x+\delta}=0,\qquad \sum_{\delta\in D}b_{x+\delta}\ge1\qquad(x\in G).
\end{equation}
For the first, every term is nonnegative and a positive term is a pair of distinct occupied residues with difference in $D$. For the second, $D=-D$ makes it exactly $D+B=G$. Thus the conditions are both necessary and sufficient, including the requirement of nonemptiness. Choose one integer representative for each residue of $D$ in the interval $(-n/2,n/2]$, giving the mask $\widetilde D$ and $R=\max_{\delta\in\widetilde D}|\delta|$. For even $n$ the residue $n/2$ is included only once. If $R=0$, then $A$ is a singleton, the unique subfactor is $G$, $p=q=n$, and the spectrum polynomial is $F_{A,n}(z)=z^n$.

For $R\ge1$ let $V_R=\{0,1\}^{2R}$ be the states, $|V_R|=2^{2R}$. For $u,v\in V_R$ indexed from zero put
\[J(u,v)=\prod_{j=0}^{2R-2}\ind_{\{u_{j+1}=v_j\}}.\]
If $J=1$, form the window $w_j=u_j$ for $0\le j<2R$ and $w_{2R}=v_{2R-1}$. Define
\[I(w)=w_R\sum_{\delta\in\widetilde D\setminus\{0\}}w_{R+\delta},\qquad C(w)=\sum_{\delta\in\widetilde D}w_{R+\delta}.\]
Let $E(u,v)$ be one when $J=1$, $I(w)=0$, and $C(w)\ge1$, and zero otherwise. No window need be formed when $J=0$. Define
\begin{equation}\label{eq:specmatrix}
(T_D(z))_{uv}=\begin{cases}z^{u_R},&E(u,v)=1,\\0,&E(u,v)=0.\end{cases}
\end{equation}
Every entry is $0,1$ or $z$ and depends only on the given mask. There are at most two possible successors of each state. For each $\ell\ge1$ matrix multiplication gives
\[(T_D(z)^\ell)_{uv}=\sum_{u^{(1)},\ldots,u^{(\ell-1)}}\prod_{i=0}^{\ell-1}(T_D(z))_{u^{(i)},u^{(i+1)}},\quad u^{(0)}=u,\ u^{(\ell)}=v.\]
The identity is immediate at $\ell=1$. Multiplying the formula by $T_D(z)$ and summing the intervening state gives the formula at $\ell+1$, proving it for all $\ell$. A nonzero summand has exponent equal to the sum of central occupancies. Set $F_{A,n}(z)=\operatorname{tr}(T_D(z)^n)$ for $R\ge1$.

\subsection{Exact forward and inverse reconstruction}
\begin{theorem}\label{thm:spectrum-poly}
For every $n\ge1$ and nonempty $A\subseteq\Z/n\Z$ the polynomial just constructed satisfies
\[F_{A,n}(z)=\sum_{B:\,D\cap(B-B)=\{0\},\ D+B=G} z^{|B|}.\]
\end{theorem}
\begin{proof}
The singleton case was already treated. Otherwise expand the trace as the sum over $n$ states $u^{(0)},\ldots,u^{(n-1)}$ with $u^{(n)}=u^{(0)}$. For a nonzero summand extend states periodically. The shift condition implies $u^{(i)}_{j+1}=u^{(i+1)}_j$ and, iterating, $u^{(i)}_j=u^{(i+j)}_0$. Define $b_i=u^{(i)}_0$ for all $i\in\Z$, which is $n$-periodic. Every window coordinate satisfies $w^{(i)}_j=b_{i+j}$, including the final one from the next state. This remains true when $2R=n$ and the first and last window coordinates describe the same residue. Admissibility gives
\[0=b_{i+R}\sum_{\delta\in\widetilde D\setminus\{0\}}b_{i+R+\delta},\qquad 1\le\sum_{\delta\in\widetilde D}b_{i+R+\delta}.\]
Since $i\mapsto i+R$ permutes residues, these are exactly \eqref{eq:localbinary}. Hence $B=\{x:b_x=1\}$ is a subfactor. Its contribution has exponent $\sum_i u^{(i)}_R=\sum_i b_{i+R}=|B|$.
Conversely, for any subfactor $B$ set $b_x=\ind_{\{x\in B\}}$ and $u^{(i)}=(b_i,b_{i+1},\ldots,b_{i+2R-1})$ with periodic indexing. Each consecutive pair has the required shift and its window obeys the two local conditions, so it is an admitted edge. Periodicity closes the walk after $n$ steps. Taking coordinate zero of each state recovers $b$; the forward shift reconstruction recovers every state from that $b$. The two maps are inverse and no quotient by rotation is taken because the positions are labelled by the original residues. Thus each subfactor contributes once, with exactly its cardinality as exponent.
\end{proof}
Writing $F_{A,n}(z)=\sum_{t=0}^n c_tz^t$, we have $c_t\ge0$ and $t\in\Sp$ exactly when $c_t>0$. No size outside $[p,q]$ can occur.

\subsection{Clock--Wall integer reconstruction and classifications}
Since $c_t$ counts subsets of size $t$, $0\le c_t\le\binom nt\le2^n$. Choose $L=2^n+1$ and compute the integer
\[N_A=\begin{cases}L^n,&D=\{0\},\\\operatorname{tr}(T_D(L)^n),&D\ne\{0\}.\end{cases}\]
Evaluation is a ring homomorphism, hence $N_A=\sum_{j=0}^n c_jL^j$. All coefficients are strictly below the base. For $0\le t\le n$, the part $\sum_{j<t}c_jL^j$ is between $0$ and $(L-1)\sum_{j<t}L^j=L^t-1$, also when $t=0$ with the empty sum. Therefore
\[\left\lfloor N_A/L^t\right\rfloor=\sum_{j=t}^n c_jL^{j-t}=c_t+L\left\lfloor N_A/L^{t+1}\right\rfloor.\]
For $t=n$ the final floor is zero. Subtraction yields the exact digit
\begin{equation}\label{eq:digit}C_t(A,n)=\left\lfloor N_A/L^t\right\rfloor-L\left\lfloor N_A/L^{t+1}\right\rfloor=c_t.\end{equation}
This computation uses only the original mask and modulus. For a direct integer implementation take $T=T_D(L)$, write $n=\sum_j\epsilon_j2^j$ with $\epsilon_j\in\{0,1\}$, and compute $H_0=T$, $H_{j+1}=H_j^2$. Induction gives $H_j=T^{2^j}$, so $\prod_jH_j^{\epsilon_j}=T^n$; taking the trace gives $N_A$.
\begin{theorem}\label{thm:digits-classes}
The three classes of Problem 2 have the exact arithmetic characterizations
\begin{align*}
\Sp=[p,q]\cap\Z&\iff\prod_{t=p}^q C_t>0,\\
\Sp=\{p,q\}\quad(p<q)&\iff C_pC_q>0\text{ and }\sum_{t=p+1}^{q-1}C_t=0,\\
\{p,q\}\subseteq\Sp&\iff C_pC_q>0.
\end{align*}
For $p=q$, all three properties hold and $C_p>0$. Strong index instability holds if and only if $p<q$ and $C_pC_q>0$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:spectrum-poly} and \eqref{eq:digit}, $t\in\Sp$ exactly when $C_t>0$. The factors are nonnegative integers, so the product is positive exactly when all factors are positive. This proves the first equivalence because no sizes outside the interval occur. For the second, the positive endpoint product ensures both endpoints occur and the sum of nonnegative intermediate digits is zero exactly when none occur; conversely spectrum equal to the endpoints forces those conditions. The third is precisely positivity of the two endpoint digits and also works for $p=q$. Existence of a subfactor and the bounds imply the singleton spectrum in the coincident case. The strong instability assertion follows from the original definition of the two subindices.
\end{proof}

\subsection{Explicit spectrum computations}
For $A=\{0,1\}$ in $\Z/12\Z$ we have $D=\{-1,0,1\}$, $R=1$, $p=4$, $q=6$. In a shift $(a,b)\to(b,c)$ the two tests are $b(a+c)=0$ and $a+b+c\ge1$. Testing the eight triples shows that only $001,010,100,101$ are allowed, with weights $1,z,1,1$, respectively. The other four triples $000,011,110,111$ fail at least one test. In state order $00,01,10,11$ the matrix is
\[T_D(z)=\begin{pmatrix}0&1&0&0\\0&0&z&0\\1&1&0&0\\0&0&0&0\end{pmatrix}.\]
Write $Q$ for its leading $3\times3$ block. Direct multiplication gives
\[Q^2=\begin{pmatrix}0&0&z\\z&z&0\\0&1&z\end{pmatrix},\qquad Q^3=\begin{pmatrix}z&z&0\\0&z&z^2\\z&z&z\end{pmatrix}=zQ+zI_3.\]
For $f_j=\operatorname{tr}(Q^j)$, $f_0=3$, $f_1=0$, $f_2=2z$, and $f_j=zf_{j-2}+zf_{j-3}$ for $j\ge3$. Successive substitution yields
\begin{align*}
f_3&=3z,& f_4&=2z^2,& f_5&=5z^2,\\
f_6&=2z^3+3z^2,&f_7&=7z^3,&f_8&=2z^4+8z^3,\\
f_9&=9z^4+3z^3,&f_{10}&=2z^5+15z^4,&f_{11}&=11z^5+11z^4,\\
f_{12}&=2z^6+24z^5+3z^4.
\end{align*}
Independently, every admissible gap for this mask must be two or three: one violates independence and four or more leaves an uncovered point; two or three suffice for both conditions. For $t$ centers in modulus $n$, the number of length-three gaps is $a=n-2t$. There are $\binom{t}{a}$ ordered gap lists if $0\le a\le t$. Each with an initial residue gives a subfactor, and each subfactor of size $t$ gives $t$ such ordered descriptions. Thus $c_t=(n/t)\binom{t}{n-2t}$ in the permitted interval. For $n=12$ the counts are $3,24,2$ for $t=4,5,6$, agreeing with the trace. With $L=4097$, $N_A=3L^4+24L^5+2L^6$; the successive floors at powers $4,5,6,7$ are $3+24L+2L^2,24+2L,2,0$, and the digit differences give $3,24,2$. The endpoint product is $6$, the product of all digits is $144$, and the intermediate sum is $24$, so the first and third classes hold but the second does not.

For the same mask in $\Z/9\Z$, $p=3,q=4$, $F_{A,9}(z)=3z^3+9z^4$ by $f_9$, or by the same gap count $9\binom{3}{3}/3=3$ and $9\binom{4}{1}/4=9$. With $L=2^9+1$, the integer $3L^3+9L^4$ has those two digits. Their product is $27$ and the intermediate sum is empty, so all three properties hold.

For $A=\{0,1,3,4,6,7\}$ in $\Z/36\Z$, $D=[-7,7]$ modulo 36, $p=3,q=6$. The gap criterion $8\le g_i\le15$ established in Part II forces $3\le t\le4$. For $t=3$, writing $h_i=g_i-8$ gives the $46$ gap lists already counted. For $t=4$, the four $h_i$ sum to four, so each is automatically at most seven and there are $\binom73=35$ lists. Hence $c_3=36\cdot46/3=552$, $c_4=36\cdot35/4=315$, and $c_5=c_6=0$. Thus $F_{A,36}(z)=552z^3+315z^4$; $N_A=552L^3+315L^4$ with $L=2^{36}+1$ gives the respective digits $552,315,0,0$. None of the three classes holds because the upper theoretical endpoint is missing, although the subset is index unstable.

\subsection{Exact subgroup and period reductions of the polynomial}
Translate $A$ to contain zero and let $H=\langle D\rangle$, $g=[G:H]$. The coset lift in Part II identifies each subfactor in $G$ uniquely with an ordered $g$-tuple of subfactors in $H$, with size equal to the sum of component sizes. Therefore
\[F_{A,n}(z)=\sum_{B_1,\ldots,B_g}z^{\sum_i|B_i|}=\prod_{i=1}^g\left(\sum_{B_i}z^{|B_i|}\right)=F_{A,H}(z)^g.\]
If the local coefficients are $a_j$, the coefficient of $z^t$ upstairs is $\sum_{j_1+\cdots+j_g=t}\prod_{i=1}^ga_{j_i}$ by the multiplication rule. Next let $K=\{u:D+u=D\}$ be the period subgroup in $G$, $h=|K|$, and $\pi:G\to G/K$. Since $K\subseteq D$ and $D=\pi^{-1}(\pi D)$, a subfactor contains one representative in each occupied quotient coset and projects to a quotient subfactor. Conversely any choice of one representative per occupied quotient coset is valid: forbidden differences and coverage lift exactly as shown in Part II. A quotient subfactor of size $t$ has $h^t$ distinct lifts of size $t$. Summing yields
\[F_{A,n}(z)=F_{\pi A,G/K}(hz).\]
These reductions can be applied before the integer digit evaluation. The original theoretical endpoints must still be calculated using $n,k,d$ in the original group.

% END problem2.tex

\clearpage

% BEGIN gap_cycle.tex
\section{Part IV. Problems 1 and 2: additive gap-cycle characterization}\label{sec:gap}
\subsection{Express subfactors as finite local gap conditions}
Instead of testing only the two endpoints, the additive gap construction records every possible cardinality. Choose distinct integer representatives of $A$ in $[0,n-1]$, translate their minimum to zero, and write $C$ for the resulting set. Put $R=\max C<n$ and $E=\{c-c':c,c'\in C,c>c'\}$. Here $E\subseteq[1,R]\cap\Z$ is a positive integer difference mask, not the triangular lattice mask of Question 1. The image of $\{0\}\cup E\cup(-E)$ modulo $n$ is $D$. The theoretical bound uses $d=|D|$, which can be smaller than $2|E|+1$ because residues can coincide. If $R=0$, $A$ is a singleton and the only subfactor is $G$ itself, giving spectrum $\{n\}$. Assume $R\ge1$ below.
\step{Step 1. Replace centers by periodic gaps.}
For a nonempty $B$ with $t$ elements, choose representatives $0\le b_0<\cdots<b_{t-1}<n$. Extend to all $i\in\Z$ by $b_{i+jt}=b_i+jn$ for $0\le i<t$. Define $g_i=b_{i+1}-b_i$. Then
\[g_i\ge1,\quad g_{i+t}=g_i,\quad \sum_{i=0}^{t-1}g_i=b_t-b_0=n.\]
Conversely given these positive gaps, choose the first center to be 0 and use the partial sums $b_i=\sum_{j=0}^{i-1}g_j$ for $1\le i<t$. They are strictly increasing and below $n$, so they give $t$ distinct residues. Their successive gaps, including the wrap from the last center to 0, are exactly the specified gaps. A different initial center changes only the translation.
\step{Step 2. Independence becomes exclusion of consecutive sums.}
Two distinct occupied residues conflict exactly when some pair of lifted centers is separated by $e\in E$: a congruence to $\pm e$ can be turned into an ordinary difference $e$ by choosing lifts and ordering them. Conversely, since $0<e<n$, two centers separated by $e$ project to distinct residues. For the lifted sequence, every positive difference of centers is a consecutive sum of positive gaps. A sum of more than $R$ gaps is greater than $R$, so cannot belong to $E$. Thus independence is exactly
\begin{equation}\label{eq:gap-ind}\sum_{j=0}^{a-1}g_{i+j}\notin E\qquad(i\in\Z,\ 1\le a\le R).\end{equation}
\step{Step 3. Covering becomes a finite local test.}
A lifted integer is covered if it is a center or is at distance in $E$ from some lifted center. Indeed the congruence $x\equiv b+\delta\pmod n$, $\delta\in C-C$, is equivalent to $x-\delta$ being a lift of $b$. If $x$ is between two centers $b_i,b_{i+1}$, write $x=b_i+u$ with $1\le u<g_i$. The distances from $x$ to the centers to the left and to the right are respectively
\begin{align*}x-b_{i-a}&=u+\sum_{j=1}^{a}g_{i-j},\\b_{i+1+a}-x&=g_i-u+\sum_{j=1}^{a}g_{i+j},\qquad a\ge0.
\end{align*}
For $a>R$ these distances exceed $R$. Consequently coverage is exactly the condition that for each $i$ and each integer $1\le u<g_i$, at least one of the two displayed distances lies in $E$ for some $0\le a\le R$ (the empty sum is zero). If $g_i\ge2R+2$, the point $b_i+R+1$ is at least $R+1$ from every center, and cannot be covered. Thus every subfactor satisfies $1\le g_i\le2R+1$.

Conversely, a periodic positive gap word of total length $n$ satisfying this bound, \eqref{eq:gap-ind}, and the local coverage condition reconstructs a center set by Step 1. Step 2 proves its independence, and Step 3 proves full coverage of every lifted integer, hence every residue. Equation~\eqref{eq:subfactor} gives maximality. This proves both directions of the local gap characterization. The argument uses periodic lifts even for $t=1$ or $t<R$, when a local inspection window can go around the circle more than once.

\subsection{From local conditions to weighted cycles}
\step{Step 1. Construct the overlap graph.}
Let $Q=\{1,\ldots,2R+1\}$. A word $(w_{-R},\ldots,w_R)\in Q^{2R+1}$ is admissible if its central gap $w_0$ satisfies the independence and coverage tests of the local gap test. The graph $\Gamma_E$ has vertices all length-$2R$ words in $Q$. Each admissible word gives a directed edge
\[(w_{-R},\ldots,w_{R-1})\longrightarrow(w_{-R+1},\ldots,w_R)\]
with weight $(w_0,1)$. Adding edge weights along a walk records the sum of gap lengths and the number of gaps. There are at most $(2R+1)^{2R}$ vertices, so the graph is finite and determined by the difference mask alone.
\step{Step 2. Prove the forward and inverse statements.}
A subfactor produces a periodic gap word by the local gap test. At each index $i$, use the admissible window $(g_{i-R},\ldots,g_{i+R})$. The windows overlap in $2R$ entries and close after $t$ steps because the gaps are periodic. The resulting closed walk has weight
\[\sum_{i=0}^{t-1}(g_i,1)=(n,t).\]
For the inverse, index the vertices of a nonempty closed walk by $i$ modulo its length $t$; write $v_j^{(i)}$ for entry $j$ of vertex $i$, with $0\le j<2R$. The shift condition is $v_{j+1}^{(i)}=v_j^{(i+1)}$. Iteration gives $v_j^{(i)}=v_0^{(i+j)}$. Set $g_i=v_0^{(i+R)}$. Then every edge window has entries $g_{i-R},\ldots,g_{i+R}$ (the appended coordinate comes from the next vertex). Its central gap is $g_i$, and admissibility imposes all the local tests. If the total weight is $(n,t)$, the gaps sum to $n$, and the local gap test reconstructs a subfactor of size $t$. Hence
\[\boxed{t\in\Sp\quad\Longleftrightarrow\quad(n,t)\text{ is a nonempty closed-walk weight in }\Gamma_E.}\]
\step{Step 3. Decompose closed walks without losing connectivity.}
List the simple directed cycles of $\Gamma_E$ as $\gamma_1,\ldots,\gamma_M$, identifying cyclic rotations and allowing loops. Let their weights be $v_i=(\ell_i,t_i)$ with $\ell_i\ge t_i\ge1$. A nonempty closed walk can be decomposed into simple directed cycles: whenever it has an internal repeated vertex, remove the segment between two successive occurrences with no internal repeat, joining the equal endpoints. Repeat until no edges remain. Every removed segment is a simple cycle, and every edge occurrence of the original walk belongs to exactly one removed cycle. Their union is connected after ignoring directions, since it is the edge support of the original walk.

If $J$ is the set of cycles used and cycle $i$ occurs $m_i\ge1$ times, write $b_J=\sum_{i\in J}v_i$. Then the total weight is
\[\sum_{i\in J}m_iv_i=b_J+\sum_{i\in J}(m_i-1)v_i.\]
Conversely take any nonempty connected family $J$ and any integers $a_i\ge0$. Make a directed multigraph with $1+a_i$ copies of each edge of cycle $i$. At every vertex the indegree equals the outdegree, since each constituent directed cycle contributes equal incoming and outgoing multiplicity. Its nonzero edge support is connected by the hypothesis on $J$. Start following unused outgoing edges from a vertex of positive degree. The trail cannot stop away from its initial vertex: at a different endpoint, it has used one more incoming than outgoing edge, so balance implies an unused outgoing edge. It therefore returns to its starting vertex. If unused edges remain, some vertex of this trail is incident to an unused edge by connectivity; the unused degrees are still balanced. Construct another closed trail there and splice it into the first one. Each splice uses more edges, so after finitely many splices all edges have been used once. Project the copies back onto the original graph. This is a closed walk of weight $\sum_{i\in J}(1+a_i)v_i$.

The forward and reverse constructions prove the exact identity
\[\boxed{\{\text{nonempty closed-walk weights}\}=\bigcup_{J\ \mathrm{connected}}\left(b_J+\sum_{i\in J}\N v_i\right).}\]
The compulsory baseline $b_J$ is essential: keeping one copy of every cycle retains the connected support needed for reconstruction.

\subsection{Determinant compression and arithmetic progressions}
\step{Step 1. Select extreme slopes.}
Fix a connected family $J$. Choose indexed weights $u=(\ell_u,t_u)$ and $v=(\ell_v,t_v)$ of smallest and largest slope $t_i/\ell_i$. Suppose the slopes differ, and put $\Delta=\ell_u t_v-t_u\ell_v>0$. For each other indexed vector $w=(\ell_w,t_w)$ set
\[a_w=\ell_wt_v-t_w\ell_v,\qquad b_w=\ell_ut_w-t_u\ell_w.\]
Both are nonnegative integers, since $t_u/\ell_u\le t_w/\ell_w\le t_v/\ell_v$ and all first coordinates are positive. Expanding each coordinate gives
\begin{align*}a_w\ell_u+b_w\ell_v&=(\ell_wt_v-t_w\ell_v)\ell_u+(\ell_ut_w-t_u\ell_w)\ell_v=\Delta\ell_w,\\a_wt_u+b_wt_v&=(\ell_wt_v-t_w\ell_v)t_u+(\ell_ut_w-t_u\ell_w)t_v=\Delta t_w.\end{align*}
Consequently $\Delta w=a_wu+b_wv$. This is an exact equality over the integers, with nonnegative coefficients; no division of actual cycle counts is assumed.
\step{Step 2. Reduce all other multiplicities to bounded remainders.}
In the expression $b_J+m_uu+m_vv+\sum_wm_ww$, divide each $m_w=\Delta h_w+r_w$ with $0\le r_w<\Delta$. Substitution gives
\begin{align*}&b_J+m_uu+m_vv+\sum_wm_ww\\
&\quad=b_J+\sum_wr_ww+\left(m_u+\sum_wh_wa_w\right)u+\left(m_v+\sum_wh_wb_w\right)v.
\end{align*}
Thus the family equals a finite union of two-generator sectors $c+\N u+\N v$ with offsets $c=b_J+\sum_w r_ww$, $0\le r_w<\Delta$. Every original sum belongs to a sector by the displayed identity. Conversely every sector element uses the original $r_w$ copies of each other generator, nonnegative copies of $u,v$, and the full baseline $b_J$. Hence it belongs to the original family with its connected support intact. If all slopes are equal, choose one generator $u$. Then $\ell_uw=\ell_wu$ coordinatewise. Dividing each other multiplicity by $\ell_u$ gives in the same way a finite union of sectors $c+\N u$ with $0\le r_w<\ell_u$. This includes the single-cycle family.
\step{Step 3. Fix the modulus and solve the two-variable equation.}
For a one-generator sector with $c=(c_1,c_2)$ and $N=n-c_1$, there is exactly one contribution if $N\ge0$ and $\ell_u\mid N$:
\[t=c_2+t_uN/\ell_u.\]
Otherwise that sector contributes nothing. For a two-generator sector, the length condition is
\[\ell_u\alpha+\ell_v\beta=N,\qquad \alpha,\beta\in\N.\]
If $N<0$ or $h=\gcd(\ell_u,\ell_v)$ does not divide $N$, there is no solution. Otherwise choose B\'ezout coefficients $a,b$ with $a\ell_u+b\ell_v=h$ and define $\alpha_0=aN/h$, $\beta_0=bN/h$. Subtract the particular solution from any integral solution and divide by $h$:
\[\frac{\ell_u}{h}(\alpha-\alpha_0)=-\frac{\ell_v}{h}(\beta-\beta_0).\]
The two length coefficients are coprime, hence $\alpha-\alpha_0$ is a multiple of $\ell_v/h$. Therefore all integral solutions, and only those, are
\[\alpha=\alpha_0+j\ell_v/h,\quad \beta=\beta_0-j\ell_u/h,\qquad j\in\Z.\]
Nonnegativity is exactly the interval
\[j_{\min}=\left\lceil-\frac{h\alpha_0}{\ell_v}\right\rceil\le j\le\left\lfloor\frac{h\beta_0}{\ell_u}\right\rfloor=j_{\max}.\]
An empty interval contributes nothing. Otherwise the cardinality coordinate is
\begin{align*}t&=c_2+t_u\alpha+t_v\beta\\&=c_2+t_u\alpha_0+t_v\beta_0+j(t_u\ell_v-t_v\ell_u)/h\\&=c_2+t_u\alpha_0+t_v\beta_0-j\Delta/h.
\end{align*}
Since $h$ divides both length coordinates, $\Delta/h$ is a positive integer. This is a bounded arithmetic progression. The graph has finitely many simple cycles and connected families, and each remainder ranges over a finite set, so there are finitely many sectors. Their union gives the entire spectrum exactly, not just a bound on it. For every produced $t$, recover $j$, the multiplicities $\alpha,\beta$, the connected multigraph and Eulerian walk, the gaps, and finally the centers. Conversely every subfactor follows the chain forward into one of the sectors. This proves the arithmetic-progression characterization for all $n>R$; the singleton case was handled separately.

\subsection{The precise classifications and a structural example}
Let the nonempty progressions and singletons produced by the determinant compression be $P_1,\ldots,P_M$; define $L^*=\min_i\min P_i$, $U^*=\max_i\max P_i$ and $K=|\bigcup_i P_i|$. The union is nonempty by existence of a subfactor, and lies in $[p,q]\cap\Z$ by Section~\ref{sec:common}. In particular, the following are the exact conclusions:
\begin{align*}\text{Problem 1: }&\quad L^*=p<q=U^*;\\
\text{Problem 2(i): }&\quad \Sp=[p,q]\cap\Z\iff K=q-p+1;\\
\text{Problem 2(ii): }&\quad \Sp=\{p,q\}\iff L^*=p,\ U^*=q,\ K=1+\ind_{p<q};\\
\text{Problem 2(iii): }&\quad\{p,q\}\subseteq\Sp\iff L^*=p,\ U^*=q.
\end{align*}
The first line is the exact test for strong index instability. The second follows because a subset of a finite interval with the same cardinality must equal it. The third follows because the extrema ensure both endpoints occur and the count allows no other element; the indicator handles coincident endpoints. The fourth follows because every spectrum value already lies between the theoretical bounds. Thus the progression construction provides necessary-and-sufficient arithmetic characterizations of the requested subset properties. It is not a claim that every qualifying subset has one simple geometric shape.

To evaluate $K$ without double counting, write each progression as $L_i\le t\le U_i$ and $t\equiv a_i\pmod{h_i}$, taking $h_i=1$ for a singleton. For an intersection of progressions, use the maximum lower bound and minimum upper bound. To combine two congruences $t\equiv a\pmod h$ and $t\equiv b\pmod j$, substitute $t=a+hx$; then $hx\equiv b-a\pmod j$. If $\gcd(h,j)\nmid b-a$ the intersection is empty. Otherwise divide by the gcd, invert the resulting coprime coefficient, and obtain one congruence modulo $\operatorname{lcm}(h,j)$. Iterate. If the resulting interval is $[L,U]$ and the residue is $a$ modulo $h$, its cardinality is
\[\max\left(0,\left\lfloor\frac{U-a}{h}\right\rfloor-\left\lceil\frac{L-a}{h}\right\rceil+1\right).\]
Inclusion--exclusion on the finitely many progressions gives $K$. This is arithmetic on the derived sectors and does not require enumeration of the original subfactors.
\subsection*{An infinite family with exactly one missing cardinality}
Let $n=21m$, $m\ge1$, and $A=\{0,1,5\}$. Then $E=\{1,4,5\}$ and $D=\{0,\pm1,\pm4,\pm5\}$ has seven distinct residues, so $p=3m$ and $q=7m$.
\step{Step 1. Exclude $7m-1$.}
Suppose a subfactor has $t=7m-1$ centers. The forbidden positive differences imply each gap is 2, 3, or at least 6. Let $x$ count gaps of 2 and $y$ count gaps at least 6. A gap of 2 cannot be next to a gap of 2 or 3: the sum would be 4 or 5, forbidden by independence. Thus assigning each gap of 2 to its successor gives an injection into the long gaps, so $y\ge x$. Summing all gaps yields
\begin{align*}21m&\ge2x+3(t-x-y)+6y=3t-x+3y,\\3&\ge3y-x\ge2x.
\end{align*}
Hence $x\le1$. If $x=1$, its predecessor and successor are distinct since $t\ge6$, and both are long, so $y\ge2$ and $3\ge3y-1\ge5$, impossible. Thus $x=0$. Every gap is at least 3 and the total excess over 3 is $21m-3t=3$. Any gap different from 3 has length at least 6, so there is exactly one gap of length 6 and all others are 3. The midpoint of that gap is distance 3 from the two endpoints and at least 6 from every other lifted center. None belongs to $E$, contradicting coverage. Therefore $7m-1$ is absent.
\step{Step 2. Construct all the other sizes.}
Use gap words of total length 21:
\begin{align*}W_3&=(7,7,7),&W_4&=(7,3,8,3),\\W_5&=(3,7,2,6,3),&W_7&=(3,3,3,3,3,3,3).
\end{align*}
Each word has its subscript number of gaps. In any cyclic concatenation, all gaps lie in $\{2,3,6,7,8\}$. Every 2 is between 7 and 6, so every sum of two consecutive gaps is at least 6, and longer sums are larger. Single gaps avoid $1,4,5$. Thus the independence condition holds even across joins.

For coverage of gaps 2 and 3, every interior point is distance 1 from an endpoint. For a gap 7 the pairs of endpoint distances are $(1,6),(2,5),(3,4),(4,3),(5,2),(6,1)$; each has an entry in $E$. For a gap 6 only $(3,3)$ fails the endpoint test. This gap occurs after a gap 2 in $W_5$, so the midpoint has distance $3+2=5$ from the previous center. For a gap 8 only $(2,6)$ and $(6,2)$ fail. Such a gap is between two gaps 3 in $W_4$; the corresponding points have distance $2+3=5$ from the previous or following center. Thus every interior point is covered, including at the cyclic joins, and the words reconstruct subfactors.

Concatenate $m$ words to attain every sum of $m$ elements of $\{3,4,5,7\}$. Relative to $7m$, the deficits are sums of $m$ elements of $T=\{0,2,3,4\}$. We claim $mT=\{0\}\cup([2,4m]\cap\Z)$. This is true for $m=1$. If true for $m$, adding $0,2,3,4$ to the interval $[2,4m]$ yields the four integer intervals
\[[2,4m],\quad[4,4m+2],\quad[5,4m+3],\quad[6,4m+4].\]
They overlap or touch for $m\ge1$, so their union is $[2,4m+4]\cap\Z$. Zero is also obtained, one cannot occur because every positive summand is at least two, and no sum exceeds $4(m+1)$. This proves the induction. Subtracting these deficits from $7m$ and using the theoretical bounds and Step 1 gives
\[\boxed{\mathcal S_{21m}(A)=([3m,7m]\cap\Z)\setminus\{7m-1\}.}\]
The endpoints occur and are distinct; there are also intermediate sizes. Hence this family satisfies strong instability and Problem 2(iii), but not 2(i) or 2(ii).

% END gap_cycle.tex

\clearpage

% BEGIN methodology.tex

\clearpage
\appendix
\section{Methodological Summary}\label{sec:method}
\begin{center}
\textit{Subindices and Subfactor Spectra in Finite Cyclic Groups}\\
Chea Luke Berg --- Independent Researcher\\
12 December 2026
\end{center}
The organizing idea of the manuscripts is to separate the conditions that make a family of translates disjoint from those that make it maximal. Each problem is then expressed in a more convenient arithmetic representation, with an explicit construction back to the original cyclic group.

\subsection{The common starting point: packing and covering}
Let $G=\Z/n\Z$, let $A\ne\varnothing$ be a subset of $G$, and put $D=A-A$, $k=|A|$, $d=|D|$. A subfactor $B$ is a maximal set of centers for pairwise disjoint translates of $A$. Two different translates $A+b$ and $A+b'$ intersect exactly when $b-b'\in D$. Moreover, a new center can be added precisely when it lies outside $D+B$. Thus the two conditions are
\[
D\cap(B-B)=\{0\},\qquad D+B=G.
\]
The first gives $k|B|\le n$ by disjointness; the second gives $d|B|\ge n$ by covering. Consequently every attainable size lies between $p=\lceil n/d\rceil$ and $q=\lfloor n/k\rfloor$. The question is which sizes in this interval actually occur.

\subsection{Question 1: why a local replacement proves instability}
For a triple $A=\{0,a,b\}$, consider the map $\pi(x,y)=xa+yb\pmod n$. The triangular lattice mask $E=\{0,\pm(1,0),\pm(0,1),\pm(1,-1)\}$ maps onto $D$. The local replacement argument in Part~I (original Lemma~2) constructs two independent lattice sets
\begin{align*}
 S&=\{(1,1),(1,4),(2,2),(3,3),(4,0),(4,4)\},\\
 T&=\{(1,1),(1,4),(3,2),(4,0),(4,4)\}.
\end{align*}
They have identical neighborhoods $S+E=T+E$, but contain six and five points, respectively. If projection preserves independence and cardinality, their images have the same neighborhood $W$. Choose one maximal independent set $H$ outside $W$. Since $H$ lies outside $W$, neither union introduces a forbidden difference. Both $H\cup\pi(S)$ and $H\cup\pi(T)$ are maximal: the projected sets cover $W$, and $H$ covers its complement. Their sizes differ by one, proving instability (original Lemma~3).

The remaining difficulty is that projection can identify points or create forbidden differences. Twelve lattice symmetries supply alternative replacements. For a primitive pair, meaning $\gcd(n,a,b)=1$, two collision relations $v\cdot(a,b)=w\cdot(a,b)=0$ modulo $n$ imply $n\mid\det(v,w)$ by elimination. The determinant obstruction (original Lemma~4) gives $|\det(v,w)|\le40$. Hence for $n\ge41$, simultaneous failures have collinear collision vectors. The residual direction and exact-zero arguments (original Lemmas~5--7) reduce these failures to a short list of low-order congruences, with the exact-zero cases resolved by explicit gap constructions.

The exceptional-pair count (original Lemma~8) bounds the exceptional primitive pairs by
\[
 B(n)=12\ind_{2\mid n}\varphi(n/2)+18\ind_{3\mid n}\varphi(n/3)+24\ind_{4\mid n}\varphi(n/4),
\]
where a term is omitted if its divisor does not divide $n$. The number of primitive ordered pairs with distinct nonzero entries is $J_2(n)-3\varphi(n)$, where $J_2(n)=n^2\prod_{\ell\mid n,\ \ell\text{ prime}}(1-\ell^{-2})$. The universal arithmetic inequality (original Lemma~9) proves that at least $(n-2)\varphi(n)$ of these pairs are certified unstable. There are $n$ translations, and each triple has at most six ordered anchored descriptions. Writing $U_3(n)$ for the number of unstable triples, we obtain
\[
 U_3(n)\ge\frac n6\bigl(J_2(n)-3\varphi(n)-B(n)\bigr)\ge\frac{n\varphi(n)(n-2)}6.
\]
The proof for $n\ge41$ is supplemented by exact witnesses and affine-orbit counts for every composite $12\le n\le40$ (original Theorem~11).

\subsection{Problem 1: measuring the two endpoint defects}
Write $b_t=\ind_B(t)$ and $(M_Cb)_t=\sum_{c\in C}b_{t-c}$. This sum counts how many translates of a mask $C$ cover residue $t$. At the upper endpoint, the $A$-translates must not overlap, leaving precisely $r=n-kq$ uncovered residues. At the lower endpoint, the $D$-translates must cover all residues, with excess multiplicity $s=dp-n$, while the original $A$-translates remain disjoint. In equations (original Part~II, Lemma~2.1),
\begin{align*}
\text{Upper:}\quad &(M_Ab)_t\le1, &\sum_t(1-(M_Ab)_t)&=r,\\
\text{Lower:}\quad &(M_Db)_t\ge1, &\sum_t((M_Db)_t-1)&=s,
\end{align*}
In the lower channel also require $b_tb_{t-\delta}=0$ for $\delta\in D\setminus\{0\}$. The reason for these budgets is that $\sum_t(M_Cb)_t=|C||B|$. They force $|B|=q$ and $|B|=p$, respectively. An upper packing of size $q$ is automatically maximal because $k(q+1)>n$.

Each condition depends on finitely many neighboring bits. Store those bits as a state, shift by one residue, and retain only transitions satisfying the local condition. Assign the transition a weight $X^h$, where $h$ is its nonnegative defect. The resulting matrices $P_+(X)$ and $P_-(X)$ record the two channels. Closing a walk of length $n$ restores a cyclic binary word; multiplying its weights adds the defects. Therefore the coefficient of $X^r$ or $X^s$ in the corresponding trace counts exactly the endpoint witnesses. The arithmetic characterization in Part~II (original Theorem~7.2) gives the criterion
\[
 p<q,\qquad [X^r]\operatorname{tr}(P_+(X)^n)>0,\qquad [X^s]\operatorname{tr}(P_-(X)^n)>0.
\]
To shorten this test, the zero-defect transitions are embedded in an invertible affine recurrence of order $\tau$ over $\F_2$. A walk of total positive defect $H$ has at most $H$ positive-defect steps. Between them, remove complete $\tau$-step clean returns. The remaining core has length at most $H\tau$; removed steps can be restored at a retained clean-cycle vertex. This is the reversible compression of original Theorem~8.1 and Corollary~9.1.

\subsection{Problem 2: reconstructing every attainable size from gaps}
For $|A|=1$ the spectrum is $\{n\}$. Otherwise, order the $t$ centers around the circle and record their periodic positive gaps $g_i$, summing to $n$. Normalize integer representatives of $A$ to minimum zero and maximum $R<n$, and let $E$ be their positive differences. Independence forbids consecutive gap sums in $E$. Coverage requires each point between two centers to have a distance in $E$ from some center; in particular, no gap exceeds $2R+1$. These local rules are necessary and sufficient (original gap-cycle Lemma~1.1).

An overlap graph stores successive gap words, and each allowed edge contributes $(g_i,1)$. Hence a closed walk of weight $(n,t)$ reconstructs exactly $t$ centers modulo $n$ by successive partial sums (original Lemma~2.1). Every closed walk splits into simple cycles, with weights $v_i=(\ell_i,t_i)$. Conversely, cycles with connected support can be joined into a closed walk by traversing their balanced directed edges. The connected-cycle theorem (original Theorem~3.1) thus gives the attainable weights as the union of
\[
 \sum_{i\in J}v_i+\sum_{i\in J}\Z_{\ge0}v_i
\]
over nonempty connected cycle families $J$.

Choose vectors $u,v$ with minimum and maximum slope $t_i/\ell_i$ in the family. If $\Delta=\det(u,v)>0$, every intermediate vector $w$ satisfies
\[
 \Delta w=\det(w,v)u+\det(u,w)v.
\]
Both coefficients are nonnegative. Replacing blocks of $\Delta$ copies of $w$ leaves a finite remainder and preserves total weight. Equal slopes require only one generator. Fixing the first coordinate at $n$ then reduces each sector to a linear Diophantine equation, producing a bounded arithmetic progression of sizes (or a singleton). Every resulting size lifts back to a subfactor (original Theorem~5.1).

If the resulting union has minimum $L$, maximum $U$, and cardinality $K$, Problem~2(i) is equivalent to $K=q-p+1$; (ii) to $L=p$, $U=q$, and $K=|\{p,q\}|$; and (iii) to $L=p$, $U=q$. Strong instability further requires $p<q$ (original Theorem~6.1). For example, the structural-family result (original Theorem~7.1) gives $\mathcal S_{21m}(\{0,1,5\})=([3m,7m]\cap\Z)\setminus\{7m-1\}$, illustrating why the full spectrum contains more information than its endpoints.

\paragraph{Reading guide.} In the original reading edition the relevant passages were pp.~2--17 (Question~1), 18--39 (Problem~1), and 40--47 (gap-cycle method). The original 170-page companion supplied full derivations, individual finite-modulus certificates, and the alternative spectrum-polynomial approach. In this consolidated native-source edition, the corresponding material is in Parts~I--IV (Sections~\ref{sec:q1}, \ref{sec:p1}, \ref{sec:p2}, and \ref{sec:gap}). Original lemma and theorem numbers in this methodological summary refer to that original manuscript; the native-source edition reorganizes the numbering and presentation.

\end{document}